\documentclass[11pt,a4paper]{article}
\newcommand{\ContributorNames}{Niqi Ao}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=23pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,xcolor,fancyhdr}
\usepackage{booktabs,array,longtable,calc,needspace,titlesec}
\usepackage[unicode,bookmarksopen=false]{hyperref}
\definecolor{ink}{HTML}{142940}
\definecolor{teal}{HTML}{075F5B}
\definecolor{muted}{HTML}{405B6C}
\definecolor{pale}{HTML}{E9F5F2}
\definecolor{light}{HTML}{F0F4F6}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={A candidate exponent below eight for Cayley diameters of alternating and symmetric groups},
 pdfauthor={\ContributorNames},bookmarksnumbered=true,bookmarksdepth=2}
\renewcommand{\headrule}{\hbox to\headwidth{\color{teal}\leaders\hrule height .45pt\hfill}}
\renewcommand{\arraystretch}{1.13}
\allowdisplaybreaks[2]
\titleformat{\section}{\Large\bfseries\sffamily\color{ink}}{\textcolor{teal}{\thesection}}{.7em}{}
\titleformat{\subsection}{\large\bfseries\sffamily\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{15pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt}{3pt}
\newcommand{\pg}[2]{\par\Needspace{6\baselineskip}\subsection{\texorpdfstring{\textcolor{teal}{#1}\enspace #2}{#1\space #2}}}
\newcommand{\lead}[1]{\par\noindent{\color{teal}\bfseries #1.}\enspace}
\newcommand{\panel}[2][pale]{\par\smallskip\begingroup\setlength{\fboxsep}{7pt}\noindent\colorbox{#1}{\parbox{\dimexpr\linewidth-14pt\relax}{\setlength{\parskip}{3pt}#2}}\endgroup\par\smallskip}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{claim}[theorem]{Claim}

\newcommand{\D}{\operatorname{diam}}

\newcommand{\Ep}{\mathbb E}

\newcommand{\e}{\mathrm e}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Ent}{\operatorname H}

\newcommand{\fix}{\operatorname{Fix}}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\calB}{\mathcal B}

\newcommand{\calD}{\mathcal D}
\newcommand{\calO}{\mathcal O}

\newcommand{\file}[1]{\mbox{\ttfamily\detokenize{#1}}}

\newcommand{\EE}{\mathbb E}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\tr}{\operatorname{tr}}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Title and abstract}{title}
\noindent{\color{teal}\small\sffamily\bfseries GROUP THEORY\enspace / \enspace COMBINATORICS\hfill 28 DECEMBER 2026\par}
{\color{teal}\noindent\rule{\linewidth}{.75pt}\par}
\vspace{10pt}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{21}{26}\selectfont
A candidate exponent below eight for Cayley diameters of alternating and symmetric groups\par}
\if\relax\detokenize\expandafter{\ContributorNames}\relax\else
\vspace{7pt}{\large\noindent\ContributorNames\par}\fi
\vspace{8pt}
\noindent{\color{teal}\bfseries\sffamily Abstract}\par
\noindent
Let $D(G)$ denote the maximum undirected Cayley diameter of a finite group $G$. For $G=A_n$ or $S_n$ we study the candidate bound
\[
                    D(G)\le n^{3.84+\log 54+o(1)} .
\]
We give a conditional reduction to estimates for laws on ordered tuples and for growth of balls defined by displacement in an orthogonal representation. The proposed argument uses a fixed-point estimate for the diameter of the action on pairs, conditional resampling in several ranges of displacement volume, and a trace comparison following Eberhard. Recovering several coordinates at once reduces the initial cost in the trace argument. The largest candidate exponent, $7.8289840465\ldots$, comes from a branch with a large cycle class. Uniform verification of the entry and iteration estimates remains incomplete. The proposed upper bound is therefore conditional. We retain the earlier argument for exponent ten and the separate quadratic lower bounds.

\panel{\textbf{Status of the proposed bound.} The implication in Part I specifies what would suffice for every generating set. Its hypotheses are points for review. In particular, the arithmetic of the branch costs alone cannot establish the uniform estimate. The last section of Part I lists the outstanding checks.}

\medskip
\noindent\textbf{Revision 3.} Part I gives the new argument and its cost calculation. Part II preserves the earlier derivation \cite{Ao2}, with its original constants, so that the steps used again in Part I can be inspected in context. The results on lower bounds do not depend on the proposed upper bounds.

\medskip
\noindent\textbf{Provenance.} ChatGPT generated most of the arguments, exposition and checking code. A human has checked and understood portions of the retained material. The complete proposed extension has not been independently verified or formalized. Python checks cover specified finite calculations.

\clearpage
\pdfbookmark[0]{Contents}{toc}
\tableofcontents
\clearpage
\part{The candidate bound below exponent eight}
\section{The conditional reduction}\label{v3:first}
Let $S=S^{-1}$ generate $G$ and let $B_R$ consist of products of at most $\lfloor R\rfloor$ letters of $S$, including the empty word. Put
\[
 D(G,S)=\min\{R:B_R=G\},\qquad D(G)=\max_S D(G,S).
\]
Use natural logarithms unless the base is indicated. Write $L=\log n$, $(n)_j=n(n-1)\cdots(n-j+1)$ and $\Omega_j$ for ordered lists of $j$ distinct elements of $[n]$. The relative error of a law on $j$ points is the maximum of $|(n)_j\Pr(gX=Y)-1|$ over $X,Y\in\Omega_j$. Completing a partial bijection and summing gives the same error bound at smaller degrees. We first work with $A_n$. All errors in the following two hypotheses must be uniform in $S$ and, where applicable, in the vector and the representation.

\begin{proposition}[Conditional diameter estimate]\label{v3:prop}
Assume the entry hypothesis and the iteration hypothesis stated below for all sufficiently large $n$. Then, for $G=A_n$ and $S_n$,
\[
 \limsup_{n\to\infty}\frac{\log D(G)}{\log n}
 \ \le\ \frac{96}{25}+\log 54=7.8289840465\ldots .
\]
\end{proposition}
The proof of the implication is completed at the end of Part I. Its two hypotheses concern the construction of probability laws. We give the proposed constructions separately so that the role of each unverified step is explicit. When a step name such as B2 or M11 occurs in both parts, we identify the retained version by referring to Part II. The labels L, S, C and H in the cost tables index different starting cases. A trajectory can change its fixed-point range without changing its starting row.

\lead{Why a change of scale matters}
The price of obtaining a law on pairs can be smaller than the number of ordered pairs. Meanwhile a supply of distinct elements does not by itself give a law on large tuples. We use the pair radius to start the argument, measure later growth in a displacement ball, and use the tuple degree still available at exit when estimating the cost of the first collision law. These three quantities must be tracked for the same initial choice of vector.

\section{Entry through the pair action}
Put $d_0=\lceil1000L^2/\log L\rceil$ and write $P_2(j)\le R$ if $B_R$ supports an inversion-invariant law on $A_n$ with relative error at most $n^{-2j}$ on $\Omega_j$. Let $D_2$ be the diameter of the action graph on $\Omega_2$ and put
\[
 R=\max(n,D_2),\qquad f=\max_{1\ne h\in B_{n^{.1}}}|\fix h|,
 \qquad T_0(t)=\log_n|B_t|.
\]
Take $f=0$ for an empty maximum. The radius $R$ here is an ordinary word radius.

\panel{\textbf{Entry hypothesis.} For each $S$, either $D(A_n,S)\le n^{6+o(1)}$, or there are $U\ge n$ and a law $\sigma_0$ witnessing $P_2(d_0)\le U$ as follows. If $T_0(n^3)\ge n^{.0135}$, take $n^3\le U\le n^{3+o(1)}$. Otherwise there is an integer $1\le m_0\le\lceil n^{.0135}L^2\rceil$ such that
\[
 2m_0 R\le U\le m_0R\, n^{o(1)},\qquad
 T_0(U)\gg m_0/L,\qquad R\le n^{o(1)}\max(n,1+f^2).
\]
In both cases the law and $U$ are chosen before the displacement vector.}

\pg{F0}{A fixed-point bound for the pair radius}
If $D(A_n,S)<n$, the first alternative holds. Otherwise use the absolute growth estimate of Eberhard \cite{Eg}, \file{PowerGap.Main}, \file{certified_upto}, at exponent $3$. For a nonabelian finite simple group it gives
$\log |B_t|\ge c_*(\log t)^3$ for $1\le t\le D(A_n,S)$, with an absolute $c_*>0$. This application only needs $A_n$ for $n\ge5$. In particular $T_0(n)\gg L^2$, and for $b=\lceil\exp(\sqrt L)\rceil$ we have $|B_b|>n^3$ and $2b<n^{.1}$ eventually.

In the $b$-th power of the action graph write $d_X=|B_b X|$ for the size of a closed neighbourhood. For independent uniform $u,v\in B_b$, Cauchy--Schwarz gives
\[
 \sum_{X\in\Omega_2}\frac1{d_X}
 \le\sum_X\Pr(uX=vX)
 =\EE\big(|\fix(v^{-1}u)|\big)_2
 \le f^2+n^2/|B_b|.
\]
Set $a=\lceil\log_2|\Omega_2|\rceil+1$. Place centres at intervals $2a+1$ on a longest geodesic of the power graph. Their balls of radius $a$ are disjoint. At each centre some two successive balls $C_j,C_{j+1}$, $0\le j<a$, satisfy $|C_{j+1}|\le2|C_j|$ by doubling. For $X\in C_j$ one has $d_X\le |C_{j+1}|$. Thus each centre accounts for at least $1/2$ in the sum. Restoring the factor $b$ proves the asserted bound on $R$. Connectivity also gives $R\le n^2$.

\pg{F1}{A law on ordered pairs}
Use B1 and B2 of Part II. A nonidentity element moving at most $.48n$ points in $B_{n^{3.1}}$ gives $D(A_n,S)\le n^{6+o(1)}$ by B2. Otherwise, in the large-volume case of the entry hypothesis, B1 with $j=2$ gives $P_2(2)\le n^{3+o(1)}$. Keep the original ball $B_{n^3}$ when enlarging the radius.

In the other case choose the least $m=m_0\ge1$ with
\[
       |B_{2mR}|\le1.01 |B_{(2m-2)R}|.
\]
If all ratios through $\lceil n^{.0135}L^2\rceil$ exceeded $1.01$, their product would exceed $|B_{n^3}|$ although $2mR\le n^3$ throughout. For fixed $X,Y\in\Omega_2$, the number $N_{XY}$ of group elements sending $X$ to $Y$ in $B_{(2m-1)R}$ satisfies
\[
 \frac{|B_{(2m-2)R}|}{(n)_2}\le N_{XY}\le\frac{|B_{2mR}|}{(n)_2}.
\]
For the lower bound translate the largest image fibre in the smaller ball to $Y$. For the upper bound translate the given fibre to each target, obtaining disjoint copies in the larger ball. All translations have length at most $R$.

The uniform law in the intermediate ball therefore has relative error at most $.01$. If its matrix is $\Pi+E$ with $\Pi$ the constant projection, the $j$-th power is $\Pi+E^j$, with relative error at most $.01^j$. Thus $O(L)$ factors give $P_2(2)\le m_0 R\,n^{o(1)}$. Retain $B_{2m_0R}$. Minimality gives $T_0(2m_0R)\gg m_0/L$ for $m_0\ge2$, and growth at $n$ suffices when $m_0=1$.

\pg{F2}{Two applications of volume recovery}
Here is the proposed completion of the entry hypothesis. K1--K6 and J1--J9 in Part II pass from two to six points at cost $L^{O(1)}$. Their atom bound follows from $T_0(n)\gg L^2$. Part II, B3 uses the separation estimate of Buci\'c, He and Ku\v{c}er\'ak \cite[Lemma 2]{BHK} with $K=2$ up to $k_*=\lceil4L/\log L\rceil$. The six-point law can first be raised to the fifth power. Distinct elements of $B_n$ agree on fewer than $.52n$ points by the support test on $B_{2n}$.

For B4--B5 of Part II use $A=B_n$, $m=2d_0$, $F=.52n$, $J_1=\lceil L^{1.6}\rceil$. The growth estimate gives $|A|\ge n^{m+1}$ eventually, since $m/L^2\to0$. With $b=k_*-1$ the required binomial ratio is at most
\[
 (F+1)\binom{J_1}b\big/\binom mb
 \le n(J_1/m)^b
 \le\exp\big((1-4\cdot .4+o(1))L\big)\le n^{-.5}.
\]
With $b=J_1-1$ the ratio for $d_0$ is at most $n2^{-b}\le n^{-1}$. Both applications cost $L^{O(1)}$ beyond B3. Under these estimates the ordinary word tests fit in $B_{n^{3.1}}$ and the required radii follow. This route omits the auxiliary growth rounds G1--G4 of Part II. The separation and recovery steps, including the level-dependent factors from \cite[Lemma 3]{BHK}, remain part of the entry verification.

\pg{A1}{The iteration hypothesis}
Fix a unit vector $\mathbf v$ in any finite direct sum of real regular representations of $A_n$. Put $c_0=\max_{s\in S}\|\pi(s)\mathbf v-\mathbf v\|$. For $c_0=0$ all displacements vanish and the uniform group law suffices. Otherwise use the normalized length $\ell(g)=\|\pi(g)\mathbf v-\mathbf v\|/c_0$, write $\calB_W$ for its closed ball and put $T(W)=\log_n|\calB_W|$. It is symmetric and subadditive, so $B_W\subseteq\calB_W$. If $T(U)\ge n^{.0135}$ use the direct case, with $\sigma_0$ at $U\le n^{3+o(1)}$. In all other cases take the small-volume data from the entry hypothesis and select the row of the starting table in Part I. Here $r_0$ bounds the exponent of $R$, $u$ pays for preparatory powers and $x$ is the target exponent.

\panel{\textbf{Iteration hypothesis.} For each remaining vector there is an admissible starting row and a sequence of steps satisfying the following rules. Start at
$W=4\cdot10^9 n^u U$, $d=d_0$, $\sigma=\sigma_0$. At all steps retain the original $\sigma_0$. Require (M) below for the current law, with the indicated precision. Write $T=T(vW)$ with $v=.356$ in low L1, $.36$ in the other low cases and $1$ thereafter. Before reaching either target $T\ge n^x$ or $d\ge n^x$, one may exit with a nonidentity element of support at most $.32n$ in $\calB_{10^{12}W}$. Otherwise a step is available with nondecreasing $W,T,d$ and
\[
             W'/W\ \le\ (T'/T)^A(d'/d)^B .
\]
At least one of $T,d$ increases by a factor bounded away from one. Each step also has $W'/W\le L^{O(1)}$. A bounded number of changes of range may instead enlarge $W$ by bounded factors while keeping $T,d$ nondecreasing. All these requirements are uniform.}

\lead{Ranges and precision}
After the target test check for the support exit. Otherwise let $F$ be the maximum number of fixed points among nonidentity elements of $\calB_{10^{12}W}$, using zero for an empty set. The range boundaries for $F$ are
\[
 n^{.871},\quad n^{.945},\quad n^{.9997},\quad n^{1-.000005}.
\]
These give the low range, three middle ranges and the high range in order, with equality assigned to the higher range. On first entering each middle or high range include a witness in the current ball by enlarging $W$ by at most $10^{12}$, and repeat the tests. Skipped ranges need no witness. Increasing the tested ball preserves earlier witnesses. The required relative error on $\Omega_d$ is at most $n^{-\chi d}$. Take $\chi=.2$ in low L1, $.015$ for the other low two- or three-table cases, $.016$ in the low four-table cases, $.25$ in the middle ranges and $2$ in the high range. The next sections describe the proposed proof of this hypothesis, including how to retain conditional mass while changing precision.

\section{Displacement balls and transfer to longer tuples}\label{v3:transfer}

\pg{M1}{The input to one step}
We give the replacements for M1--M8d and M12--M12c, using the
displacement notation of A1 in Part II. The middle and high ranges
M9--M11c are treated separately. The numerical parameters in Part II
do not apply automatically to the new branches.

Fix an orthogonal action and a unit vector $\mathbf v$, with
$c_0=\max_{s\in S}\|\pi(s)\mathbf v-\mathbf v\|>0$. Write
$\ell(g)=\|\pi(g)\mathbf v-\mathbf v\|/c_0$,
$\calB_W=\{g:\ell(g)\le W\}$, $T(W)=\log_n|\calB_W|$ and $L=\log n$.
Keep the initial symmetric $d_0$-tuple law on $\calB_U$ for relabelling,
with $d_0/L\to\infty$ and entrywise relative error at most $n^{-2d_0}$.
The moving law $\sigma$ is symmetric under inversion. On ordered distinct
$d$-tuples it has entrywise relative error $\xi=n^{-\chi d}$ and satisfies
\[
 \EE_\sigma\ell(u)^2\le(.703W)^2,\qquad
 \Pr_\sigma(\ell(u)\le W\mid uX=Y)\ge .01. \tag{M}
\]
Both requirements on tuple images extend to shorter tuples by summation.
Initially these conditions follow from support when $W\ge2U$.
The low range also needs coverage at $vW$, proved below in M12c.
We write $v=.356$ in L1 and $v=.36$ where the other low-range tables
use this value. Test for a nonidentity element moving at most $.32n$
points at each enlarged radius. The low range uses the bound
$|\fix(g)|\le n^{.871}$ for nonidentity elements throughout its tested
ball. The middle range uses the stated smaller saving in the fixed-point
exponent. A failure of such a bound requires a change of range with the
witness included in the new ball. The initial powers, witness radii and
costs of the tests are branch inputs.

\pg{M2--M3}{Which variables can be resampled}
Let $d<j\le d'$, $i=j-s$, $P=(P_0,R)$ be an ordered prefix with part
lengths $p_0,b$, $p_0+b=i$, $b\le d$. For a real harmonic unit vector
$\varphi$ on ordered distinct $s$-tuples off $P$, use counting norm
and extend by zero. Harmonicity means zero sum in each coordinate with
all others fixed. Put $U_y\varphi(X)=\varphi(y^{-1}X)$. For $A$ uniform
in $\calB_V$ independent of $u\sim\sigma$ the row quantity is
\[
 M_P(\varphi)=\EE\|\EE[U_{Au}\varphi\mid AuP]\|^2 .
\]
For this paragraph write $a$ for a uniform auxiliary permutation in
$\mathcal A$.
At each point of $E$ a fixed list of size at most $n^\lambda$ is given.
Let $E_a$ be the points at which the list contains the image under $a$,
with $|E_a|\ge b$. Independently of $A,u$ draw $a$, then draw $w$
from $\sigma$ conditional on $uR\subset wE$. This is the base experiment.
Record
\[
 z=Awa^{-1},\qquad \calO=(u,w,z,AuP_0),\qquad J=AuR .
\]
Given $\calO$, resample $(A',a')$ independently and uniformly among
compatible pairs. This kernel reads only $w,z,uP_0,AuP_0$. It is also
defined on records generated with a uniform $u$.

Change the conditioning on $w$ to $uR\subset wE_a$ and
$G(w)=\ind_{\ell(w)\le W}=1$, keeping $(A,u,a)$ unchanged in law.
By (M) applied to inverse images the new density is
\[
 L_a=G(w)\ind_{uR\subset wE_a}
 \frac{\Pr_{\tilde w}(uR\subset\tilde w E)}
      {\Pr_{\tilde w}(uR\subset\tilde w E_a,G(\tilde w)=1)}
 \le K=200\max_a\frac{(|E|)_b}{(|E_a|)_b}.
\]
Write $p_y=\EE_0[L_a\ind_{J=y}\mid\calO]$ under the base law.
Given the record there are at most $n^{\lambda b}$ positive cells,
since $J=zaw^{-1}uR$. Conditioning the vector on $(\calO,J)$ and
expanding its squared mean gives
\[
 M_P(\varphi)\le\EE_0[D C],\quad
 D=\frac{L_aL_{a'}\ind_{J=J'}}{p_J},\qquad
 C=\langle U_{Au}\varphi,U_{A'u}\varphi\rangle .
\]
Zero denominators give zero terms. Indeed each cell contributes the
squared norm of $\EE_0[L_a\ind_{J=y}U_{Au}\varphi\mid\calO]$ divided
by $p_y$. Thus $\EE_0D=1$, while the conditional mean is $\sum_y p_y$.
Using $L_a^2\le K L_a$ in each factor gives
$\EE_0[D^2\mid\calO]\le K^2n^{\lambda b}$.

Suppose $G(w)=1$ implies $z\in\calB_Z$. For fixed $u,w$, each cell
$(z,AuP_0,J)$ costs at most $K$ on the diagonal, since $A$ determines
$a$ and $\sum L_a^2/\sum L_a\le K$. Hence
\[
 \EE_0[D\ind_{A=A'}]\le K n^{\lambda b} L_0,\qquad
 L_0=\frac{|\calB_Z|n^{p_0}}{|\calB_V||\mathcal A|}.
 \tag{T1}
\]
For a single-valued list hit everywhere, $J$ is determined by $\calO$
and $D=L_a\le200G(w)$ depends only on $u,w$. Since $\EE_0[C\mid\calO]$
is a squared norm, first bound the whole expression by $200\EE_0[G(w)C]$.
Now the diagonal costs at most $200L_0$. Positivity is needed before
the split. In other cases split off the diagonal using (T1). For any
far part defined by an overlap restriction, Cauchy--Schwarz gives
\[
 |\EE_0[D\ind_{A\ne A'} C_{\rm far}]|
 \le K n^{\lambda b/2}
 \big(\EE_0[G(w)\ind_{A\ne A'} C_{\rm far}^2]\big)^{1/2}. \tag{T2}
\]
This also holds for the entire off-diagonal correlation. The quotient
$\pi_0=(A')^{-1}A$ fixes $uP$ on $D>0$. After removal of $D$ its
restriction to the complement may only be a partial injection.

\lead{A direct near estimate for the middle range}
Assume the nonidentity quotients have at most $n^{1-\beta}$ fixed
points and $s\le n^{1/54}$. On $D>0$ fix $uP,w$ and both candidates.
The density and the resampling kernel read no further images, so $u$
has its original law conditioned on $uP$. Overlap at least
$(u_0+v_0)s$ requires either at least $u_0s$ loops or at least $v_0s$
non-loop internal arrows. In the second case a greedy selection leaves
at least $\lceil v_0s/3\rceil$ disjoint arrows. If
\[
 i+\max(\lceil u_0s\rceil,2\lceil v_0s/3\rceil)\le d ,
\]
the selected images have conditional relative error $O(\xi)$.
Choose positions in $2^{O(s)}$ ways, exposing the starting points
before the targets. Each loop saves a factor $n^{\beta-o(1)}$, and
each disjoint arrow saves at least $n^{.981}$ for large $n$ after
allowing $s$ possible target positions. The same holds for the inverse
quotient. The off-diagonal row and column sums, averaged with weight
$D$, are therefore at most $n^{-s\min(\beta u_0,.981v_0/3)+o(s)}$
because $\EE_0D=1$.

\pg{M4}{Counting inverse lists of arbitrary length}
In the low range set $T=T(vW)$. Assume a witness $h$ fixes $F$
pointwise, $|F|\ge n^{a+.00002}$, $\ell(h)\le10^{-9}W$ and
$h^j\ne1$ for $1\le|j|\le10^4$. For adjacent radii $R,R'$ put
\[
 \rho T=T(R'W)-T(RW)\le rT,\qquad
 c=\max_{1\le |j|\le10^4}\log_n|\calB_{2(R+v)W}\cap C(h^j)|.
\]
For any list $X$, allowing repetitions, choose one $v_Z\in\calB_{vW}$
for each possible $Z\in F^{|X|}$ with $v_Z Z=X$. Draw $u$ uniformly
from $\calB_{RW}$, and independently choose one uniform representative
$u_Y$ from every fibre $uX=Y$. Set $\tau=uv_Z$.

Here is the revised radius calculation. Write $e=\mathbf v/(c_0W)$
and $U,V_0,U',H$ for the matrices of $u,v_Z,u_{uX},h$.
Put $g=Ue-e$, $\bar g=\EE[g\mid uX]$, $x^2=\EE\|\bar g\|^2$,
$k=U(V_0e-e)$ and
\[
 a_1=V_0^*U^*e-e,\qquad a_2=V_0^*U^*U'e-e .
\]
For $j$ the difference of two independent uniform integers in $[10^4]$,
$P_H=\EE H^j$ is a positive contraction. Since
$\EE[a_2\mid u]=a_1+V_0^*U^*\bar g$, completing a square gives
$\EE\langle a_1,P_Ha_2\rangle\ge-x^2/4$. Inversion invariance yields
$\EE\langle g,k\rangle=-\langle\EE g,V_0e-e\rangle\le vx$.
Also $\EE\langle g-\bar g,k\rangle\le v\sqrt{R^2-x^2}\le vR-vx^2/(2R)$.
Multiplying both vectors by $UV_0$ and expanding gives
\[
\begin{aligned}
 \EE\|a_1-H^ja_2\|^2
 &\le3R^2+2v^2+2\EE\langle g,k\rangle
       +2\EE\langle g-\bar g,k\rangle-3x^2/2\\
 &\le 3R^2+2vR+2v^2+v^2/(1.5+v/R).
\end{aligned}
\]
Require the last bound times $10000/9999$ to be less than
$.999(R'-.00001)^2$. Conditioning on $j\ne0$ and adding back
$|j|10^{-9}$ shows that $\tau h^j\tau^{-1}u_{uX}$ lies in $\calB_{R'W}$
with probability at least $.001$. Average over all pairs $(u,Z)$
before fixing the representatives. Record $j$ and the resulting
element, which sends $X$ to $uX$. This recovers $u_{uX}$ and
determines $\tau$ up to at most $n^c$ choices. Then $Z=\tau^{-1}uX$
and $u=\tau v_Z^{-1}$. Consequently the number of possible lists $Z$
is at most $2\cdot10^7 n^{c+\rho T}$.

Coverage at $vW$ gives some output of $d$ distinct points with
$\gg(|F|)_d$ inverse lists. When $d=o(|F|)$ the stated exponent margin
gives $ad\le c+rT$. Thus $c<(\omega-r)T$ implies $d/T<\omega/a$ and
the inverse-list bound $2\cdot10^7 n^{\omega T}$ for every history.

\pg{M5}{History selection and the cost of grouping}
On $E\subset F$ of size at least $n^{a'}$, take $k=\lfloor\kappa T\rfloor$
independent uniform letters $P_i$ with replacement and $X=AP$, where
$A$ is independently uniform in $\calB_{vW}$. Take $T\to\infty$,
which follows from coverage on $d\ge d_0$ points. By exchangeability and
conditioning, the final term in the entropy chain is the smallest.
Thus $k H_n(P_k\mid X,P_{<k})\le H_n(P\mid X)\le\omega T+O(1/L)$.
For any $\epsilon>0$ the probability that the first $k-1$ pairs admit
fewer than $n^{[1-(1-a')\kappa-\omega-\epsilon]T}$ permutations is at most
\[
 \frac{n^{k-1}\,2\cdot10^7 n^{\omega T}
 n^{[1-(1-a')\kappa-\omega-\epsilon]T}}{|E|^{k-1}n^T}
 \le 2\cdot10^7 n^{-\epsilon T}.
\]
The factor for compatible input histories is essential. For
$\omega/\kappa<l_1<l_2$ with fixed slack, Markov's inequality permits
fixing these pairs so that the remaining conditional entropy, averaged
over the final output, is below $l_1$. Given the history, $A$ is uniform
on its fibre and the last input is independent uniform. Keeping posterior
probabilities at least $n^{-l_2}$ for each last output gives lists of
size at most $n^{l_2}$ and average hit fraction at least $1-l_1/l_2$.
If these lists are $I_y$, put $G_A=\{x\in E:x\in I_{Ax}\}$.
By averaging one can retain a positive fraction of the permutations
with $|G_A|\ge(1-l_1/l_2)|E|/2$ for every retained $A$.

Fix the lists before drawing rotations. Suppose a positive fraction
of $m$ independent choices meet the required simultaneous hit and list
tests for fixed rotations $Q_i$, $\ell(Q_i)\le\epsilon_0W$, $Q_0=1$.
Set $B_i=A_iQ_i^{-1}$. When there are $h$ components, choose one
representative in each. Their vectors $\pi(B_i^{-1})e$ lie within
$v+\epsilon_0$ of $e$. The sum of squared pair distances is at most
$h^2(v+\epsilon_0)^2$. Some edge $B_iB_j^{-1}$ therefore has radius
at most $\sqrt{2h/(h-1)}(v+\epsilon_0)W$. Join these components and
repeat. The tree and its edge labels determine all $A_0Q_iA_i^{-1}$
and with $A_0$ determine the whole tuple. If the ball at each edge
radius has log-volume at most $(1+g_h)T$, the largest group gives
a family of first entries of log-size divided by $T$ at least
\[
 1-\sum_i(1-a_i')\kappa_i-m\omega-\sum_{h=2}^m g_h-(m+1)\epsilon .
\]
There are only boundedly many trees. Alternatively record the star
at vertex zero directly. Each $A_0Q_iA_i^{-1}$ has radius at most
$(2v+\epsilon_0)W$ by subadditivity, and the growth threshold there
must then be charged $m-1$ times. The simultaneous hit
test, the separate radius for resampling, and the conversion of
these groups into image lists must be checked in each branch.

\pg{M6}{Averaging sets larger than half the precision}
Here subset spaces have uniform probability norm. The following estimate
allows the full containment condition to remain in the experiment even
when $2b>d$.

\begin{lemma}\label{v3:sets}
Let $N=n-o(n)$, $1\le b\le d\le n^{.0135}$, $b\le e\le N/2$.
A random bijection $w$ of two $N$-point sets has entrywise relative
error $O(\xi)$ through degree $d$. Let $E$ be a fixed $e$-set in
the domain. Suppose $f$ on target $b$-sets is orthogonal to the
containment indicators $\ind_{D\subset S}$ for $|D|\le h<b$.
Then
\[
 \EE_w\left|\operatorname{av}_{S\subset wE,\ |S|=b} f(S)\right|^2
 \le n^{o(d)}\big(\xi+(b/e)^{\min(h+1,d-b)}\big)\|f\|_2^2.
 \tag{T3}
\]
\end{lemma}

\begin{proof}
Write $U_{r,b}$ for the operation of averaging over $r$-subsets of a
$b$-set. The pure degree $r$ space is the span of containment indicators
of degree at most $r$ orthogonal to all smaller degrees. Its elements are
$U_{r,b}F$, where $F$ sums to zero over extensions of every $(r-1)$-set.
For clarity, on level $i$ let the down map average over supersets of
size $i$ at a given $(i-1)$-set. Acting on an indicator of containment of
a fixed $r$-set it gives, modulo lower degrees, the same indicator times
$1-r/(N-i+1)$. In fact if exactly one label is missing its value is
$1/(N-i+1)$, and the sum of the $r$ indicators obtained by deleting one
label takes values $1$ there and $r$ on full containment. The adjoint
up map has factor $1-r/i$. These maps preserve the filtration and by
adjointness preserve its orthogonal layers. Lifting singleton
indicators of $r$-sets spans all degrees through $r$, and on level $r$
orthogonality to degree $r-1$ is exactly the extension condition.
Consequently
\[
 \|U_{r,b}F\|_2^2
 =\binom br^{-1}\prod_{i=r+1}^b
 \left(1-\frac r{N-i+1}\right)\|F\|_2^2
 \ge\frac{\|F\|_2^2}{2\binom br}.
 \tag{T4}
\]
The last step uses $b^2=o(N)$.

For this component the average in (T3) is an average of $F(wR)$ over
$r$-sets in $E$. Choose an ordered first part $Y$ of length
$a=(2r-d)_+$ and a remaining set of size $j=r-a=\min(r,d-r)$.
Apply Jensen to the average over $Y$ before expanding the square.
Given $wY=Z$ the remaining law has $2j$-point error $O(\xi)$ since
$a+2j\le d$. On the complement $F_Z(C)=F(Z\cup C)$ is harmonic of
degree $j$, by the same extension sum. For uniform completion the
squared norm multiplier in lifting to $e-a$ is at most
$\binom{e-a}j^{-1}\le(b/e)^j$, interpreted as one at $j=0$.
Expanding the square uses at most $2j$ images, so the error costs
$O(\xi)$ times the expected square of the average of $|F_Z|$ in the
uniform model, bounded by $O(\xi)\|F_Z\|_2^2$. Averaging over $Z$
costs at most $1+O(\xi)$ relative to uniform. Now
$j\ge\min(h+1,d-b)$. Sum by Cauchy--Schwarz using (T4).
The extra factor is $O((b+1)2^b)=n^{o(d)}$.
\end{proof}

\begin{lemma}\label{v3:kernel}
Under the hypotheses of Lemma~\ref{v3:sets} on $N,b,d,e,E,w$,
let $e/b\ge n^\gamma$ and let $u$ be an independent bijection to the
same target, with the same precision. Fix an ordered list $B$ of $l\le d$
distinct labels in the domain of $u$ and take a uniform $b$-set $R$
off $B$. Define
\[
 J(S,w)=\frac{\binom Nb}{\binom eb}\ind_{S\subset wE},\qquad
 K_R=\EE_{u,w}J(uR,w)\psi(uB,w).
\]
The bounded kernel $\psi$ must not otherwise read $R$ or $uR$.
Let $K_R^0$ replace only $u$ by a uniform bijection. With
$h=\min(b,d-l)$ and $Z$ a uniform image list independent of the actual $w$,
\[
 \EE_R|K_R-K_R^0|^2
 \le n^{o(d)}\big(\xi+n^{-\gamma\min(h+1,d-b)}\big)
       \EE_{Z,w}|\psi(Z,w)|^2. \tag{T5}
\]
For $h=b$ one can omit the second term.
\end{lemma}

\begin{proof}
Restrict $g_Z(S)=\EE_w J(S,w)\psi(Z,w)$ to the complement of $Z$.
Write $\rho=\binom{N-l}b/\binom Nb=1-o(1)$. Cauchy--Schwarz with
weight $J$, followed by averaging over $S$, gives
$\|g_Z\|_2^2\le(1+O(\xi))\rho^{-1}\EE_w|\psi(Z,w)|^2$.
A unit test function $f$ on this complement orthogonal to degrees
through $h$ remains so after extension by zero to $\tilde f$ on the
full level, since every containment indicator restricts to a low-degree
function. Thus
\[
 \rho^2|\langle f,g_Z\rangle|^2
 \le \EE_w|\psi(Z,w)|^2\,
 \EE_w|\operatorname{av}_{S\subset wE,\ |S|=b}\tilde f(S)|^2 .
\]
Apply (T3) to bound the high-degree projection. Given $uB=Z$ the
remaining law has relative error $O(\xi)$ through $h$. Its averaging
operator differs from uniform by $O(\xi)$ in norm on each such degree,
by the entrywise bound on the corresponding subset level and the
intertwining scaled isometry (T4). Different degrees remain orthogonal.
On the other degrees use contraction. The factor
$(N)_l\Pr(uB=Z)=1+O(\xi)$ also costs only $O(\xi)$ times $\|g_Z\|_2$
in norm. Apply Jensen over uniform $Z$ to obtain (T5).
\end{proof}

\pg{M7}{From containment to a matrix estimate}
In the base experiment replace the conditioning denominator for $w$
by $(e)_b/(n)_b$ with $e=|E|$. This costs $O(\xi)$ on the bounded
scalar correlation or its square before expansion. Thus the law is
independent $u,w$ with weight $J(uR,w)$. In the reference law only $u$
is replaced by uniform, so given $w$ the resulting law is uniform
subject to containment. Retain $G(w)$ throughout this comparison.

Use $s=\lfloor td\rfloor$, $m=\lfloor\mu d\rfloor$, $b=d-m$,
$p_0=m-s+j-d$, $j-d\le\delta d$. For the correlation take $q=2$,
and for its square take $q=4$. With $h'=q/2$, the matrix indices
are $h'$ input and $h'$ output suffixes. Form $B$ by removing duplicates
from $P_0$ and the $q$ suffixes. Then $l\le m+(q-1)s+j-d$.
The kernel is $G(w)$ times the probability, over a fresh initial pair
and conditional resampling, that $A\ne A'$ and
$\pi_0 uX_a=uY_a$ for all $h'$ pairs of suffixes. One can impose a
fixed overlap test as well. By M2 this kernel reads only $uB,w$.
If $R$ meets the suffixes set the entry to zero. Otherwise its underlying
set is uniform off $B$ in the average over prefixes, as required in (T5).

For $e>N/2$ in (T5), first average over a uniform $\lfloor N/2\rfloor$-set
inside $E$. With its corresponding normalization the expected containment
weight is exactly the original one. Jensen therefore gives (T5) provided
the reduced size still meets the ratio requirement.

There are two applications. In the full application use all $b$ positions,
require $\mu+(q-1)t+\delta<1$ and $e/b\ge n^\gamma$, and put
\[
 H=\min(\mu,1-\mu-(q-1)t-\delta).
\]
In the split application first fix $uR_1=wY_1=Z_1$ for $d-2m$
positions, with $Y_1$ in $E$. Factoring the falling factorial ratio
in $J$ gives the first containment weight and then the weight on $m$
positions with target size $e-d+2m$. Conditional on these specified
images the unweighted completions are independent with precision
$2m$ and relative error $O(\xi)$. The first data have relative error
$O(\xi)$ and the second weight has expectation $1+O(\xi)$, so their
normalization errors can again be paid before matrix expansion.
Apply (T5) on the remaining domains, requiring
$(e-d+2m)/m\ge n^\gamma$ and $H=\mu-(q-1)t-\delta>0$.
In either case the squared error factor in (T5) is at most
$n^{-\min(\chi,\gamma H)d+o(d)}$.

All uniform lists $Z$ on the right of (T5) can be generated by one
uniform completion $u$. For each fixed completion and pair of
candidates there is at most one output for each input. Thus
$\sum\EE|\psi|^2\le n^{h's}$, summed over matrix entries.
With $J_0=h't$ write
\[
 D_q=\tfrac12\big(\min(\chi,\gamma H)-J_0\big).
\]
The mean squared Hilbert--Schmidt error is at most
$n^{-2D_qd+o(d)}$. Outside a proportion $n^{-2\eta d}$ of prefixes
the norm error is at most $n^{-(D_q-\eta)d+o(d)}$, simultaneously for
all vectors. For full-hit singleton lists it suffices that $D_2>2\eta$
and $.129t>\eta$ in addition to the diagonal test. In particular
the full application to the revised large-centralizer rows requires
$\mu+t+\delta<1$, with no condition $\mu>t+\delta$.
For (T2) with $K=n^{o(d)}$ and $b=\lceil d/2\rceil$ the transfer
test is $D_4>3\eta+\lambda/2$. The reference square must separately
save more than $2\eta+\lambda/2$ per $d$.

\lead{Two independent repetitions in L1}
Suppose $L_0\le n^{-\tau d+o(d)}$ and each nonidentity element of
$\calB_{4V}$ has at most $n^{.871}$ fixed points. Fix $w,uP_0$ with
$G(w)=1$ before adding the remaining containment weight. For a specified
quotient each initial pair has at most one possible partner.
In a fibre of size $m_z$ the maximum atom is at most $1/m_z$ and the
probability of that fibre is $m_z/(|\calB_V||\mathcal A|)$.
Summing over $(z,AuP_0)$ gives maximum atom at most $L_0$.
Use two independent repetitions of the entire sampling of both pairs
given $w,u$, drawing fresh records in each. Their quotients agree with
probability at most $L_0$. Otherwise their ratio has at most $n^{.871}$
fixed labels and every common input image has to be one of them.
For $q=4$ this bounds $\sum\EE|\psi|^2$ by
$n^{1.742s}+L_0n^{2s}$ even if the input suffixes overlap.
One may therefore take $J_0=\max(1.742t,2t-\tau)$, with
$\tau=\lambda/2+\eta$ when secured by (T1). This argument would
not apply to repetitions constrained to share $z$.

\pg{M8}{The reference law and overlap}
In the reference experiment condition on $uP,w,A,a,A',a'$.
The remaining bijection is uniform. Conditioning on the entire record
would instead reveal all of $u$. In the full-hit singleton case
$\pi_0$ fixes $uP$ and H1 in Part II gives off-diagonal norm at most
$n^{-.129s+o(s)}$ by uniform conjugation on its complement.
For partial lists we need the following version of H2.

\begin{lemma}\label{v3:pattern}
Let $\pi_0$ be a partial injection on $N=n-o(n)$ labels, $r$ a uniform
permutation and $\varphi$ a harmonic unit vector on ordered distinct
$s$-tuples, $s\le n^x$ for fixed $x<1/2$. For $0\le\zeta\le1$,
\[
 \EE\left(\sum_{X,Y}\varphi(X)\varphi(Y)
 \ind_{r^{-1}\pi_0rX=Y,\ |X\cap Y|\le\zeta s}\right)^2
 \le n^{-(1-\zeta-2x)s+o(s)}. \tag{T6}
\]
The strict threshold has the same bound.
\end{lemma}

\begin{proof}
Group terms of the square by label equalities among the four tuples
$X_1,Y_1,X_2,Y_2$. Merge equal arrows, leaving $D$ distinct arrows.
Let $q$ be the size of the intersection of the combined source and
target sets, $c$ the number of cycles including loops, and $H=D-c$.
A compatible pattern is a partial injection with $D-q$ paths and
$2D-q$ vertices. One image in each component determines all others,
so the probability of each injective assignment is constant within
the pattern and at most
$N^{D-q+c}/(N)_{2D-q}\le2N^{-H}$.

There are $2(D-s)$ arrows used only once. On each cycle the number
of such arrows plus the sum of its contributions to the two overlaps
is at least two. This holds for loops directly. On a longer cycle a
single such arrow has both neighbours used twice, while a cycle with
all arrows used twice contributes at least two overlaps. Hence at least
$2c-2\zeta s$ single arrows are on cycles. A variable appearing only
once must be the endpoint of a single arrow off the cycles.
Their number $u$ satisfies
\[
 u\le4(H-(1-\zeta)s),\qquad u\le2(D-q).
\]
In the signed coefficient sum eliminate each such variable by harmonicity.
Its sum over unused labels equals minus its sum over already used labels,
with repetitions within a tuple giving zero. There are at most $4s$
choices per elimination and at most $u$ eliminations. In each terminal
term take absolute values and relax distinctness. Each variable occurs
in at least two factors. Sum one variable at a time by H\"older with
exponent equal to its multiplicity, bounding each resulting counting
norm by its $\ell^2$ norm. This gives at most the product of four
unit norms. Thus each pattern costs at most $(4s)^u$ in coefficients.

There are at most $2^{O(s)}(2s)^{2s-D+q}$ patterns for fixed counts.
Specify the $2s-D$ repeated sources in the second tuple, then the $q$
targets among the source labels. All other targets are distinct new
variables. The resulting power of $s$ is at most
$2s-D+q+u\le2s+u/2\le2s+2(H-(1-\zeta)s)$.
Combining with the probability leaves exponent at most
$-(1-\zeta-2x)s-(1-2x)(H-(1-\zeta)s)+o(s)$.
Summing over polynomially many choices of counts proves (T6).
\end{proof}

\lead{The near term}
For a suffix input $X$, at least $k$ internal arrows are necessary for
overlap at least $k$. Select $k$ such arrows. If there are $h$ loops,
among the others there are $m=\lceil(k-h)/3\rceil$ with disjoint
endpoints, since each selected arrow meets at most two others. Choose
loop positions and the two sets of endpoints in $2^{O(s)}$ ways.
Under uniform completion, first expose the loops and starting points.
Allow any pairing to the endpoint positions. For $|\fix(\pi_0)|\le n^{.871}$
and $s\le n^{.0135}$ the cost for a fixed choice is at most
\[
 n^{-.129h+o(s)}\,\frac{m!}{(n-i-h-m)_m}
 \le n^{-.129h-.986m+o(s)}\le n^{-.129k+o(s)} .
\]
Use the inverse injection for columns. With overlap cutoff $.838s$
this gives the near norm bound in the uniform model by the row and
column sum test. For the square of the whole correlation, bound the
near square by its absolute value using partial permutation contraction
and bound the far square by (T6), with a factor two for their sum.
This is a split in the reference model after transfer of the whole
square. In particular for $x\le.0135$ both savings are at least
$\min(.129\cdot.838,1-.838-.054)s+o(s)$.

For the L1 lists put $U_*=q_*/.129<t$, with cutoff $(U_*/t)s$.
For a direct row, $t-\delta>U_*$ and $q_*>\eta$. Given $uP,w$ and
both candidates, the weight $D$ is known and the law of $u$ is just
its law conditioned on $uP$. The test uses at most
$h+2m\le U_*d+O(1)$ extra labels. Thus the same row and column
argument works under the actual law with $D$ present, at cost
$n^{-q_*d+o(d)}$ since $\EE_0D=1$. The far square in the reference
model saves at least $((1-.0193)t-U_*)d+o(d)$ by (T6) for $x=1/104$.
Use this with (T2) and the two-repetition test in M7.

\pg{M8b--M8d}{The seven rows requiring a longer prefix}
In the three groups of L1 the first $3,2,2$ rows respectively have
$\rho_*>0$. The other $23$ use the preceding direct estimate. Write
$b=\lceil d/2\rceil$, $m_*=\lfloor\rho_*d\rfloor$, $R=(R_1,R_2)$ with
$|R_2|=m_*$. Assume $K=n^{o(d)}$, $q_*<\chi$ and
\[
 0<\delta-t+U_*<\rho_*<.5,\qquad
 \gamma\rho_*>\delta-t+U_*+q_*,\qquad
 q_*>\lambda\rho_*+2\eta ,
 \quad \gamma=a-.0101 .
\]
Here $a$ is the fixed-set exponent of the relevant group. Require
$(|E|-|R_1|)/m_*\ge n^\gamma$ and $m_*d/(|E|-|R_1|)=o(1)$.

For this near estimate only, add $AuR_1$ to $\calO$, call the result
$\calO_*$ and use $J_*=AuR_2$ in the formula for $D_*$ with the new
conditional resampling. The weighted joint law is unchanged. Indeed
if the first image has base probability $p$ given the old record,
resampling within that image multiplies the pair probability by $1/p$
and multiplies the denominator of $D$ by $1/p$ as well. Pairs with
different first images have zero weight in both experiments.
Now $\EE_0[D_*^2\mid\calO_*]\le K^2 n^{\lambda m_*}$.
It suffices to bound the base probability of each near test with
$A\ne A'$ and $G(w)=1$ by $n^{-q_*d+o(d)}$.

Fix the first containment data $uR_1=wY_1=Z_1$ as in the split
experiment. The remaining domains have size $N=n-|R_1|$ and
precision $D'=d-b+m_*\ge2m_*$. Adjoin the test positions to $P_0$
to obtain $B$ of length $l\le p_0+U_*d+O(1)$. The kernel for the
test, including the two indicators, reads $Z=uB,w$ and the first
data only. In this paragraph write $m=m_*$ and $e'=|E|-|R_1|$.
Given $Z$, before weighting the second containment, let $P_Z,P_Z^0$
be the densities of the unordered $uR_2$ under actual and uniform
completion, relative to uniform $m$-sets in the target domain. Then
\[
 P_Z^0(S)=\frac{\binom Nm}{\binom{N-l}m}\ind_{S\cap Z=\varnothing}\le2.
\]
Put $h_0=\min(m,D'-l)$, so $m-h_0\le(\delta-t+U_*)d+O(1)$.
The marginal density difference on a random $r$-subset is $O(\xi)$
pointwise for $r\le h_0$. For larger $r$, prescribing just the first
$h_0$ images of a random ordering bounds the density by
$O(n^{r-h_0})$. The squared norm of the difference is also
$O(n^{r-h_0})$ by bounded total mass.

Write $M_Z(w)$ for the average of $P_Z-P_Z^0$ on $m$-subsets of
$w(E\setminus Y_1)$. Passing back from the $r$-marginal to the pure
degree $r$ component on level $m$ costs at most $2\binom mr$ in
squared norm by the adjoint of (T4). Lifting from level $m$ to
$e'$ multiplies the square by at most $(m/e')^r$, by the same
one-step factors. Consequently with uniform completion of $w$,
\[
 \EE_*|M_Z(w)|^2\le n^{o(d)}
 \big(\xi^2+n^{m-h_0-\gamma m}\big).
\]
The high-degree term is omitted when $h_0=m$. Otherwise its largest
exponent occurs at $r=m$ since $\gamma<1$.
The square reads at most $2m$ images of $w$. To return to the actual
conditional law the absolute coefficient cost is controlled by
$\operatorname{av}|P_Z-P_Z^0|\le |M_Z|+4$. Thus the same bound holds
with $\xi$ in place of $\xi^2$, giving $n^{-q_*d+o(d)}$.

For the test probability kernel $\psi$ the reference second containment
contributes the factor $\operatorname{av}P_Z^0\ge1/2$, since
$ml/e'=o(1)$. After averaging over the first data, uniform $Z$ and
actual conditional $w$, the earlier uniform arrow bound therefore
gives $\EE\psi^2\le2\EE[\psi\operatorname{av}P_Z^0]\le n^{-q_*d+o(d)}$.
Writing $a_Z=(N)_l\Pr(uB=Z)=1+O(\xi)$ after fixing the first data,
the difference of the two test probabilities apart from first-data
normalization is
\[
 \EE_{Z,w}\psi\big[a_Z M_Z+(a_Z-1)\operatorname{av}P_Z^0\big]
\]
averaged over those data. Cauchy--Schwarz pairs the two second moments
to give the same saving $q_*$. The normalization errors cost $O(\xi)$.
After $2^{O(s)}$ choices of positions and Cauchy--Schwarz with $D_*$
the weighted row bound is $n^{-(q_*-\lambda\rho_*)d/2+o(d)}$.
Interchanging the two candidates gives the column bound. This argument
uses a fixed prefix throughout, unlike the average in (T5).

\pg{M12}{Combining all rows for a single law}
The amplification below applies also to the middle and high estimates
of M9--M11c. For every $d<j\le d'$ use one law $\nu$ of $Au$, with
the same $V,\sigma$. The auxiliary records may vary with $j$.
Let $X_j$ be the norm of its average operator on mean-zero functions
of ordered distinct $j$-tuples, and $X_0=0$. Suppose except for a
proportion $\zeta$ of prefixes all harmonic unit suffix vectors have
$M_P(\varphi)\le\theta$. Then
\[
 X_j^2\le\max\{X_{j-1}^2,\ X_i^2+\theta+\zeta\}. \tag{T7}
\]
Indeed each space ignoring a coordinate reduces the average operator,
and on its mean-zero part the norm is at most $X_{j-1}$. The same is
true of their sum by the spectral projections of the squared operator
$M^*M$. Its orthogonal complement in the mean-zero space is harmonic.
Split a harmonic vector into its good and exceptional input rows
$f_G,f_B$. Each suffix row is harmonic. With
$p_{PQ}=\Pr(yP=Q)$ for $y\sim\nu$ and
$C_{PQ}=\EE[U_y\mid yP=Q]$ acting on suffixes, Jensen gives
\[
 \sum_Q\left\|\sum_P p_{PQ}C_{PQ}f_G(P)\right\|^2
 \le\sum_{P,Q}p_{PQ}\|C_{PQ}f_G(P)\|^2\le\theta\|f_G\|^2.
\]
For $b(P)=\|f_B(P)\|$ the squared projection on constants is at most
$\zeta\|f_B\|^2$. By the triangle inequality the squared output norm
for these rows is at most $\|p^*b\|^2\le(X_i^2+\zeta)\|f_B\|^2$.
A two-term Cauchy--Schwarz inequality gives (T7).

For $i\le d$, $X_i\le n^{-\chi d}$ by the input precision. When
$i>d$ use the already computed bound at $i<j$. In the low and middle
ranges a fixed positive margin above $\eta$ in all row savings, with
$2\chi>\eta$, absorbs the $O(d')$ additions and gives
$X_{d'}^2\le n^{-\eta d}$. In the high range the corresponding
estimate is $n^{-4d}+2d'n^{-.015ad}\le n^{-.01ad}$, since
$a\ge.38/L$ and $\log_n d'=o(ad)$.

\pg{M12a}{Full powers and endpoint tests}
Let $M$ be the $d'$-tuple matrix of $\nu$ and $\Pi$ the uniform matrix.
Each column has squared norm at most $2/(n)_d$, since an image on $d'$
labels implies the prescribed image on $d$. For every integer $p\ge1$,
\[
 \begin{aligned}
 (M^*M)^p-\Pi &=(M-\Pi)^*(MM^*-\Pi)^{p-1}(M-\Pi),\\
 (n)_{d'}\max_{X,Y}|((M^*M)^p-\Pi)_{XY}|
 &\le 2n^{d'-d-\eta d(p-1)} .
 \end{aligned}\tag{T8}
\]
Here the exponent-zero matrix is the identity. In the low and middle
ranges check the full power and both halves by
\[
 (p-1)\eta>\delta+\chi(1+\delta),\qquad
 (\lfloor p/2\rfloor-1)\eta>\delta .
\]
These need fixed slack. For the high range use $\eta=.01a$,
$p=\lceil3d'/(\eta d)\rceil$. The full power has relative error at
most $n^{-2d'}$ for large $n$, and the two halves have error $o(1)$
by (T8).

\pg{M12b}{An improved variance bound}
Set $Y=Au$, let $Q$ be the law of $Y_1^{-1}Y_2$ for independent copies,
and in the displacement representation write
\[
 e=\mathbf v/(c_0W),\quad P=\EE\pi(A),\quad K=\EE\pi(u),\quad
 D=KP^2K .
\]
Both averages are self-adjoint and $0\preceq D\preceq I$.
The variance of $\pi(Y)e$ is $\langle(I-D)e,e\rangle\le C^2$ with
$C=V/W+.703$ by (M). For a low small-centralizer step $V=vW$ we may
instead take
\[
                    C^2=.703^2+1.22v^2. \tag{T9}
\]
Before the first tuple increase this follows from
$\ell(u)\le10^{-9}W$ in the prepared low range. Subsequently
$K=D_0^{p_0}$ with $p_0\ge100$ and
$2p_0\langle(I-D_0)e,e\rangle\le .703^2$ by the preceding step.
Increasing the radius preserves this inequality.

For $t=s^p$, $0\le s\le1$, $p\ge100$, the second-order Taylor bound
for $t^{1/p}$ at one gives
$1-t^2+1.99(1-t)^2\le2p(1-s)$, including zero by continuity.
With $z=(I-K)e$, $B=I-P^2$ and $c=1.99$ this gives
$\langle(I-K^2)e,e\rangle\le .703^2-c\|z\|^2$.
Completing the square in $z$ gives
\[
 \langle B(e-z),e-z\rangle-c\|z\|^2
 \le\langle cB(cI-B)^{-1}e,e\rangle .
\]
For $-1\le t\le1$,
$c(1-t^2)/(c-1+t^2)\le2(1.22)(1-t)$ since
$2(1.22)(c-1+t^2)-c(1+t)$ has negative discriminant and positive
leading coefficient. Apply this on the spectrum of $P$ and use
$2\langle(I-P)e,e\rangle\le v^2$. The identity
$I-D=I-K^2+KBK$ proves (T9) without any commutation hypothesis.

\pg{M12b'}{Mass after prescribing a tuple image}
Retain the entire law $Q^{*p}$ and choose $W'\ge1.424\sqrt{2p}\,CW$.
Then $e'=\mathbf v/(c_0W')$ satisfies
$2p\langle(I-D)e',e'\rangle\le1/1.424^2<.703^2$, the invariant used
above. For $q_j\sim Q^{*j}$,
\[
 \EE\ell(q_j)^2=2W^2\langle(I-D^j)e,e\rangle\le2jC^2W^2 .
\]
Given any final tuple image, each half of the product has a marginal
density $1+o(1)$ relative to its unconditional law. Indeed after fixing
one half, the other must realize a specified image, of probability
$(1+o(1))/(n)_{d'}$ by (T8), uniformly in the fixed half. This does
not require conditional independence. By subadditivity of displacement
and the two-term square bound, the conditional second moment is at most
$(1+o(1))4pC^2W^2<.99(W')^2$. Markov gives the conditional part of (M).

\pg{M12c}{Low-range coverage and changes of precision}
Apart from the full law take the auxiliary power
\[
 k=\left\lceil\frac{1+(\delta+.0001)/\eta}{2}\right\rceil
 \quad\text{in L1},\qquad
 k=\lceil p/4\rceil\quad\text{in the other low rows}.
\]
Check $(2k-1)\eta>\delta$ and $k/(1.424^2p)<v^2$ with fixed slack.
For every input the collision probability under $Q^{*k}$ is the
diagonal entry for $Q^{*2k}$ by symmetry, hence at most
$(1+o(1))/(n)_{d'}$. The second moment bound puts a fraction at least
$1-k/(1.424^2pv^2)$ of the mass in $\calB_{vW'}$. Cauchy--Schwarz
therefore gives a fixed positive fraction of all outputs there.
At the start the supported initial law supplies coverage. Changes of
radius alone preserve it. This auxiliary power never replaces $\sigma$.

When first leaving the low range convolve the full law $b$ times,
$b=30$ for L1 and $b=200$ otherwise. On passing from middle to high
use $b=10$. In each case increase $W$ by the factor $10b$ and check
that $b\chi$ reaches the new precision exponent. If the tuple matrix
is $\Pi+F$ with $|F_{ij}|\le n^{-\chi d}/(n)_d$, the new difference
is $F^b$ with relative error at most $n^{-b\chi d}$. Both halves have
relative error $o(1)$. The unconditional second moment is at most
$b^2(.703W)^2$ by subadditivity, and the conditional one at most
$(1+o(1))b^2(.703W)^2$ by the same endpoint argument. This preserves
(M). The initial law can be used directly for an initial middle or high
step if its support and precision meet those requirements.

\begin{remark}
The transfer estimates are conditional on their local inputs. Application
to every generating set requires the witness and list constructions,
fixed-point tests at all indicated radii, and strict numerical margins
for each row. In particular the full containment estimate cannot be
used after enlarging the record by an uncharged batch of images.
The row recursion requires an unchanged law of $Au$ across a complete
tuple increase. Neither the auxiliary coverage power nor the reference
law provides such a replacement.
\end{remark}

\section{Choice of witnesses and low-stage estimates}\label{v3:low}

\pg{A2}{Parameters at entry}
The calculations below are conditional on the word ball estimates, the
initial law and the transfer and iteration estimates. In particular the
finite checks do not establish that the required starting law exists
with the indicated radius for arbitrary generators. We retain the
symmetric law $\sigma_0$ supported in $\calB_U$ with pointwise relative
error at most $n^{-2d_0}$ on ordered distinct $d_0$-tuples. After the
direct route has been set aside, the required small-volume input is
\[
 U\le m_0 n^{r_0+o(1)},\quad m_0\le n^{.0135+o(1)},\quad
 T(vW_{\rm in})\gg m_0/L,\qquad W_{\rm in}=4\cdot10^9 n^u U .
\]
Here $m_0$ is the first slow growth index for the word balls in F1.
The last lower bound uses the inclusion of the ball of radius $2m_0R$
and the preceding strict growth steps. For $m_0=1$ one can use the
tuple coverage itself. The bound on the pair radius used here is
$R\le n^{o(1)}\max(n,1+f^2)$ and $R\le n^2$, where $f$ is the maximum
fixed point count among nonidentity words of length at most $n^{.1}$.
The maximum in the much larger displacement ball is tested separately.

For $f<n^{.670}$ choose $g$ as below and put $w=\log_n\max_q f_q$,
where $f_q$ counts the points in all cycles of length $q$ of $g$.
Since $q\le f_q$ for every occurring length, $n\le(\max f_q)^2$.
For $f\ge n^{.670}$ use $\alpha=\log_n f$. In the table
$r_0$ denotes the pair exponent $r$ of A1. The labels are local
to this construction. C1--C3 require a cycle of length
at least $n^{.12}$ in the specified product constructed below.
\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Row & Range or test & $r_0$ & $u$ & $A$ & $B$ & $x$\\
\midrule
\multicolumn{7}{l}{$f<n^{.512}$}\\
L1 & $.50\le w<.55$ &1.024&.717&45&53&$1/104$\\
L2 & $.55\le w<.60$ &1.024&.60&38&60&$1/98$\\
L3 & $.60\le w<.871$ &1.024&.871&32&50&$1/82$\\
L4 & $w\ge.871$ &1.024&1&10&44&.0134\\
\midrule
\multicolumn{7}{l}{$n^{.512}\le f<n^{.670}$}\\
S1 & $.50\le w<.546$ &1.340&.546&34&49&$1/88$\\
S2 & $.546\le w<.65$ &1.340&.65&29&45&$1/78$\\
S3a & $.65\le w<.78$ &1.340&.78&21&44&.0135\\
S3b & $.78\le w<.871$ &1.340&.871&15&44&.0135\\
S4 & $w\ge.871$ &1.340&1&10&44&$1/54$\\
\midrule
C1 & $.670\le\alpha<.71$ &1.42&0&64&70&.007\\
C2 & $.71\le\alpha<.81$ &1.62&0&46&63&.0088\\
C3 & $.81\le\alpha<.871$ &1.742&0&31&60&.0099\\
C4 & $.670\le\alpha<.871$, all cycles short &1.742&.12&10&44&.0134\\
H & $\alpha\ge.871$ &2&0&10&44&.0134\\
\bottomrule
\end{tabular}
\end{center}

\lead{Order and displacement}
Let $r_*=\lceil6L\rceil$. For every prime $p\le r_*$ prescribe a
disjoint cycle of length $p^{\lfloor\log_p r_*\rfloor}$. Write
$\tau$ for their product on $M$ points. Indeed
$\sum_{p\le r_*}\log p\le4r_*$ follows by bounding the primes in
$(b,2b]$ by $\binom{2b}b\le4^b$ in product and summing over dyadic
intervals up to the next power of two. Splitting at $\sqrt{r_*}$ gives
\[
 M\le r_*(\sqrt{r_*}+8r_*/\log r_*),\qquad 2M+2<d_0 .
\]
Each binomial coefficient in row $r_*-1$ of Pascal's triangle divides
$\operatorname{lcm}(1,\ldots,r_*)$, since each prime power contributes
at most one in the factorial valuation difference. Hence the order is
at least $2^{r_*-1}/r_*>n$. For L and S, choose $g$ from the support
of $\sigma_0$ realizing these cycles. Retain the initial law even
after the current law changes.

For C let $h$ attain $f$, put $P=f/n$, and select $M$ arrows
$x_j\mapsto y_j$ of $h$ with all $2M$ endpoints distinct. Each
nontrivial cycle contributes at least a third of its length in such
arrows. Condition $a_0\sim\sigma_0$ on
\[
 a_0y_j=x_j,\qquad a_0x_{\tau(j)}=y_j .
\]
Put $h'=a_0^{-1}ha_0$ and $g=h'h$. Then $gx_j=x_{\tau(j)}$,
$\ell(g)\le4U$ and $\operatorname{ord}(g)>n$.
For $F=\fix h\cap\fix h'$ the first two factorial moments of $|F|$
are $(1+O(n^{-2d_0}))(f)_i^2/(n-2M)_i$ for $i=1,2$. The prescribed
inputs and outputs form the same subset of the support of $h$.
Except for at most $4M$ choices where $z$ or $hz$ meets these inputs,
the event $a_0(hz)=h(a_0z)$ for $hz\ne z$ has probability at most
$(1+o(1))/(n-2M-1)$. As $nP^2\ge n^{.34}$, the variance estimate
and Markov's inequality allow one choice with
\[
 |F|\sim nP^2,\qquad |\{z:hz=h'z\ne z\}|\le f .
\]

\lead{Rows entering the middle or high stage immediately}
For H use the original witness. For L4 and S4 raise $g$ to the length
of the heaviest class. For C4 there are fewer than $n^{.12}$ distinct
lengths, so the heaviest class covers at least $n^{.88}$ points.
The chosen power is nonidentity by the order bound and its displacement
is covered by $W_{\rm in}$. Hence all four rows have a witness fixing
at least $n^{.871}$ points. S4 alone uses $x=1/54$. The required
middle-stage checks at this value are the near estimate with
$.981/3>.129$, the harmonic pattern estimate with $2x=1/27<.054$
and the same label inequalities $i+u_0s+O(1)<d$, $4s\le d$ there.
At the high stage $i=O(dL^{1/5})$ implies $i^2/n=o(1)$ and
$4^i=n^{o(d)}$, with $.78(1-1/54)/4>.18$. No low-stage estimate is
used at this larger cutoff.

\lead{Low-stage convention}
Test for stopping, small support and change of stage before each
update. Thus in the calculations below $d_0\le d<n^x$,
$T=T(vW)<n^x$, and each nonidentity element of
$\calB_{10^{12}W}$ fixes fewer than $n^{.871}$ points. Take
$v=.356$ for L1 and $.36$ for the other low rows. Use $\chi=.2$
for L1, $.016$ for C and $.015$ otherwise, with $\epsilon=10^{-5}$.
In addition to the conditional mass and second moment required in M1,
each $d$-tuple must have a fixed positive fraction of all images
available in $\calB_{vW}$. This holds at entry since
$U\le10^{-9}W_{\rm in}$. After a lift it uses an auxiliary
convolution power.

\pg{L1}{Choosing a cycle length for both branches}
Initially choose $l$ maximizing $lf_l$. Then $lf_l\ge n/(1+\log n)$,
$q\le f_l$ for every occurring length and
\[
 \sum_q f_q\frac{\gcd(q,l)}l
 \le f_l\sum_{q\le n}\frac{\gcd(q,l)}q
 \le f_l\tau_0(l)(1+\log n).
\]
Here $\tau_0$ counts divisors. Uniformly for $j\le n$,
$\tau_0(j)=n^{o(1)}$, by bounding $e+1$ by $p^{\varepsilon e}$
for large primes and allowing one constant for each smaller prime.
Maintain $q\le f_l$ and the bound $f_l n^{o(1)}$ on the left.
Write $\sigma_F=\log_n f_l$ and inspect the classes in order.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Class & $a$ & $z$ & $\sigma_{\max}$ & Main rows & Subrows\\\midrule
I&.4999&.490&.50995&10&69\\
II&.5099&.470&.52995&9&60\\
III&.5299&.435&.55&11&78\\\bottomrule
\end{tabular}
\end{center}
If $\sigma_F\ge\sigma_{\max}$ advance without changing $l$.
Otherwise accept this class if $H=g^l$ has at least $\lceil n^x\rceil$
cycles of length at least $n^z$. If this fails those cycles cover
$o(n)$ points since their lengths are at most $n^{.55}$. Every other
original length has the form $je$ for $j<n^z$, $e\mid l$. Thus these
points use at most $n^{z+o(1)}$ original lengths. Sort these lengths
and their class sizes into dyadic intervals. Some box $\mathcal I$
with $Q\le j<2Q$, $M_1\le f_j<2M_1$ covers $n^{1-o(1)}$ points,
so $M_1\ge n^{1-z-o(1)}$. For each $q$,
\[
 \sum_{j\in\mathcal I}\gcd(q,j)/j
 \le Q^{-1}\sum_{b\mid q}b\lfloor 2Q/b\rfloor\le2\tau_0(q).
\]
Multiply by $f_q$, sum over $q$ and average over the box of size
at least $n^{1-o(1)}/(2M_1)$. Some $l'$ in the box retains the
weighted bound and increases $f_l$ since $1-z>\sigma_{\max}$.
Replace $l$ by $l'$ and advance. Failure in class III contradicts
$w<.55$. The accepted class has
$a+.00005\le\sigma_F<\sigma_{\max}$. Keep all original $l$-cycles
as $F$ and use this $H$ throughout.

\lead{Other low rows}
For L2, L3 and S1--S3b take $F$ to be the heaviest class, of length
$b_*$, and $H=g^{b_*}$. Thus $|F|=n^w$ and $|\fix H|\le n^{w+o(1)}$
by summing over divisors of $b_*$. In C1--C3 retain the set $F$
constructed above, put $H=g$ and keep a cycle of length at least
$n^{.12}$. Write $[l,h_1)$ for the range of $w$ or $\alpha$ in A2.
Use $a=l-.0001$ for L and S outside L1 and $a=2l-1-.0001$ for C.
Throughout the low rows $H$ fixes $F$ pointwise,
$\ell(H)\le10^{-9}W$, $H^j\ne1$ for $1\le|j|\le10^4$ and
$\log_n(|F|)_d\ge(a+.00002)d$. The order assertion uses
$10^4 n^{.871}<n$. For C the displacement assertion uses the
factor $4$ in $W_{\rm in}$.

\pg{Low stage}{Volume tests and histories}
For L1 take the ratios $R_i/v$ in order to be
\[
 1,\ 2.722,\ 5.500,\ 10.222,\ 18.356,\ 32.426,\ 56.8,\
 99.03,\ 172.21,\ 299.1 .
\]
For every other low row use $1,2.772,5.597,10.395,18.664$.
With $R=R_i$ the M4 radial test is
\[
 \frac{10000}{9999}
 \left(3R^2+2Rv+\left(2+\frac1{1.5+v/R}\right)v^2\right)
 <.999(R_{i+1}-10^{-5})^2 .
\]
The second list even allows the coefficient $8/3$ on $v^2$.
First test each product radius and the resampling radius specified
below. At radius $yW$ with growth threshold $g_*$ we check
$T(yW)\le(1+g_*)T$. If this fails set $W'=yW/v$ and retain the law
and $d$, using $v(1+g_*)^A>y$.

The ancillary file \texttt{branches.py} gives the raw decimal rows
for L1. A two-entry line opens a class $(a,z)$. A nine-entry
main row specifies $(\omega,\delta,\eta,\lambda,t,q_*,
\rho_*,m_{\rm aux},p)$ with $m_{\rm aux}=3$. For a seven-entry subrow use the
first two raw entries $(\widetilde r_i,\theta)$, set
$r_i=1.12\widetilde r_i$ and recompute every primed parameter as
below. Only those first two raw entries of a subrow are used.
The remaining low rows have a single main row with four
subrows, all with $r_i=r$. Start with $K=L_{\rm old}=0$, where $K$ here is a radius index
and is distinct from the density bound in M2. Test
subrows in order from $i=0$ for the first occurrence of
\[
 T(R_{i+1}W)-T(R_iW)\le r_iT.
\]
If all $N$ tests fail, overwrite $K=N$ and
$L_{\rm old}=\sum_{i<N}r_i$. This gives
$T(R_KW)\ge(1+L_{\rm old})T$. Restart the next main row at $i=0$
with the same $W,d$ and law. After the last failure use
$W'=R_KW/v$ since $v(1+L_{\rm old})^A>R_K$.

On the first success set
\[
 c=\max_{1\le |j|\le10^4}\log_n
 |\calB_{2(R_i+v)W}\cap C(H^j)|.
\]
By M4 the preimage count for any output list under $\calB_{vW}$
with inputs in $F$ is at most $2\cdot10^7 n^{c+r_iT}$. Averaging
the separate $d$-tuple coverage over inputs in $F$ gives
$ad\le c+r_iT$. If $c<(\omega-r_i)T$ then $d/T<\omega/a$ and
the list bound is at most $2\cdot10^7n^{\omega T}$. This is the
small centralizer case.

\lead{Cost of a history}
For each history use M5 on a subset of $F$ of size at least
$n^{a'}$, with length $\lfloor\kappa T\rfloor$ and width exponent
$l_2>\omega/\kappa$. The family of compatible permutations has
size at least $n^{[1-(1-a')\kappa-\omega-\epsilon]T}$ before
restricting to those with positive constant hit density. The
conditional mean hit fraction in M5 is bounded below by a fixed
positive constant, and each individual hit fraction is at most
one. Thus one can retain a fixed positive proportion. All histories
are fixed before drawing rotations or test prefixes. In counting
products, the loss of a constant proportion is absorbed by one
additional $\epsilon T$ since $T\to\infty$ by tuple coverage.

\pg{L1}{Two primary lists and three auxiliary lists}
Set $u=.717$. For the product tests take
\[
 y_h=\sqrt{2h/(h-1)}(v+10^{-8}),\qquad
 (g_2^{\rm tree},g_3^{\rm tree},g_4^{\rm tree},g_5^{\rm tree})
 =(.01553,.01229,.01096,.01024).
\]
The resampling test has $y=1+2v$, $g_{\rm res}=.03552$. Apply the
history estimate with $a'=\sigma_F-\epsilon$ and
\[
 c_1=(4u-1-3\sigma_F-.0002)/3,\qquad
 \kappa=2\omega/\lambda+\epsilon,\qquad
 \kappa_C=\omega/c_1+\epsilon .
\]
For the first family on $F$ take width exponent
$b_1=(\omega/\kappa+\lambda/2)/2$. Write $G_A=\{y\in F:y\in I_{Ay}\}$.
For each $l$-cycle $C$ put $p_C=\Ep|C\cap G_A|/l$ under the uniform
law of this family. Since $\sum_C lp_C\gg f_l$, the cycles with
$p_C$ bounded below by a sufficiently small positive constant have
union $F_*$ of size $\gg f_l$. On $F_*$ fix a second history with
coefficient $\kappa_C$ and width exponent $c_1$. Write $r_C$ for
the corresponding mean hit fraction on $C$.

Draw $A_0,A_1$ from the first family and $A_2,A_3,A_4$ from the
second, independently with replacement. Write $G_i$ and $I^{(i)}$
for their hit sets and inverse lists. Take $Q_0=1$ and $Q_i=g^{j_i}$
for independent uniform $j_i\in[1,J]$, $J=\lfloor n^u\rfloor$.
Each residue modulo $l$ has probability at least $1/(2l)$. Therefore
\[
 \Ep\left|\bigcap_{i=0}^4 Q_iG_i\right|
 \ge 2^{-4}\sum_{C\subset F_*} lp_C^2 r_C^3\gg f_l .
\]
The last step follows by convexity since $\sum_{C\subset F_*}lr_C
\gg f_l$. Call $(x_0,y)\in[n]\times F$ a candidate if
\[
               Q_i^{-1}y\in I^{(i)}_{A_iQ_i^{-1}x_0}
               \qquad(0\le i\le4).
\]
For $x_0$ on a $q$-cycle condition on the permutations $A_i$ and
the $j_i$ modulo $q$. All indices are now determined. The remaining
rotations are independent and the mass of any residue modulo $l$ is
at most $\gcd(q,l)/l+2q/J$ by counting in the given arithmetic
progression. The first list offers at most $n^{b_1}$ values of $y$.
When the gcd term dominates use just the second primary list. Otherwise
use that list and all three auxiliary lists. The expected candidate
count is bounded by
\[
 O(n^{2b_1})\left(\sum_q f_q\frac{\gcd(q,l)}l+
                  n^{3c_1}\sum_q f_q(q/J)^4\right)
 \le f_l n^{2b_1+o(1)}.
\]
Indeed $q\le f_l$ and $3c_1+1+3\sigma_F-4u=-.0002$.

A positive fraction of choices have $\gg f_l$ true hits and at most
$f_l n^{b_1+\lambda/2}$ candidates, by boundedness of the first
count by $f_l$ and Markov's inequality for the second. Fix rotations
preserving this fraction. Their lengths are at most $JU\le10^{-8}W$.
Apply M5 with five components and the four tree tests. The edge
records determine all $A_0Q_i A_i^{-1}$. Fix a successful reference
$(A_i^*)$ in the largest successful group. For each reference
candidate insert $A_0^*x_0$ into the image list for $y$. A true hit
of any member gives a candidate with $x_0=(A_0^*)^{-1}A_0y$, because
\[
                   A_i^*Q_i^{-1}x_0=A_iQ_i^{-1}y.
\]
The count allowed arbitrary $x_0$. Delete lists longer than $n^\lambda$.
At most $f_l n^{b_1-\lambda/2}=o(f_l)$ inputs are lost. The first
entries give a family $\mathcal A$ each hitting the same lists on a
positive fraction of $E=F$.

\lead{Diagonal}
Set $V=vW$, $Z=(1+2v)W$, $\mu=.5$, $s=\lfloor td\rfloor$,
$d'=d+\lfloor\delta d\rfloor$. The normalized logarithm of the
family size is at least $D_0+g_{\rm res}$, where
\[
 D_0=1-(1-\sigma_F+\epsilon)(2\kappa+3\kappa_C)
       -5\omega-\sum_{h=2}^5g_h^{\rm tree}-g_{\rm res}-6\epsilon .
\]
The $6\epsilon$ pays for five history losses and the constant factors
in selection and grouping. In M2 the density factor is $n^{o(d)}$
since the hit sets have positive density and $d=o(|F|)$. The prefix
record has length $p_0\le(.5-t+\delta)d+1$. Thus the M3 diagonal
test is
\[
          D_0>\big((1+\lambda)/2-t+\delta+\eta\big)\omega/a .
\]
It also gives $\log_n L_0\le p_0-D_0T\le
-(\lambda/2+\eta)d+o(d)$ for the unweighted atom bound in M7.
The function $D_0$ is concave on $[a,\sigma_{\max}]$, since
$c_1+\sigma_F$ is constant below one and the nonlinear loss is
proportional to $(1+\epsilon-\sigma_F)/c_1$. Both endpoint checks
give a diagonal margin above $.002639$.

\lead{Near and far correlations}
Let $U_*=q_*/.129$ and $\gamma=a-.0101$. Use the overlap threshold
$(U_*/t)s$ in M8. All main rows have $0<U_*<t$, $q_*<\chi$,
$3t+\delta<.5$ and $d^2/|F|=o(1)$. The ratio of the remaining
target size to the required batch size is at least $n^\gamma$.
Writing $D_{\rm near}=\delta-t+U_*$ for this paragraph only, check
\[
 \begin{aligned}
 \rho_*=0\quad &\Longrightarrow\quad D_{\rm near}<0,\quad q_*>\eta,\\
 \rho_*>0\quad &\Longrightarrow\quad 0<D_{\rm near}<\rho_*<.5,\quad
 \gamma\rho_*>D_{\rm near}+q_*,\quad q_*>\lambda\rho_*+2\eta .
 \end{aligned}
\]
The first line uses direct conditioning on the tested images.
The second retains $\lfloor\rho_*d\rfloor$ positions after
augmenting the record. It uses equality of the two weighted
experiments and the near estimate $n^{-(q_*-\lambda\rho_*)d/2+o(d)}$.
Exactly the first $3,2,2$ rows of the three classes require this
second estimate, leaving $23$ direct rows. The smallest positive
margin in $\gamma\rho_*-D_{\rm near}-q_*$ exceeds $3.48\cdot10^{-8}$.

For the far square the reference and transfer tests are respectively
\[
 \begin{aligned}
 .9807t-U_*&>\lambda/2+2\eta,\\
 \min\{\chi,\gamma(.5-3t-\delta)\}
 &>\max\{1.742t,2t-\lambda/2-\eta\}+\lambda+6\eta .
 \end{aligned}
\]
Here $2x<.0193$. For the second line apply M7 to two independent
copies of the entire resampling procedure with fresh records.
The summed squared kernel bound is $n^{1.742s}+L_0n^{2s}$,
using $4V<10^{12}W$. The margins in the two lines exceed
$7.56\cdot10^{-7}$ and $1.28\cdot10^{-6}$. After excluding a
proportion $n^{-2\eta d+o(d)}$ of prefixes, the reference and error
both save strictly more than $\lambda/2+2\eta$ per $d$. Taking
the square root and paying the width factor $n^{\lambda b/2+o(d)}$,
$b=\lceil d/2\rceil$, leaves strictly more than $\eta$ per $d$.
The augmented near calculation is not used for the far square.

\pg{L2--C3}{Single-valued image lists in the remaining low rows}
Here $m_{\rm tab}$ counts inverse lists, independently of the
batch size $m$ in M7. Use the following parameters with the intervals
and $A,B,x,u$ in A2. For the product test take
$y=2v+.001$ with threshold $g_1$, and for the resampling test take
$y=1+2v$ with threshold $g_2$. Each of the $m_{\rm tab}-1$ products
is charged separately. The volume tests are
\[
   v(1+g_1)^A>2v+.001,\quad v(1+g_2)^A>1+2v,\quad
   v(1+4r)^A>R_4.
\]
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Row&$m_{\rm tab}$&$g_1$&$g_2$&$r$&$\omega$&$l_0$&$\theta$\\
\midrule
L2&2&.01846&.04203&.02003&.043&.0496&.003\\
L3&2&.02196&.05011&.02395&.078&.0996&.008\\
S1&3&.0207&.0471&.0225&.054&.129&.004\\
S2&3&.0243&.0555&.0267&.064&.145&.005\\
S3a&2&.0337&.078&.0376&.106&.1496&.008\\
S3b&2&.0476&.111&.054&.140&.2796&.011\\
C1&4&.0113&.0256&.0118&.025&.089&.0017\\
C2&4&.01524&.03461&.01645&.045&.161&.0065\\
C3&4&.0228&.0519&.0248&.047&.125&.007\\
\bottomrule
\end{tabular}
\end{center}

In the small centralizer case use one history on $F$, with $a'=a$,
$\kappa=\omega/l_0$, $l_i=l_0+.0001i$ for $i=1,2$. Denote the
resulting lists by $I_y$ and the hit sets by $G_A$. Take independent
uniform $A_i$ from the family, indexed from zero, and independently
$s_0\sim\sigma_0$. We will fix $s_0$ before grouping. In S1 and S2
use a word $h$ attaining $f$ and set $P=f/n$, as in C.

\lead{Two lists}
Set $Q_0=1$, $Q_1=s_0$, $E=F\cap s_0 F$. Conditional on the
two permutations, $|E|$ and $|G_{A_0}\cap s_0 G_{A_1}|$ have means
comparable to $n^{2w-1}$, with variance at most the mean plus
$o(1)$ times its square by the first two marginals. Thus with high
probability the true hits occupy a positive fraction of $E$.
A false pair $x_0\ne y$ must satisfy
\[
       y\in I_{A_0 x_0},\qquad
       s_0^{-1}y\in I_{A_1s_0^{-1}x_0}.
\]
There are at most $n^{1+l_2}$ choices after the first test. Given
$s_0^{-1}x_0$ the second test has probability at most
$(1+o(1))n^{l_2}/(n-1)$. Hence the expected number of false pairs
is $O(n^{2l_2})=o(n^{2w-1})$, since $2l_2<2l-1$.

\lead{Three and four lists}
Write $\beta=w$, $\lambda_*=l_0+.001$ for three lists, and
$\beta=2\alpha-1$, $\lambda_*=l_0+.0006$ for four lists.
Set $\rho=n^{-\beta+\lambda_*}$. Remove from every list any inverse
label appearing more than $n\rho$ times across the lists $I_y$.
This removes at most $n^{\beta+l_2-\lambda_*}=o(|F|)$ distinct
labels, since there are at most $n^{1+l_2}$ entries. Each remaining
$y$ satisfies $|\{x_0:y\in I_{A x_0}\}|\le n\rho$ for every $A$.
Continue to use $G_A$ for the reduced hit set. By convexity
\[
 \Ep\left|\bigcap_iG_{A_i}\right|
  =\sum_{y\in F}\Pr(y\in G_A)^{m_{\rm tab}}\gg|F|.
\]
A positive fraction of choices have intersection $G_*$ of size
$\gg|F|$. Put $t_*=s_0hs_0^{-1}$ and $E=F\cap\fix t_*$. For $C$
equal to $F$ or $G_*$ the first two factorial moments of
$|C\cap\fix t_*|$ are $(1+O(n^{-2d_0}))(|C|)_i(f)_i/(n)_i$.
Thus $|E|\sim n^\beta P$ and $|G_*\cap E|\gg |E|$ with high
probability. The minimum powers available here are $.012$ in
the three-list case and $.01$ in the four-list case.

In both cases define a false pair by $x_0\ne y$, $y\in E$ and
$y\in I_{A_i Q_i^{-1}x_0}$ for every $i$. The choices below fix
$E$ pointwise. Counting false pairs uses at most four specified
arrows of $t_*$. Expand over injective assignments of their at most
eight labels under $s_0^{-1}$. Positivity and the initial marginals
give the expectation for a uniform conjugate up to relative error
$O(n^{-2d_0})$. All conditional symmetry arguments in this count
are for that uniform conjugate.

\lead{Three lists}
Take $(Q_0^{-1},Q_1^{-1},Q_2^{-1})=(1,t_*,t_*^{-1}Ht_*)$.
Write $z=t_*x_0$ and $p=t_*^{-1}Hz$. After $z$ is fixed the second
test has at most $n^{\lambda_*}$ choices of $y$. For each $y$ the
first test allows at most $n\rho$ choices of $x_0$. The weight of
$t_*y=y$, $t_*x_0=z$ is $(f)_2/(n)_2$ when $x_0=z$, and
$f(n-f)/(n)_3$ otherwise, with $z\ne y$. Thus the total weight
at $z$ is $O(n^{\lambda_*}P(P+\rho))$.

If $Hz=z$ there are at most $n^{w+o(1)}$ such $z$. If $Hz=x_0\ne z$
the input is determined, giving total $O(n^{\lambda_*}P)$ over all
$z$. Otherwise $Hz$ lies outside $B_*=\{x_0,y,z\}$ since $Hy=y$.
Given the first two arrows, $p=Hz$ has probability at most
$f/(n-|B_*|)$, and $p\in B_*$ has probability at most
$|B_*|/(n-|B_*|)$ by exchangeability off $B_*$. The remaining
choices of $p$ are uniform off $B_*\cup\{Hz\}$. This supplies a
factor $O(P+\rho)$ for the last test. For the false pair count $N$
we get
\[
 \frac{\Ep N}{n^w P}\ll n^{\lambda_*+o(1)}
    (P+\rho+n^{-w}+n^{1-w}(P+\rho)^2)=o(1).
\]
Indeed $P+\rho\ll n^{-c_*}$ with
$c_*=\min(.33,l-\lambda_*)>\lambda_*$ and
$2c_*>1-l+\lambda_*$ in both rows.

\lead{Four lists}
Take
\[
 (Q_0,Q_1,Q_2,Q_3)=(1,t_*,t_*h^{-1}t_*,t_*(h')^{-1}t_*).
\]
The queries are $x_0,z,t_*^{-1}hz,t_*^{-1}h'z$ where
$z=t_*^{-1}x_0$. The same first two weights apply by inversion.
Choices $x_0\ne z$ with $x_0\in\{hz,h'z\}$ cost
$O(n^{\lambda_*}P)$ in total. Let
$j=|\{hz,h'z\}\setminus\{z\}|$. The numbers of $z$ with
$j=0,1,2$ are bounded respectively by $|F|,3f,n$, using the bound on
nontrivial coincidences of $h,h'$. The remaining targets lie off
$B_*$. Given the first two arrows, any $k$ specified targets are
fixed with probability at most $(f)_k/(n-|B_*|)_k$. A preimage in
$B_*$ or equal to a different target costs $O(1/n)=O(P^2)$.
Otherwise after specifying the fixed targets the remaining preimages
are uniform and distinct off $B_*$ and the targets. This gives
$O((P+\rho)^j)$ for the remaining tests, whence
\[
 \frac{\Ep N}{nP^3}\ll
 \frac{n^{\lambda_*}(P+nP(P+\rho)^3)}{nP^3}
 \ll n^{\lambda_*-\beta}+n^{\lambda_*+\alpha-1}
        +n^{4\lambda_*+5-8\alpha}=o(1).
\]
Here $\lambda_*<\min(2l-1,1-h_1)$ and $4\lambda_*<8l-5$.
The latter slack in C1 is $.0016$.

\lead{The common image}
In each construction average first over the independent choices
and use Markov's inequality to fix $s_0$ for which a positive fraction
of tuples have $\gg|E|$ true hits and $o(|E|)$ false pairs.
The rotations have displacement at most $9U+\ell(H)<.001W$.
Group by $A_0Q_iA_i^{-1}$, with a fixed successful reference from
the largest group. For a true hit $y$ of any member, the equations
$A_i^*Q_i^{-1}x_0=A_iQ_i^{-1}y$ again hold with
$x_0=(A_0^*)^{-1}A_0y$. If $x_0\ne y$ this is a false pair for
the reference. Discard all such $y$ for the reference, losing only
$o(|E|)$ points. Every first entry therefore agrees with
$A_0^*|_E$ on a positive fraction of $E$. The common list, domain
and family are all fixed before choosing any test prefix.

\pg{Low stage}{Local inequalities for the single-valued rows}
Set $\mu=.5$, $\eta=.0538t$ and $\eta'=.1288t'$. The primed
parameters concern the large centralizer case. The unprimed
parameters concern the family just constructed.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Row&$t$&$\delta$&$\gamma$&$\mu'$&$t'$&$\delta'$\\
\midrule
L2&.003&.13&.0862&.130&.003&.114\\
L3&.003&.13&.1862&.202&.003&.143\\
S1&.00005&.15&.0004&.030&.003&.17\\
S2&.003&.13&.04&.030&.003&.17\\
S3a&.003&.13&.1&.040&.003&.21\\
S3b&.003&.13&.1&.045&.003&.22\\
C1&.00024&.115&.0028&.025&.0015&.125\\
C2&.001&.10&.03&.030&.0018&.124\\
C3&.001&.10&.03&.030&.0018&.124\\
\bottomrule
\end{tabular}
\end{center}
For two, three and four lists respectively the exponents
$2l-1$, $l+.512-1$, $3l-2$ exceed $x+\gamma$.
In particular $.012>1/88+.0004$ for S1 and
$.01>.007+.0028$ for C1. This gives
$(|E|-d+2m)/m\ge n^\gamma$ in the split application of M7.
Since the common hits occupy positive density and $d=o(|E|)$
the density factor in M2 is at most $O(1)^d=n^{o(d)}$.
Use $V=vW$, $Z=(1+2v)W$. With $M_*=m_{\rm tab}$ the M5 count
and M3 diagonal test give the required check
\[
 \begin{aligned}
 \Delta_s={}&1-M_*((1-a)\kappa+\omega)-(M_*-1)g_1-g_2\\
             &-6\epsilon-(.5-t+\delta+\eta)\omega/a>0 .
 \end{aligned}
\]
Here $M_*+1\le6$ and the list width exponent is zero. In the
partial-hit case transfer the square of the whole off-diagonal
correlation, retaining the indicator $G(w)$ from M2. Split into
near and far terms only in the reference estimate. The inequalities
are $3t+\delta<.5$ and
\[
 \begin{aligned}
 \min\{\chi,\gamma(.5-3t-\delta)\}&>2t+6\eta,\\
 \min\{.129\cdot.838,1-.838-.054\}t&>2\eta .
 \end{aligned}
\]
The first uses the sum over the matrix in M7 also for four lists.
The second uses $x\le.0135$. The final square root is taken once,
after the comparison. For example the first margin in S1 is
$.0004(.5-3\cdot.00005-.15)-2\cdot.00005-6\cdot.0538\cdot.00005
=.0000238$.

\pg{Low stage}{Large centralizers in all rows}
Suppose $c\ge(\omega-r_i)T$ and let $j_0$ attain its maximum.
Use the centralizer counted by $c$. For L1 take the long cycles
obtained in its class. For the remaining L and S rows let
$z=1-h_1-.00015$. Each length $j$ of $H=g^{b_*}$ arises from
original lengths $je$, $e\mid b_*$. Hence it covers at most
$n^{w+o(1)}$ points. The cycles shorter than $n^z$ cover
$o(n)$ points, and each other cycle has length at most $n^w$.
Since $d n^w=o(n)$ there are at least $d$ long cycles.
In both constructions select $\lfloor10^{-6}d\rfloor$ distinct
long cycles and in each one take one cycle of $H^{j_0}$ of length
at least $n^z/10^4$. Their union $E$ has
$dn^z\ll|E|\le dn^w<n^{.885}$. Specifying one root image in
each such cycle determines the whole restriction for a commuter.
The largest group gives a family $\mathcal A$ of logarithmic size
at least $c-10^{-6}d$, all agreeing on $E$. Put $\gamma'=z-.0001$.

In C take $\lfloor n^{.12}/10^4\rfloor$ points in one cycle
of $H^{j_0}$ within the retained long cycle. One root image costs
$1=o(d)$, so the same logarithmic lower bound applies eventually.
Take $\gamma'=.11$ since $.12-x>.11$. In all cases the lists are
singletons with full hits, and $|E|/b\ge n^{\gamma'}$ for
$b=d-\lfloor\mu'd\rfloor$.

\lead{Radii for resampling}
In L1 put $L_i=\sum_{k<i}r_k$ and $b_0=1+\max(L_{\rm old},L_i)$.
Take $V_0=R_K$ when $L_{\rm old}\ge L_i$ and $V_0=R_i$ otherwise.
Use $H_0=10^5$. In the other rows put $b_0=1+ir$,
$H_0=10^4$, and take $V_0=R_i$ for L and S, $V_0=R_{i+1}$ for C.
In all cases $T(V_0W)\ge b_0 T$. Set
\[
       D=2R_i+1+2v,\qquad V_j=V_0+jD .
\]
Find the first $0\le j<H_0$ with
$T(V_{j+1}W)-T(V_jW)\le\theta T$. If there is no such index
use $W'=V_{H_0}W/v$. The finite tests include
\[
      2V_{H_0}<10^{12},\qquad
      V_{H_0}<v(b_0+H_0\theta)^A .
\]
Otherwise set $V=V_jW$ and $Z=V_{j+1}W$. The first ball has
log-volume at least $(b_0+j\theta)T$. The second contains all
$Awa^{-1}$ on $G(w)=1$ by $\ell(a)\le2(R_i+v)W$ for
$a\in\mathcal A$, $\ell(A)\le V$ and $\ell(w)\le W$.

\lead{Full containment}
For L1 set
\[
 \begin{aligned}
 \mu'&=.024,\quad t'=.006,\quad \eta'=.1288t',\\
 \delta'&=a(1-(r_i+\theta)/\omega)-\mu'+t'-\eta'-.0001 .
 \end{aligned}
\]
For the other rows use the preceding table. Since
$c+r_iT\ge\max(ad,\omega T)$ and $r_i+\theta<\omega$,
$c-\theta T\ge a(1-(r_i+\theta)/\omega)d$. Thus the diagonal
and reference tests and the M7 transfer test are
\[
 \begin{aligned}
 a(1-(r_i+\theta)/\omega)&>\mu'-t'+\delta'+\eta'+10^{-6},\\
 .129t'&>\eta',\\
 \min\{\chi,\gamma'\min(\mu',1-\mu'-t'-\delta')\}&>t'+4\eta' .
 \end{aligned}
\]
Here $0<t'<\mu'\le.5$, $\delta'>0$, $\mu'+t'+\delta'<1$.
All $207$ L1 subrows violate the stronger restriction
$t'+\delta'<\mu'$. The use of all $b$ positions in M7 is essential.
The deduplicated list length for the two suffixes is at most
$\lfloor\mu'd\rfloor+\lfloor t'd\rfloor+j'-d$ at degree
$j'\le d+\lfloor\delta'd\rfloor$. This is below $d$ even when
the whole prefix has more than $d$ positions. The full-hit lists
determine the extra images given the record. Use nonnegativity
of the conditional mean of the entire correlation before removing
the weight and separating the diagonal. Retain $G(w)$ in the
first-moment comparison. This calculation never applies the full
containment estimate to a partially hit list.

\pg{Low stage}{Powers and the radius of the retained law}
In the following tests use $(\delta,\eta,p)$ in the small case and
its primed version in the large case. Keep the given main-row $p$
in L1. Compute all other powers by
\[
 p=\max\left\{100,\ 
  2\left\lceil1+\frac{\delta+.00011}{\eta}\right\rceil,\
  \left\lceil1+\frac{\chi(1+\delta)+\delta+.0001}{\eta}\right\rceil
       \right\}.
\]
Take $k=\lceil(1+(\delta+.0001)/\eta)/2\rceil$ in L1 and
$k=\lceil p/4\rceil$ elsewhere. Check separately
\[
 \begin{gathered}
 p\ge100,\quad 0<\eta<2\chi,\quad
 (p-1)\eta>\delta+\chi(1+\delta),\\
 (\lfloor p/2\rfloor-1)\eta>\delta+.0001,\quad
 (2k-1)\eta>\delta+.0001,\quad k/(1.424^2p)<v^2 .
 \end{gathered}
\]
These strict checks include the effect of rounding $k$. Use a
single law of $Au$ throughout the move from $d$ to
$d'=d+\lfloor\delta d\rfloor$. M12 adds exceptional prefix
proportions to the squared norm estimate. When the prefix is longer
than $d$ it uses the earlier degree already reached in that same
recursion. The fixed margins absorb the summation over $O(d)$
degrees. M12a uses only $d$ specified images at the two ends.
M12b and M12c use the full power to retain the law, both halves for
conditional mass, and the separate auxiliary power for coverage.

For a small centralizer use the multiplier
\[
 C_s=\max\left\{1.424\sqrt{2p(.703^2+1.22v^2)},\
        R_{\rm keep}/v,\ (1+2v)/v\right\},
\]
where $R_{\rm keep}=R_K$ in L1 and $R_4$ otherwise.
For a large centralizer use
$C_b(j)=1.424\sqrt{2p'}(V_j+.703)$.
The new $W'$ is $W$ times the applicable multiplier. Test
\[
 \begin{aligned}
 C_s&<(1+L_{\rm old})^A(1+\delta-\epsilon)^B,\\
 C_b(j)&<(b_0+j\theta)^A(1+\delta'-\epsilon)^B,\qquad
                    vC_b(j)\ge V_j .
 \end{aligned}
\]
For rows other than L1 use $L_{\rm old}=0$ here. In the second
test the maximum of $(V_0+.703+jD)/(b_0+j\theta)^A$ over real
$j\ge0$ occurs at
\[
 j_*=\max\{0,(b_0D-A\theta(V_0+.703))/((A-1)\theta D)\}.
\]
Substitute and square for a rational test. The last inequality
follows from $2p'\cdot1.424^2v^2>1$. The resulting bounds on the
squares of the required multipliers divided by the squares of
the allowed ones are rounded up below.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Row&$p$&$p'$&Small&Large\\\midrule
L2&1616&594&.00183&.39997\\
L3&1616&744&.02107&.07462\\
S1&111608&884&.33281&.03756\\
S2&1616&884&.07149&.11743\\
S3a&1616&1090&.09129&.00791\\
S3b&1616&1142&.09129&.00423\\
C1&17832&1298&.01138&.02919\\
C2&3724&1074&.06006&.02426\\
C3&3724&1074&.10639&.08365\\\bottomrule
\end{tabular}
\end{center}
For L1 the separate calculation in \texttt{check\_L1.py}
parses the same raw rows. The reciprocal ratios exceed $1.01053$ and $1.94659$
respectively over the $30$ main rows and $207$ subrows.
Thus the intended budget uses the actual volume lower bounds at
$vW'$ and $d'/d\ge1+\delta-\epsilon$ (or its primed version).
On changing range use M12c and repeat the stopping and witness tests.
All rows have $A\ge10$, $B\ge44$, $Ax>.0135$, so the subsequent
$(10,44)$ budget fits term by term. The numerical checks concern
the displayed sufficient conditions. Their interpretation as a
uniform iteration still depends on the entry, conditional
resampling, and later range estimates for the same displacement
vector.

\section{Middle and high fixed-point ranges}\label{v3:middle}
Throughout this section $T=T(W)$. By (M) every image of a fixed input in $\Omega_d$ occurs in the ball, so $T\ge\log_n(n)_d=(1-o(1))d$ and $L=o(T)$. The local parameter $r$ differs from the exponent of the pair radius.

\pg{M9}{Relabelled matchings}
Let $h\in\calB_W$ be the witness for the range. Match consecutive points on each cycle, leaving one uncovered on each odd cycle. The covered fraction $\theta$ is at least $.66$ in the middle ranges, as $h$ fixes $o(n)$ points, and at least $.32\cdot2/3$ in the high range by the support test. Use independent relabellings by the original $\sigma_0$ to obtain $m$ colours, three in the middle ranges and twenty in the high range. Set $B=(m-1)\theta$, $R_*=\lceil4L\rceil$. From $z$ count paths of length $R_*$ with distinct vertices and successive colours different. Give each weight $(m\theta)^{-1}B^{1-R_*}$, writing $P_z(y)$ for the weight ending at $y$ and $Z_z=\sum_yP_z(y)$. Two specified paths read at most $4R_*+4\le d_0$ images per colour, so nonnegative moments through order two transfer with relative error $o(1)$ from independent uniform relabellings.

Deleting $O(R_*)$ points in the uniform model changes the probability of a fresh matching step by $O(R_*/n)$, whence $\EE Z_z=1+O(R_*^2/n)$. Condition on a first path. After stripping the common coloured prefix of a second path, let $U_k,I_k,J_k$ denote expected continuation weights outside the first path, inside by a new edge and inside by a specified edge of the first path. The second path cannot repeat its edges. At most two specified edges are available from $I$ and one from $J$. Hence
\[
\begin{aligned}
 U_{k+1}&\le(1+O(R_*/n))(U_k+I_k+J_k),\\
 I_{k+1}&\le O(R_*/n)(U_k+I_k+J_k),&
 J_{k+1}&\le(2I_k+J_k)/B .
\end{aligned}
\]
At divergence $I_0=O(R_*/n)$ and $J_0=0$. Up to $O(R_*/n)$, $U_0$ is at most $(m-1)/m$ for immediate divergence or $(m-2)/(m-1)$ later. Since $B\ge1.32$, the maximum $M_*$ of the total weight gives $I_k+J_k=O(R_*/n)(1+M_*)$. Substitution and summation yield $M_*=O(1)$ and $U_k\le U_0+O(R_*^2/n)$.

A common segment of length $j\ge1$ contributes $(m\theta)^{-1}B^{1-j}$. Coincidence to the end costs $O(B^{-R_*})=o(1/n)$. Equal endpoints require an inside state. Summing gives
\[
 \EE Z_z^2\le\frac{m-1}m+
 \frac{m-2}{(m-1)m\theta(1-1/B)}+o(1),
 \qquad \EE\sum_yP_z(y)^2=O(R_*/n).
\]
Use $C=1.71$ and $1.30$ respectively as strict upper bounds for the first expression. The average over $z$ of $2Z_z/C-Z_z^2/C^2$ has expectation at least $1/C-o(1)$ and is bounded above by one. With probability bounded away from zero it exceeds $.57$ or $.73$, respectively. By Markov we can also arrange $\sum_{z,y}P_z(y)^2=O(R_*)$. Keep components in which at least $.01$ of the starting points have $Z_z>.001$. Discarded components together contain at most $.01n$ such starting points, and $2Z_z/C\le.002$ at the other points. The retained components cover more than $.55n$ and $.68n$, respectively. By Cauchy--Schwarz each contributes at least $.01(.001)^2$ to the squared sum, so $O(L)$ representatives suffice.

For $b\in\calB_W$ record its conjugations of the $m$ relabelled witnesses and its images of the representatives. The quotient of two candidates commutes with all the witnesses and fixes the representatives, hence fixes the retained components pointwise. A nonidentity quotient contradicts the fixed-point threshold in the middle ranges or the support test in the high range. The record is injective. Some one witness thus yields at least $n^{.333T}$ or $n^{.049T}$ different conjugates, respectively, each in $\calB_{5W}$ and with the original number of fixed points.

\pg{M10}{Three middle ranges}
Use a witness fixing at least $n^{1-\alpha}$ points and the tested upper bound $n^{1-\beta}$ for nonidentity elements. Put $t=.2499$, $s=\lfloor td\rfloor$, $d'=d+\lfloor\delta d\rfloor$, $I=1+\delta-t$, $\chi=.25$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Range & $\alpha$ & $\beta$ & $\delta$ & $u_0$ & $\eta$ & $p$\\\midrule
I & $.129$ & $.055$ & $.15$ & $.005$ & $.00006$ & $7311$\\
II & $.055$ & $.0003$ & $.23$ & $.04$ & $.0000025$ & $215402$\\
III & $.0003$ & $.000005$ & $.235$ & $.059$ & $.000000072$ & $7565975$\\\bottomrule
\end{tabular}
\end{center}
If $T(7W)>1.215T$, take $7W$ as the next radius since $1.215^{10}>7$. Otherwise, for $d<j\le d'$ take $i=j-s$, $p_0=0$, $b=i$, $E=[n]$, the original point as table value and the family of conjugates above. The independent sample $A$ is uniform on $\calB_W$. The inclusion cost is at most $n^{\alpha i+o(d)}$. On the good event for $w$, $z=Awv^{-1}$ belongs to $\calB_{7W}$. The basic redraw of $(A',v')$ given $w,z$ is independent of $u$.

Use the diagonal and near estimates of M2--M3, with threshold $2u_0s$ common labels. An overlap of at least $2u_0s$ supplies either $u_0s$ loops or $u_0s$ nonloop arrows up to rounding. In the latter case retain a third with disjoint endpoints. The near calculation needs at most $i+u_0s+O(1)<d$ labels. Even at $x=1/54$ the saving at a prescribed new endpoint is at least $.981$, with $.981/3>\beta$. For far pairs first take the square under the unweighted redraw. With $\pi=(A')^{-1}A$ the square needs only $4s\le d$ images. For each uniform relabelling $r$, the sum of $|\varphi(X)\varphi(Y)|$ over $r^{-1}\pi r X=Y$ meeting the far test is at most one by Cauchy--Schwarz. The square of this sum bounds the absolute coefficients after averaging, giving additive error at most $n^{-\chi d}$. Use Lemma~\ref{v3:pattern} on the signed uniform square, extending the vector by zero at the prefix. This extension preserves harmonicity. Here $2x\le1/27<.054$. Apply the weight only after taking the square, using its second moment.

The proposed savings divided by $d$, up to $o(1)$, are
\[
 .333-.215-\alpha I,\qquad \beta u_0t,\qquad
 (1-2u_0-.054)t/2-\alpha I,\qquad \chi/2-\alpha I.
\]
Each exceeds $\eta$. The same law of $Au$ must work throughout M12. With $X_{d'}^2\le n^{-\eta d}$, the column estimate in M12a gives relative error at most $2n^{d'-d-(p-1)\eta d}$. Take
\[
 p=2+\left\lceil(\chi(1+\delta)+\delta+.001)/\eta\right\rceil,\qquad
 W'=1.424\sqrt{2p}\,(1+.703)W.
\]
Both halves have relative error $o(1)$, the full law meets the required accuracy, and $W'/W<(1+\delta-10^{-5})^{44}$. Conditional mass is handled by M12b$'$ using this full law.
\pg{M10a}{Two selection procedures and their stopping rules}
A nonidentity element of $\mathcal B_W$ now fixes at least $n^{1-a_0}$
points, where $a_0=.000005$. By M9, twenty colours give at least
$n^{.049T}$ distinct conjugates in $\mathcal B_{5W}$. Retain these
conjugates without translating them yet.

Start at $a=a_0$ and set
\[
             r=1.7(a_0/a)^{1/5}.
\]
If some centre in the current family has a proportion greater than
$n^{-300ar^2T}$ of members agreeing with it on more than $n^{1-a/2}$
positions, keep exactly those members, record the centre, halve $a$
and recompute $r$. The centre belongs to its own neighbourhood.
At every stage the cumulative logarithmic loss divided by $T$ is at most
\[
            \sum_{j\ge0}300a_0(1.7)^2\,2^{-3j/5}<.016 .
\]
Thus at least $n^{.033T}$ members survive. After each selection some
surviving member differs from the recorded centre. Their quotient lies
in $\mathcal B_{10W}$ and fixes more than $n^{1-a}$ points for the updated
$a$. The small-support test implies $aL\ge\log(1/.68)>.38$.
Consequently the procedure terminates.

If a selection occurred, left multiply all surviving members by the
inverse of the last centre. Otherwise leave the family unchanged.
We obtain $\mathcal C\subset\mathcal B_{10W}$, each member fixing at
least $n^{1-a}$ points. Each centre has a proportion at most
$n^{-300ar^2T}$ of partners agreeing on more than $n^{1-a/2}$ points,
since simultaneous left translation preserves agreement. In particular,
\[
 .38/L\le a\le .000005,\qquad r=O(L^{1/5}),\qquad
 ar^2\le1.445\cdot10^{-5}.
\]

\lead{Common fixed points}
Start with $E=[n]$, put $E_v=E\cap\fix(v)$, and define
$\epsilon=.008a/r$, $\delta=n^{-2arT}$. If a proportion greater than
$\delta$ of ordered pairs satisfies
\[
            |E_v\cap E_{v'}|> n^\epsilon |E_v|\,|E_{v'}|/|E|,      \tag{21}
\]
choose a member $v$ with a proportion greater than $\delta$ of such
partners, keep only these partners, and replace $E$ by $E_v$.
Each selection multiplies the lower bound on the fixed-point density
of every surviving member in the new reference set by $n^\epsilon$.
The initial lower bound is $n^{-a}$, so at most $125r$ steps are possible.
The additional logarithmic loss is at most $250ar^2T<.0045T$.
Denote the resulting family by $\mathcal A$, of size at least $n^{.028T}$.

\pg{M10b}{Removing members with too many bad partners}
Still writing $E_v=E\cap\fix(v)$, each change of reference set retained
a fraction at least $n^{-a}$. Hence
\[
 |E_v|\ge n^{-a}|E|,\qquad |E|\ge n^{1-125ar},\qquad
 |E_v|\ge n^{1-(125r+1)a}.
\]
At most a fraction $\delta$ of ordered pairs satisfies (21).
For each centre the fraction of partners from the first type of bad
pair is at most $n^{-50ar^2T}\le\delta$, accounting for the second
selection loss. Together the two types comprise at most a fraction
$2\delta$ of all pairs, including equal members.

\lead{Choosing an interval of slow growth}
Beginning at $V=W$ take $\lceil10/(a^{1.18}r)\rceil$ consecutive
intervals of length $14W$. If every interval satisfies
\[
                  T(V+14W)-T(V)>.1arT ,
\]
the final volume parameter is at least $T/a^{.18}$ at radius at most
$130W/a^{1.18}$. This is the volume update of M12c. Otherwise fix a
left endpoint $V$ with increment at most $.1arT$.

Before sampling, remove members with more than $8\delta|\mathcal A|$
bad partners. This removes at most a quarter of the family.
Keep the notation $\mathcal A$ for the remaining members, each with
at most $12\delta|\mathcal A|$ bad partners.

Draw independently $A$ uniformly in $\mathcal B_V$, $v$ uniformly in
$\mathcal A$, and $u,w_1,w_2\sim\sigma$. Put $w=w_1w_2$, $z=Awv^{-1}$ and $\calD=\{\max(\ell(w_1),\ell(w_2))\le2W\}$. Retain the full sampling space. Redraw $(A',v')$ independently conditional on $w_1,w_2,z$, without reading $u$. For fixed $w_1,w_2$ satisfying $\calD$ we have $z\in\calB_{V+14W}$. For each $z$ a choice of $v$ determines $A$, so a fibre of size $m_z$ has at most $12\delta|\mathcal A|m_z$ ordered bad pairs. Its probability is $m_z/(|\calB_V||\mathcal A|)$ and the probability of each pair in that fibre is $m_z^{-2}$. Summing yields
\[
 \Pr((v,v')\text{ bad}\mid w_1,w_2)
 \le12\delta|\calB_{V+14W}|/|\calB_V|\le12n^{-1.9arT}. \tag{22}
\]
This bound is only used on $\calD$.
\pg{M11}{A mean-square estimate for long prefixes}
Take $s=\lfloor.10d\rfloor,\ d'=\lfloor rd\rfloor$. For $d<j\le d'$
put $i=j-s$, which may exceed $d$. For a set $H$ write
$\rho_H=(|H|)_i/(n)_i$. We first prove an absolute error bound valid
even for very small sets.

Suppose the images of at most $2s$ labels under $u$ have been prescribed.
On the $N$ remaining inputs and outputs the conditional law still has
relative error $O(n^{-2d})$ for at least $d-2s$ images. For every
subset $H'$ of the remaining target and uniform $i$-tuple $P$ of
remaining inputs,
\[
 \left\|\Pr_u(uP\subset H')-\frac{(|H'|)_i}{(N)_i}\right\|_{2,P}
                       \le n^{-.18d}.                             \tag{23}
\]
Take an independent copy $u'$ and let
$Y=|u^{-1}H'\cap(u')^{-1}H'|/N$, $\mu=(|H'|/N)^2$.
The square of the left side is the expectation of
$P_i(Y)=(NY)_i/(N)_i$ minus its expectation for independent uniform
bijections. This follows by expanding the square, since the average
over $P$ for a single bijection is exactly the stated density.

Set $k=2\lfloor.39d\rfloor$. Expanding each monomial moment through
order $k$ requires at most $k$ input labels, so the discrepancy of
each such moment is $O(n^{-2d})$. In the uniform model the intersection
size is hypergeometric. Expose the second set successively. Coupling
two choices by a transposition shows that the conditional expectations
at each step have range at most one. Bounded differences and integration
of the tail give
$\mathbb E_*|Y-\mu|^k\le(Ck/N)^{k/2}$.
Since $k$ is even, transfer costs at most $O(2^k n^{-2d})$.

Expand $P_i$ around $\mu$. Its coefficients have absolute sum at most
$2\cdot 2^i$, since $N^i/(N)_i=1+o(1)$ and
$|\mu-j/N|\le 1$ for $0\le j<i$. Expand the lower degrees back into
monomials. Since $|Y-\mu|\le1$, the absolute $k$th moment controls all
higher degrees. The two expectations differ by at most
\[
       O(4^i)\left((Ck/N)^{k/2}+n^{-2d}\right).
\]
Here $i\le rd=O(L^{1/5}d)$ and $d\le n^{1/54}$, so $4^i=n^{o(d)}$.
Taking the square root gives (23).

\panel[light]{The moment order satisfies $k\le d-2s$, with
$.78(1-1/54)/4>.18$. Only the low moments are transferred.
The prefix itself may be longer than $d$.}

\pg{M11a}{Inserting a weight with two independent relabellings}
Put $f(Y)=\EE[U_{Au}\varphi\mid AuP=Y]$, taking zero on null outputs. This has norm at most one. Write
\[
 L_v(Y,w)=\frac{\ind_{Y\subset wE_v}}{\rho_{E_v}},
 \qquad Z(Y)=\EE_{w_1,w_2,v}\ind_{\calD}L_v(Y,w).
\]
For $H=E,E_v$ we have $\rho_H^{-1}\le2n^{(125r+1)ai}\le2n^{.0024d}$, since $i^2/|H|=o(1)$ and $(125r+1)ar<.0024$. Apply (23) to an inverse relabelling and divide by $\rho_H$. This bounds the $L^1$ error in the normalized inclusion probability on uniform $Y$ by $n^{-.17d}$. Holding $w_1$ fixed allows the input $w_1^{-1}Y$, and holding $w_2$ fixed allows the target $w_2H$. Thus for $j=1,2$,
\[
 \left\|\EE[\ind_{\ell(w_j)>2W}L_v(Y,w)]-\Pr(\ell(w_j)>2W)\right\|_{1,Y}
 \le n^{-.17d}.
\]
The estimate without a tail indicator holds as well. By (M) and a union bound, $Z\ge1-.703^2/2$ up to a nonnegative loss of mean at most $3n^{-.17d}$. Consequently $\Pr_Y(Z(Y)<1/2)=O(n^{-.17d})$.

In $\EE\langle f(AuP),U_{Au}\varphi\rangle$ insert the factor
$\ind_{Z(uP)\ge1/2}\ind_\calD L_v(uP,w)/Z(uP)$ with zero at a zero denominator. Its mean for fixed $u,P,A$ equals the first indicator. The cost is at most $e_P=\Pr_u\{Z(uP)<1/2\}$ with $\EE_P e_P=O(n^{-.17d})$. On the support of $L_v$ we have $AuP=zw^{-1}uP$. Condition first on $u,w_1,w_2,z$, pull the first vector outside the conditional mean and bound the reciprocal factor by two before expanding the square. The inner vector vanishes unless $uP\subset wE$. Cauchy--Schwarz gives
\[
\begin{split}
 M_P(\varphi)\le e_P
 &+2\left(\EE_{u,w_1,w_2}
       \frac{\ind_{uP\subset wE}}{\rho_E}\right)^{1/2}\\
 &\quad\cdot\left(\EE_{u,w_1,w_2,z}
   \ind_\calD\rho_E
     \|\EE_{A,v\mid w_1,w_2,z} L_v(uP,w) U_{Au}\varphi\|^2\right)^{1/2}.
\end{split}\tag{24}
\]
The quantity under the first root has mean absolute deviation from one at most $n^{-.17d}$ by (23). In the second square retain $\ind_\calD$. The conditional redraw gives, for
\[
 H=w(E_v\cap E_{v'}),\quad \pi=(A')^{-1}A=w(v')^{-1}vw^{-1},
 \qquad B=\rho_E/(\rho_{E_v}\rho_{E_{v'}}),
\]
the operator compressed to the prefix complement
\[
        B\,\EE_u[\ind_{uP\subset H}U_{u^{-1}\pi u}].\tag{25}
\]
The fibre distribution here is independent of $u$.
\pg{M11b}{Transfer of the entire matrix for good pairs}
For any pair $B\rho_H\le2n^{ai}$, since $|H|$ is at most the smaller
of the two sizes $|E_v|,|E_{v'}|$ and $|E_v|\ge n^{-a}|E|$.
For bad pairs average directly over $P$, using
$\Pr_P(uP\subset H)=\rho_H$ for each $u$. By (22) the average norm of
the bad-pair contribution is at most
\[
        24 n^{ai-1.9arT}\le n^{-.8ard},
\]
where $T\ge(1-o(1))d$. For good pairs, failure of (21) and the falling
factorial estimates imply
\[
           B\rho_H\le2n^{\epsilon i},\qquad
           |\fix(\pi)|\le n^{1-a/2}.
\]
The bound $(|H|)_i\le |H|^i$ suffices even for small $H$. Under uniform
$u$, conditional on $uP\subset H$, the quotient $\pi$ fixes $uP$ and
its action on the complement is conjugated by a uniform bijection.
The contribution is zero if the event is impossible. Otherwise, by H1,
the unweighted conditional norm on harmonic vectors is at most
\[
       \left(\frac{n^{1-a/2}}{n-i}+
        \frac{s}{n-i-s}+2\left(\frac{s}{n-i-s}\right)^{1/3}\right)^s
               \le 2n^{-as/2}.
\]
This holds even when $aL$ stays bounded, since $s$ times the relative
error of the parenthesis compared with $n^{-a/2}$ tends to zero.
Including the weight gives a total good-pair norm in the uniform model
of at most $4n^{\epsilon i-as/2}\le n^{-.04ad}$, by
$\epsilon i\le.008ad$ and $ad\to\infty$.

\lead{Transfer on suffixes}
Fix $w,z,A,v,A',v'$. Given suffixes $X,Y$, prescribe the images of
their union under $u$, using at most $2s$ labels. Retain assignments
with $\pi uX=uY$, and denote their total probability under uniform
relabelling by $p_{XY}$. Apply (23) to $P$, deleting the used images
from $H$. By the triangle inequality and the relative error for the
specified images, the root-mean-square error over $P$ of the unweighted
matrix entry is at most
\[
                      (n^{-.18d}+O(n^{-2d}))p_{XY}.
\]
Extend both matrices by zero when $P$ meets $X$ or $Y$. The unconditional
root-mean-square bound can only decrease. As $\sum_Yp_{XY}\le1$, taking
the square root of the sum of squares over the suffix pairs costs at most
$n^{s/2}$. Also $B\le4n^{2(125r+1)ai}\le n^{.0049d}$.
After averaging over good pairs, the root-mean-square Frobenius norm
over $P$ of the transfer error is at most $n^{-.12d}$. This controls
the operator error without assuming pointwise accuracy for long prefixes.

\pg{M11c}{An exceptional set uniform in the vector}
By Markov's inequality, outside a fraction at most $n^{-.03ad}$ of
prefixes, the error $e_P$ in (24) is at most $n^{-.05d}$, its first
square root at most $2$, the bad-pair norm at most $n^{-.1ad}$, and the
good-pair transfer error at most $n^{-.05d}$. For every remaining $P$ and
every harmonic unit vector,
\[
                 M_P(\varphi)\le n^{-.015ad}.                     \tag{26}
\]

For clarity, $\sum_Yp_{XY}^2\le\sum_Yp_{XY}\le1$, explaining the
$n^{s/2}$ factor above. Even as $a\to0$,
\[
        -.18+.0049+.05=-.1251<-.12 .
\]
The mean insertion error and the mean absolute deviation from one of
the quantity under the first square root are each $O(n^{-.17d})$.
The mean bad-pair norm is at most $n^{-.8ard}$ and the root-mean-square
transfer error at most $n^{-.12d}$. Applying Markov's inequality to these
scalar quantities or norms bounds the sum of the exceptional fractions by
\[
 O(n^{-.12d})+n^{-.17d}/3+n^{-(.8r-.1)ad}+n^{-.14d}
                        \le n^{-.03ad}.
\]
On the remaining prefixes, (24) gives
\[
 M_P(\varphi)\le n^{-.05d}+
      4\big(n^{-.1ad}+n^{-.04ad}+n^{-.05d}\big)^{1/2}
                  \le n^{-.015ad}.
\]
Here $ad\ge .38d_0/L\to\infty$. For each level the exceptional prefixes
are chosen before the vector, so the estimate is simultaneous in all
harmonic directions.

\pg{M12c}{Cost in the high range}
If there is no slow interval, the final radius is bounded by
$130W/a^{1.18}< (a^{-.18})^{10}W$ and the volume parameter has increased by a factor greater than $a^{-.18}$. In the other case write $V=(1+14h)W$, with $h$ the number of preceding fast intervals. Then $T(V)\ge (1+.1arh)T$. Only the next interval enters (22).

For the common law of $Au$, the row recursion gives
$X_{d'}^2\le n^{-4d}+2d'n^{-.015ad}\le n^{-.01ad}$ because $\log_n d'=o(ad)$ even at $a=.38/L$. With $p=\lceil300d'/(ad)\rceil$ and $W'=1.424\sqrt{2p}(V+.703W)$, the full Gram power has relative error at most $n^{-2d'}$ and each half has relative error $o(1)$, by multiplying the norm bounds by $(n)_{d'}$. The second moment argument of M12b$'$ applies with $C=V/W+.703$. Since $W'>V$,
\[
 \frac{W'/W}{(T(W')/T)^{10}}
 \le1.424\sqrt{2(300r/a+1)}
 \left(1.703+\frac{140}{ar}\frac{9^9}{10^{10}}\right)
 <(.999r)^{44}\le(d'/d)^{44}.
\]
Indeed the maximum of $z/(1+z)^{10}$ on $z\ge0$ is $9^9/10^{10}$. Check the strict inequality at $a_0$ by squaring. As $a_0/a$ grows the left side of the strict comparison grows at most as its power $1.4$ and the right side as its power $8.8$. Both updates individually cost at most $L^{O(1)}$ in radius, by $aL>.38$. This calculation presupposes that each use of the conditional row estimates and the full-law transfer is valid for the current data.

\section{Recovering several coordinates and lifting the trace}\label{v3:trace}

Write $G=A_n$, $L=\log n$ and $\Omega_j$ for the ordered injections
of $[j]$ into $[n]$. Use counting measure on $V_j=\mathbb C^{\Omega_j}$.
Write $P_j(g)e_X=e_{gX}$ and extend representations linearly to laws.
Use $\check\nu$ for the inverse law and $\nu^{*p}$ for convolution powers.
We use the unnormalised quantities
\[
 T_j(\nu)=\tr P_j(\nu),\qquad
 C_j(\nu)=\|P_j(\nu)\|_{\rm HS}^2=T_j(\check\nu*\nu).
\]
A function on injective tuples is harmonic if the sum over each
coordinate, with the others fixed, is zero. Write $W_j$ for this
space and $W_0=V_0=\mathbb C$. The same definition applies on a
subset of the labels.

\subsection{From volume and tuple accuracy to a collision law}
Let $S=S^{-1}$ generate $G$. For a unit vector $v$ in a finite direct
sum of real left regular representations set
\[
 c_0=\max_{s\in S}\|sv-v\|,\qquad
 \ell(g)=\|gv-v\|/c_0,\qquad
 R_v(\nu)=\big(\EE_{g\sim\nu}\ell(g)^2\big)^{1/2}
\]
when $c_0>0$. The triangle inequality and orthogonality give
$\ell(gh)\le\ell(g)+\ell(h)$ and $\ell(g^{-1})=\ell(g)$.
In particular, $R_v$ is subadditive under convolution.

\begin{lemma}\label{v3:recover}
Let $k\le t\le n^{.1}$ be positive integers. Suppose a law $\sigma$
has entrywise relative error at most $n^{-\chi k}$ from the uniform
matrix on $\Omega_k$, with fixed $\chi>0$. Let $\mu$ be uniform on
$\mathcal A\subset G$, where
\[
 \log_n|\mathcal A|\ge 5t/2,\qquad
 |\{z:az=a'z\}|\le .52n\quad(a\ne a'\text{ in }\mathcal A).
\]
Assume $R_v(\mu),R_v(\sigma)\le W$. For sufficiently large $n$, in
either of the following ranges there is a symmetric probability law
$\beta$ with positive semidefinite averages in every unitary
representation and $C_t(\beta)\le2$. Its displacement satisfies
\[
 R_v(\beta)\ll
 \begin{cases}
 WL\sqrt t & k=\lceil500L\rceil,\\
 WL^{3/2}\sqrt{t/k} & k\ge d_0=\lceil1000L^2/\log L\rceil .
 \end{cases}
\]
\end{lemma}

\begin{proof}
Put $m=2t$ and take $s=1$ in the first range,
$s=\lfloor k/(100L)\rfloor$ in the second. Fix $k<j\le t$ and
write $i=j-s$. Some prefixes can have length $i<k$. When $t=k$,
the initial norm bound below suffices and the prefix estimates can
be skipped.

\lead{Resampling} For $P\in\Omega_i$, write $[P]$ for its label set.
Let $\varphi$ be a harmonic unit vector on the $s$-tuples in the
complement of $[P]$, extended by zero. Write $U_y=P_s(y)$ and put
\[
 M_P^\lambda(\varphi)=\EE_{y\sim\lambda}
       \|\EE[U_y\varphi\mid yP]\|^2 .
\]
Take $y=ag$, with $a\sim\mu$, $g\sim\sigma$ independent, so
$\lambda=\mu*\sigma$. Given $g$, draw a uniform $m$-set $C$ containing
$[gP]$, independently of $a$. Draw $a'$ independently of $a$
conditional on $C$ and the common restriction to $C$, using the
conditional law of $a$. With the restriction averaged out, put
\[
 F(C)=\EE[U_{(a')^{-1}a}\mid C].
\]
This is the average of $B^*B$ for $B=\EE[U_a\mid C,a|_C]$.
Thus $0\preceq F(C)\preceq I$ and $\|F(C)\|_{\rm HS}\le n^{s/2}$.
Revealing $g,C,a|_C$ determines $yP$. Conditional Jensen gives
\[
 M_P^\lambda(\varphi)
 \le \langle\varphi,Z_\sigma(P)\varphi\rangle,\qquad
 Z_\sigma(P)=\EE_{g,C}U_g^* F(C)U_g .
\]

\lead{Averaging over supersets} Write $Z_*(P)$ for the same field with
$g$ uniform on $S_n$. We show that
\begin{equation}\label{v3:inclusion}
 \big(\EE_P\|Z_\sigma(P)-Z_*(P)\|_{\rm HS}^2\big)^{1/2}
 \le n^{s/2}\left(n^{-\chi k}
 +\exp\left(-\frac{(k-2s+1)(m-i)}{2m}\right)\right).
\end{equation}
Here $P$ is uniform and the fields depend only on $[P]$.
On $u$-sets use uniform probability and filter the functions by the
span of $f_B(C)=\ind_{B\subseteq C}$ for $|B|\le r$. Let $D_u$
average over $u$-sets containing the given $(u-1)$-set. Its adjoint
averages over deletions. For $|B|=r\le u$ the two actions, on their
respective input levels, give
\[
 \begin{aligned}
 D_u f_B&=(1-r/(n-u+1))f_B+
            (n-u+1)^{-1}\sum_{a\in B} f_{B\setminus\{a\}},\\
 D_u^*f_B&=(1-r/u)f_B .
 \end{aligned}
\]
Both maps preserve the filtration and hence also the orthogonal
differences between consecutive filtered spaces. Modulo the preceding
space, $D_u^*D_u$ acts by $(1-r/u)(1-r/(n-u+1))$, so this is exactly
the squared norm multiplier on degree $r$. A degree exceeding the
output level vanishes. Applying the descent from $m$ to $i$
entrywise to $F$, degrees $r\ge k-2s+1$ have norm multiplier at most
$\exp(-(k-2s+1)(m-i)/(2m))$. The difference of the two relabelling
averages is contractive. It vanishes on invariant vectors and is the
$\sigma$-average on their orthogonal complement.

For degrees at most $k-2s$, the field space is spanned by $f_B$
times matrix units. Each such vector uses at most $|B|+2s\le k$
labels. The relabelling action on fields is
$H(C)\mapsto U_g H(g^{-1}C)U_g^*$, and its inverse is used in
$Z_\sigma$. Mapping ordered lists of the labels to the relabelled
vectors gives a surjective intertwiner $T$ from a direct sum of tuple
modules of lengths at most $k$ onto this filtered space. Replacing
$T$ by $(TT^*)^{-1/2}T$ makes its adjoint an isometry. Completing an
input to length $k$ and summing over output completions preserves the
relative error bound at every smaller length. After subtracting the
uniform matrix, the absolute row and column sums are at most
$n^{-\chi k}$, giving the same operator norm bound, also for the
adjoint. This proves \eqref{v3:inclusion} for every relevant $i$.

\lead{The uniform reference} Conditional on $gP,C,a,a'$ in the
reference experiment, $(a')^{-1}a$ fixes $gP$ pointwise and $g$
is uniform on the remaining bijections. Thus the reference on the
complement is an average of uniform conjugations on $N'=n-i$ labels.
For every fixed $C$, the probability of $a=a'$ equals the number
of nonempty restriction fibres divided by $|\mathcal A|$. It is at
most $(n)_m/|\mathcal A|\le n^{-t/2}$, where $(n)_m$ denotes a
falling factorial. Otherwise the permutation on the complement
has $f\le .52 n$ fixed points.

For a permutation with $f$ fixed points on $N'$ labels, the uniform
conjugation average on harmonic $s$-tuples has norm at most
\begin{equation}\label{v3:conjugation}
 (f/N'+\tau+2\tau^{1/3})^s,\qquad \tau=s/(N'-s).
\end{equation}
To see this, fix an input tuple and record which images lie in the
tuple and their positions. The probabilities of the patterns are
independent of the chosen input. For $b$ external images, their list
is uniform on the $(N'-s)_b$ ordered choices outside the tuple.
In summing a harmonic function over these choices, use
inclusion--exclusion to forbid the $b$ input labels still unused
by the internal images. Terms leaving any coordinate unrestricted
vanish by harmonicity, with distinctness maintained. At most $b!$
terms survive, each a coordinate permutation. Thus the conditional
operator norm on harmonic functions is at most
$b!/(N'-s)_b\le\tau^b$ for $N'\ge2s$.

It remains to bound the expectation of $\tau^b$. Equivalently sample
an ordered $s$-tuple uniformly for a fixed permutation. The product
over positions of $\tau$ plus the indicator of a fixed point plus
the indicator of a nontrivial internal arrow dominates $\tau^b$.
For prescribed disjoint sets of $h$ fixed positions and $q$ internal
nontrivial sources, the fixed positions have probability at most
$(f/N')^h$. The prescribed arrows have indegree and outdegree at most
one. Greedily keeping an arrow and removing incident arrows deletes
at most three arrows per choice, so one can keep
$u=\lceil q/3\rceil$ with disjoint endpoints. There are at most
$2^q$ choices of their sources. Expose the fixed labels and the chosen
source labels. For a successful choice the $u$ targets are distinct
and disjoint from all exposed labels. The remaining sample contains
them with probability at most
$(s-h-u)_u/(N'-h-u)_u\le \tau^u$, interpreted as zero if there is
insufficient room. Summing the expansion proves
\eqref{v3:conjugation}. Its right side is at most $.55^s$ for large
$n$ in both ranges.

\lead{Prefix trajectories} In the first range the right side of
\eqref{v3:inclusion} is at most $n^{-100}$, since $m-i\ge m/2$.
Except on a fraction at most $n^{-100}$ the operator error is at
most $n^{-50}$. In the second range $sL\le k/100$, so the right
side is at most $e^{-.23k}$. Except on a fraction at most $e^{-.26k}$
the operator error is at most $e^{-.10k}$. Call the remaining
prefixes good. At each good prefix
\[
               M_P^\lambda(\varphi)\le .60^s
\]
simultaneously for all the indicated unit vectors. Indeed the sum
of $.55^s$, $n^{-t/2}$ and the operator error is at most $.60^s$.

Take $r=\lceil100L\rceil$ in the first range and $r=\lceil L\rceil$
in the second. Use the same law $\rho=\lambda^{*r}$ at every level.
Starting at $P$, follow the prefix through $r$ independent increments.
Conditional on the full trajectory the increments are independent,
since each constraint involves one increment. Their conditional
mean operators send harmonic vectors on one complement to harmonic
vectors on the next. On paths with all inputs good, average the
last squared output norm first. The good-input estimate contributes
a factor $.60^s$, after which its indicator can be dropped.
Repeating gives an unnormalised contribution at most $.60^{rs}$.
All other paths contribute at most their probability $p(P)$.
Conditioning only on the endpoint gives by Jensen
\[
 M_P^\rho(\varphi)\le .60^{rs}+p(P).
\]
A uniform starting prefix stays uniform at each step. Hence
$\EE_P p(P)$ is at most $r$ times the fraction of bad prefixes.
By Markov's inequality, outside a fraction at most $\zeta$ of
starting prefixes we have $M_P^\rho(\varphi)\le\theta$, where we
can take respectively
\[
 (\theta,\zeta)=(n^{-10},n^{-10}),\qquad
 (\theta,\zeta)=(.60^{rs}+e^{-.08k},e^{-.06k}).
\]
These exceptional sets may depend on the level and are independent
of $\varphi$.

\lead{Recursion on the whole tuple module} Let $X_j$ be the norm of
$P_j(\rho)$ off the constants. The mean-zero subspaces ignoring
one coordinate reduce $P_j(\rho)$, and the norm on each is at most
$X_{j-1}$. The same bound holds on their sum, since the spectral
projection of $P_j(\rho)^*P_j(\rho)$ above $X_{j-1}^2$ kills each.
The orthogonal complement of the sum inside the mean-zero space
is $W_j$. For $f\in W_j$, its row at $P$ is harmonic on the
complement of $[P]$. Split the rows as $f_G+f_B$ according to the
nonexceptional and exceptional starting prefixes. Set
\[
 p_{QP}=\Pr_{y\sim\rho}(yP=Q),\qquad
 D_{QP}=\EE_{y\sim\rho}[U_y\mid yP=Q],
\]
using zero for a null event. Double stochasticity and Jensen give
\[
 \sum_Q\Big\|\sum_P p_{QP}D_{QP} f_G(P)\Big\|^2
 \le\sum_{P,Q}p_{QP}\|D_{QP} f_G(P)\|^2\le\theta\|f_G\|^2 .
\]
The output row norms from $f_B$ are bounded by $P_i(\rho)$ applied
to $b(P)=\|f_B(P)\|$. The squared norm of its constant projection
is at most $\zeta\|b\|^2$ by the support size. The squared output
norm is thus at most $(X_i^2+\zeta)\|f_B\|^2$. Combining by
Cauchy--Schwarz and using the initial accuracy of $\sigma$ gives
\[
 X_j^2\le\max\{X_{j-1}^2,X_{j-s}^2+\theta+\zeta\},\qquad
 X_j\le n^{-\chi k}\quad(j\le k).
\]
Consequently $X_t^2\le n^{-2\chi k}+t(\theta+\zeta)$.
This is at most $n^{-9}$ in the first range and $e^{-.3Ls}$ in
the second, using $s\to\infty$, $Ls\le k/100$ and $\log t\le .1L$.

Finally set $\beta=(\check\rho*\rho)^{*q}$, with $q=t$ or
$q=\lceil4t/s\rceil$, respectively. In either case
\[
 C_t(\beta)\le1+(n)_t(X_t^2)^{2q}\le2.
\]
The law $\check\rho*\rho$ has displacement at most $4rW$ in
root mean square and its average $D$ in each unitary representation
satisfies $0\preceq D\preceq I$. Since $I-D^q\preceq q(I-D)$,
taking the quadratic form at $v$ gives
$R_v(\beta)\le4rW\sqrt q$. This proves both estimates.
\end{proof}

\subsection{From tuple traces to the regular trace}
Let $P$ be the left regular representation of $G$. Call a symmetric
law positive if $P(\nu)\succeq0$. This property passes to every
unitary representation, since each irreducible occurs in the
regular representation. Extending by zero on odd permutations
gives a positive law on $S_n$, whose regular representation
restricts to two copies of $P$.

\begin{lemma}\label{v3:tracepower}
Fix $0<x\le .1$ and put $d=\lfloor n^x/4\rfloor$. If $\nu$ is
positive and $C_d(\nu)\le2$, some positive integer $M$ satisfies
\[
       M\le n^{2\log(1/x)+o(1)},\qquad \tr P(\nu)^M=1+o(1).
\]
The errors are uniform in $\nu$.
\end{lemma}

\begin{proof}
We adapt the block argument of Eberhard \cite{Ed} in
\file{WideTrace.lean}, \file{FastTrace.lean} and \file{Factor.lean}.
The number of blocks grows with $n$.

\lead{Multiplicities on tuples} For $u\le n/2$ there is an algebraic
direct sum of $S_n$-modules
\begin{equation}\label{v3:tuples}
 V_u\simeq\bigoplus_{s=0}^u\binom us W_s .
\end{equation}
The copies are pullbacks along subsets of positions in increasing
order. They span by induction, since $W_u$ is the orthogonal
complement of the sum of spaces ignoring one coordinate.

For directness, first observe that for $2s\le n$, $W_s$ is spanned by
\[
 \prod_{j=1}^s(\ind_{X_j=b_j}-\ind_{X_j=a_j})
\]
with all $2s$ labels distinct. These functions are harmonic. The
orthogonal projection onto the complement of their span in $W_s$,
extended by zero on $W_s^\perp$, commutes with $S_n$. Its entries
depend only on the partial matching of the two tuples. By
inclusion--exclusion, each exact matching indicator is a linear
combination of matrices imposing only specified equalities. Terms
omitting any input coordinate annihilate $W_s$ by harmonicity.
The restriction of the projection is therefore a linear combination
of right coordinate permutations. It kills the displayed product
for fixed labels, whose coordinate translates are independent by
restriction to tuples using only the $b_j$. Thus the projection
vanishes. In a nonzero relation among the pullbacks, choose a
nonzero summand on a largest position set $I$ of size $s>0$.
Take the alternating difference on $I$ using any $2s$ such labels,
fixing the other positions disjointly, possible since $u+s\le n$.
Every other term vanishes. The chosen summand is orthogonal to all
the displayed products, a contradiction. Constants alone are
independent, completing the proof of \eqref{v3:tuples}.

For a positive law $\gamma$ let $b_s(p)$ be the trace of
$P_s(\gamma)^p$ on $W_s$. By nonnegativity of the eigenvalues,
\begin{equation}\label{v3:coeff}
 T_u(\gamma^{*p})=1+\sum_{s=1}^u\binom us b_s(p),\qquad
 b_s(p+1)\le b_s(p)^{1+1/p}\quad (u\le n/2).
\end{equation}
The inequality follows by summing powers of nonnegative numbers.
Up to $u=n$, $T_u$ remains nondecreasing in $u$ for a positive law,
by restricting to functions ignoring the last coordinate and
taking the nonnegative trace on their orthogonal complement.

\lead{Comparing consecutive powers} Fix integers $p\ge1$, $b=p+1$,
$l=t+j\le n$, $h=\lfloor l/b\rfloor$, with $1\le j\le h$.
For $A=P_l(\gamma)$ divide $bh$ coordinates into $b$ blocks of
size $h$. Coordinate permutations commute with $A$. In a single
block write, for $\pi\in S_h$,
\[
 \Phi(\pi)=\tr(A^p R_\pi)=\sum_\alpha M_\alpha\chi_\alpha(\pi),
\]
where $R_\pi$ permutes positions and $\chi_\alpha$ are the complex
irreducible characters of $S_h$. The coefficients are independent
of the chosen block by exchange of blocks. Each eigenspace of $A$
splits as a sum of tensor products of irreducibles of the $b$
factors, by decomposing successively into isotypic components with
the other factors acting on the multiplicity spaces. Count each
copy separately. For eigenvalue $z$, factor dimensions $d_i$ and
$D=\prod_i d_i$, assign this copy to a block $i$ of minimum dimension.
Its contribution to $M_\alpha$ in that block, for its type $\alpha$,
is $w=z^p D/d_i\ge(zd_i)^p$. All contributions are nonnegative,
so its new trace contribution is $wzd_i\le wM_\alpha^{1/p}$.
For fixed block and type the sum of assigned weights is at most
$M_\alpha$. Character orthogonality now gives
\begin{equation}\label{v3:blocks}
 T_l(\gamma^{*(p+1)})\le b\sum_\alpha M_\alpha^{1+1/p}
 \le b\left(\operatorname{part}(h)+\EE_\pi|\Phi(\pi)|^2\right).
\end{equation}
Here we used $a^{1+1/p}\le1+a^2$ for $a\ge0$. When $p=1$ omit
the partition term. The number of characters is at most the number
of conjugacy classes. Recording multiplicities of parts up to
$\sqrt h$ and listing the larger parts bounds the partition count
by $\exp(O(\sqrt h\log(h+1)))$.

If $\pi$ has $c$ cycles including singletons, delete its longest
$\lceil cj/h\rceil$ cycles, covering at least $j$ coordinates.
For each group element the twisted trace counts fixed tuples under
the joint action. One label determines the entries on a deleted
cycle, hence each remaining tuple has at most $n^{\lceil cj/h\rceil}$
extensions. The trace on the remaining $u\le t$ coordinates, averaged
under $\gamma^{*p}$, is bounded by $T_u(\gamma^{*p})$, since
$|\tr(BU)|\le\tr B$ for $B\succeq0$ and unitary $U$. Thus
\begin{equation}\label{v3:cycles}
 \EE_\pi|\Phi(\pi)|^2
 \le T_t(\gamma^{*p})^2 n^2\exp\{n^{2j/h}(1+\log h)\}.
\end{equation}
Indeed $0\le\Phi(\pi)\le T_t(\gamma^{*p})n^{1+cj/h}$, and successive
insertion in a uniform permutation gives
$\EE z^c=\prod_{a=1}^h(1+(z-1)/a)$, since a new cycle starts with
probability $1/a$ at step $a$.

\lead{Advancing the level} Put $h_*=\lfloor n/3\rfloor$. Suppose
$d\le t<h_*$ and $T_t(\gamma^{*p})\le2$, with
\[
 \begin{gathered}
 p=\lfloor\sqrt L\rfloor,\quad b=p+1,\quad
 y=(\log t)/L,\quad \epsilon=L^{-1/4},\\
 j=\lfloor(1-\epsilon)yt/(2b)\rfloor,\quad l=t+j,\quad
 h=\lfloor l/b\rfloor,\quad v'=t+\lfloor(1-2\epsilon)yt/(2b)\rfloor .
 \end{gathered}
\]
Uniformly for $y\ge x/2$, we have $t<v'<l<n/2$, $1\le j\le h$ and
\[
 2j/h\le (1-\epsilon)y/(1-b/t)\le(1-\epsilon/2)y,\qquad
 l-v'\ge\epsilon yt/(3b).
\]
By \eqref{v3:blocks} and \eqref{v3:cycles},
$\log T_l(\gamma^{*(p+1)})=o(\epsilon t/p)$, since both
$\sqrt t\log(t+1)$ and $t^{1-\epsilon/2}(1+L)$ are of that order,
using $t^{-\epsilon/2}\le\exp(-xL^{3/4}/4)$.

For $1\le s\le t/4$, comparing the factors in the binomial
coefficients and using $\binom ts\ge(t/s)^s$ gives
\[
 \frac{\binom{v'}s}{\binom ts^{1+1/p}}
 \le [(1+2/(3b))4^{-1/p}]^s\le e^{-(\log4-2/3)/p}.
\]
Since $\sum_{s=1}^t\binom ts b_s(p)\le1$, the low degrees in
\eqref{v3:coeff} contribute at most this last bound at the new
power and level $v'$. For $t/4<s\le v'$ we have
$\binom{v'}s/\binom ls\le(v'/l)^s\le\exp(-c_x\epsilon t/p)$
with fixed $c_x>0$. These degrees together contribute at most
$\exp(-c_x\epsilon t/p)T_l(\gamma^{*(p+1)})=o(1/p)$.
Including the constant direction gives $T_{v'}(\gamma^{*(p+1)})\le2$.

Starting at $t=d$, $m=1$, maintain $T_t(\nu^{*2m})\le2$.
This holds initially by positivity and the collision hypothesis.
Choose $\gamma=\nu^{*2\lceil m/p\rceil}$. Its $p$th power has
trace at most two at level $t$, by spectral monotonicity. Update to
\[
 t'=v',\qquad m'=b\lceil m/p\rceil,\qquad
 m'+pb\le (b/p)(m+pb).
\]
Since $1/t=o(y/b)$, expansion of $\log(1+z)$ at zero gives
$\log(v'/t)\ge(1-o(1))y/(2b)$ and then
$\log\log v'-\log\log t\ge(1-o(1))/(2bL)$ uniformly.
The final level at first crossing $h_*$ is below $n$.
Since $\log d=xL-\log4+o(1)$, the number of updates is at most
$2bL(\log(1/x)+o(1))$. Using $b\log(b/p)=1+o(1)$ and
$\log(1+pb)=O(\log L)$, the final $m_0=2m$ satisfies
\begin{equation}\label{v3:linear}
 T_{h_*}(\nu^{*m_0})\le2,\qquad m_0\le n^{2\log(1/x)+o(1)} .
\end{equation}

\lead{A coarse regular trace} Starting at $t=h_*$ and
$\gamma=\nu^{*m_0}$ take $j=\min(\lfloor .02t\rfloor,n-t)$ while
$t<n$, and apply \eqref{v3:blocks} and \eqref{v3:cycles} with
$p=1$, $l=t+j$, $h=\lfloor l/2\rfloor$. Replace $t,\gamma$ by
$l,\gamma^{*2}$. We have $2j/h<.081$, and before the last step
$l/t\ge1.019$. Since $1.019^{70}>3.1$, at most 70 steps suffice.
At each step the new log trace is at most twice the previous one
plus $O(n^{.081}L)$. Further squaring only decreases the trace. Thus
\[
      m_1=2^{70}m_0,\qquad T_n(\nu^{*m_1})\le\exp(n^{.2}).
\]

\lead{Separating the irreducibles} Every irreducible $S_n$-module $U$
has dimension at least $2^{cn}$ for an absolute $c>0$, or $U$
or its sign twist occurs in some $W_s$ with $s\le n/5$.
Indeed, fix $r=\lfloor n/2\rfloor$ disjoint transpositions and
split $U$ into joint eigenspaces indexed by the subsets of the
$r$ operators having negative sign. Put $a=\lceil r/5\rceil$.
If the size of any occurring subset lies between $a$ and $r-a$,
conjugating by permutations of pairs gives dimension at least
$\binom ra\ge(r/a)^a$. Otherwise a transposition can change at
most two signs, since it commutes with at least $r-2$ of the
operators. The two ends of the size range therefore span separate
submodules. Irreducibility leaves only one end, which after a
possible sign twist is the low end. Choose a nonzero joint vector
$u$ with the largest occurring number $k<a$ of negative signs,
and let $D$ be the $2k$ labels in those pairs. If a transposition
$\tau$ supported off $D$ moves $u$, then $(I-\tau)u$ is nonzero
and negative under these $k$ transpositions and $\tau$. Complete
this matching to $r$ pairs and take a nonzero joint component.
Conjugacy of the complete matchings contradicts maximality.
Thus $u$ is fixed by the pointwise stabiliser of $D$.
For an ordering $X$ of $D$, the equivariant map $e_{gX}\mapsto gu$
from $V_{2k}$ is well defined and onto. Apply \eqref{v3:tuples}
and $2k<n/5$.

\lead{Removing the nonconstant trace} In the regular representation
of $S_n$, the multiplicity of $U$ equals its dimension $D_U$.
For every type of dimension at least $2^{cn}$, positivity and the
coarse trace give $\|U(\nu)^{m_1}\|\le\exp(n^{.2})2^{-cn}$.
At any power $M\ge2m_1$ their total regular trace is therefore at
most $\exp(2n^{.2})2^{-cn}=o(1)$.

For each remaining type choose one degree and twist as above.
Only the trivial and sign types can use $s=0$, each contributing
one. For $1\le s\le n/5$, write $b_s$ for the trace on $W_s$
at power $m_0$. By \eqref{v3:coeff} and \eqref{v3:linear},
$b_s\le\binom{h_*}s^{-1}\le1.3^{-s}$ and $D_U\le n^s$.
The two twists have identical averages on $A_n$. At any fixed
degree each chosen twisted type accounts for at most two original
types. Thus for $q=\lceil40L\rceil$, $M=qm_1$, positivity and
the power sum inequality bound the remaining regular trace apart
from the trivial and sign types by
\[
  2\sum_{s=1}^{\lfloor n/5\rfloor} n^s b_s^q
       \le 2\sum_{s\ge1}(n\,1.3^{-40L})^s=o(1).
\]
Here $T_n$ is the regular trace on $S_n$, hence twice the regular
trace on $G$. This proves the lemma.
\end{proof}

\subsection{Fixing a single branch and recovering ordinary words}

\begin{lemma}\label{v3:diameter}
Consider a fixed finite list of branches with constants
$0<x_i\le .1$, levels $d_i=\lfloor n^{x_i}/4\rfloor$ and
bounds $R_i=R_i(n)\ge1$. Allow also an exceptional branch with
$V=V(n)\ge1$. For every unit vector $v$ in every finite direct sum
of real regular representations with $c_0>0$, suppose at least one
of the following holds.
\begin{enumerate}
\item Some branch $i$ admits a probability law $\nu$ with
$C_{d_i}(\nu)\le2$ and $R_v(\nu)\le R_i$.
\item Every three-cycle $c$ satisfies $\ell(c)\le V$.
\end{enumerate}
Both the branch and the law may depend on the whole vector. Then
\[
 \D(G,S)\le n^{o(1)}\max\left\{n^2V,\ \max_i
                    R_i n^{1/2+\log(1/x_i)}\right\}.
\]
Omit the first term when there is no exceptional branch.
\end{lemma}

\begin{proof}
Replace each ordinary law by $\check\nu*\nu$. Its average is
positive semidefinite and the collision bound persists because
all singular values lie in $[0,1]$. Its mean squared displacement
at most doubles, by the variance identity for two independent
copies of $gv$. Absorb $\sqrt2$ into $R_i$. In the exceptional
branch use the uniform law and $R_0=nV$. Indeed any even permutation
is a product of an even number of at most $n$ transpositions, and
a pair of transpositions uses at most two three-cycles.

\lead{Separation} Write $K_s=I-(P(s)+P(s)^*)/2$. Every real
positive semidefinite matrix $H$ of trace one has a factorisation
$H=\sum_j v_jv_j^*$ with $(v_j)_j$ a unit vector in a regular
direct sum. Thus for each $H$ there is a branch and a positive law
from its allowed set such that
\[
  \tr H(I-P(\nu))/R_i^2\le\max_{s\in S}\tr HK_s .
\]
For an invariant vector one may use the uniform law. The allowed
sets consist of all positive laws satisfying the respective collision
bounds, or just the uniform law for the exceptional branch. They
are compact convex sets by convexity of the squared norm.
Take the convex hull of all $(I-P(\nu))/R_i^2-K_s$. It intersects
the negative semidefinite cone. Otherwise strict separation from
this compact convex hull would give a nonzero separating matrix
bounded above as a linear functional on that cone, hence positive
semidefinite. Normalising its trace contradicts the last inequality.

Group a convex combination at the intersection by branch and average
the laws within each group. Choose a branch of weight at least $1/J$,
where $J$ counts all branches. The other $I-P(\nu)$ terms can be
discarded by positivity. The average of the $K_s$ is $I$ minus the
average of a symmetric generator law. Making the latter half lazy
gives a matrix $Q$ such that, for the selected branch and its law,
\[
 I-P(\nu)\preceq B(I-Q),\qquad B=2JR_i^2,\qquad 0\preceq Q\preceq I .
\]
This fixes the branch before any trace lifting. Its own $x_i$
and $R_i$ enter together.

\lead{Spectral comparison} Take $M$ from Lemma~\ref{v3:tracepower}
for this law, or $M=1$ in the exceptional branch. Write $N=|G|$
and put $K=\lceil2B(M+3\log N)\rceil$. For decreasingly ordered
eigenvalues $p_j,q_j$ of $P(\nu),Q$, respectively, the min--max
principle gives $1-q_j\ge(1-p_j)/B$ without any commutation
assumption. For $p_j\ge1/2$,
$q_j^K\le e^{-2M(1-p_j)}\le p_j^M$ since
$-\log p_j\le2(1-p_j)$. For $p_j<1/2$ we have $q_j^K\le N^{-3}$.
Thus $\tr Q^K=1+o(1)$. If $\Pi$ is projection onto constants,
$Q^K-\Pi$ is positive semidefinite and commutes with right translations.
Its diagonal entries equal $o(1)/N$, so every entry is bounded by
$o(1)/N$ in absolute value by Cauchy--Schwarz.

\lead{Recovering word length} Let $X$ be a sum of $K$ independent
uniform signs. For $z=\cos\theta$, the Chebyshev polynomials satisfy
\[
 z^K=\EE\cos(X\theta)=\EE\mathcal T_{|X|}(z).
\]
Truncate at $D_0=\lceil\sqrt{6K\log N}\rceil$. By exponential
Markov and $\cosh a\le e^{a^2/2}$ the uniform error on $[-1,1]$
is at most $2N^{-3}$. Substitution of $Q$ preserves that bound in
operator norm, hence every entry of the truncated polynomial is
strictly positive. This polynomial is a linear combination of
translations by words of length at most $D_0$. An unreachable
element would give a zero entry. Consequently
\[
 \D(G,S)\ll_J R_i\sqrt{(\log N)(M+\log N)} .
\]
Since $\log N\le nL$ and $x_i\le .1$ in ordinary branches,
this gives the stated bound, including $R_0=nV$ for the exception.
\end{proof}

\subsection{The cost of an exit}

\begin{corollary}\label{v3:costs}
Suppose an ordinary branch with fixed $0<x\le .1$ provides a
displacement ball $\mathcal B_W=\{g:\ell(g)\le W\}$ with
$\log_n|\mathcal B_W|\ge(1-o(1))n^x$, and $\mathcal B_{2W}$ contains
no nonidentity element moving at most $.48n$ points. Suppose further
that for some $d_0\le d\le n^x$ a law of root mean square displacement
$O(W)$ has relative error at most $n^{-\chi d}$ on $d$ points for
fixed $\chi>0$. If
\[
 W\le n^{r_0+u+Ax+o(1)}d^B,\qquad B\ge1/2,\qquad
 b=r_0+u+(A+B)x,
\]
then this branch contributes at most $b+1/2+\log(1/x)$ to the
diameter exponent in Lemma~\ref{v3:diameter}, up to $o(1)$.
For a direct exit with $W\le n^{3+o(1)}$ and the initial $d_0$-point
law of displacement $O(W)$, the corresponding contribution is at
most $3+x/2+1/2+\log(1/x)$, up to $o(1)$.
\end{corollary}

\begin{proof}
Put $t=\lfloor n^x/4\rfloor$ and take $\mu$ uniform on the ball.
The volume gives $\log_n|\mathcal B_W|\ge5t/2$ for large $n$.
Quotients of distinct elements lie in $\mathcal B_{2W}$, so the
agreement bound holds. Apply Lemma~\ref{v3:recover} with
$k=\min(d,t)$, since the marginal retains relative error at most
$n^{-\chi k}$. The input law needs only the stated second moment.
As $d^B\sqrt{t/\min(d,t)}\le n^{Bx}$, the collision law has
root mean square displacement at most $n^{b+o(1)}$. For the direct
exit take $k=\lceil500L\rceil$ and use the first range instead.
The bound for each branch follows from Lemma~\ref{v3:diameter}.
In either setting, if the double-ball test instead leads to a
bound $V$ for all three-cycle displacements, the separate cost
is $n^{2+o(1)}V$.
\end{proof}

In particular the row with $r_0=1.34$, $u=1$, $(A,B)=(10,44)$
and $x=1/54$ gives $b=3.34$ and cost exponent
$3.84+\log54$, conditional on the stated inputs.

\lead{Passage to the symmetric group}
For a symmetric generating set $S$ of $S_n$, fix an odd $s\in S$
and let $S'=B_3(S_n,S)\cap A_n$. Given a word $a_1\cdots a_m$
of even parity, take $t_i=s$ if the first $i$ letters have odd
product and $t_i=1$ otherwise. Then $t_0=t_m=1$ and
\[
 a_1\cdots a_m=\prod_{i=1}^m t_{i-1}a_i t_i^{-1}.
\]
Every factor belongs to $S'$, so $S'$ generates $A_n$ and is
symmetric. An odd element costs at most one extra letter, giving
$\D(S_n,S)\le3\D(A_n,S')+1$.

\section{Combining the branches and verification status}\label{v3:status}

\begin{proof}[Proof of Proposition~\ref{v3:prop} under its two hypotheses]
Use the entry hypothesis. Its early exit has exponent at most $6+o(1)$. For each displacement vector use the direct exit at $U$ when possible, and otherwise start at $W_{\rm in}$ in A2. In a small-volume row write $r_0$ for the exponent of the bound on $R$, and set
\[
 T_{\rm in}=T(vW_{\rm in})\gg m_0/L,\qquad b=r_0+u+(A+B)x .
\]
Each row has $A\ge10$, $B\ge44$ and $Ax>.0135$. Consequently it can pay for a later middle or high step at rates $(10,44)$. The measurement switches to $v=1$ at most once. By monotonicity and the uniform factor increase in one of two quantities, the iteration hypothesis gives at most $O(L)$ ordinary steps before a target or a support exit. The bounded number of changes of range multiplies the radius by $O(1)$ in total.

If a step crosses a target, keep the degree $d$ and law just before it, use the new radius $W$ and charge the actual last radius ratio $L^{O(1)}$. Otherwise use the degree and law at the support exit. If a target already holds at entry, take $d=d_0$. All retained laws have root mean square displacement $O(W)$ and relative error at most $n^{-.015d}$. Before a crossing step, multiplying the successive inequalities and using nondecrease at intervening range changes gives
\[
 W\le n^{r_0+u+o(1)}m_0
       \left(\frac{n^x}{T_{\rm in}}\right)^A(d/d_0)^B
 \le n^{r_0+u+Ax+o(1)}d^B .
\]
Indeed $m_0T_{\rm in}^{-A}\ll L^A m_0^{1-A}\le L^A$. For a target at entry use $m_0\le n^{.0135+o(1)}$ and $Ax>.0135$ directly. In all cases $d_0\le d\le n^x$ and $W\le n^{b+o(1)}$.

If the degree crosses first, apply (M) to the \emph{new} law to obtain $T(W)\ge\log_n(n)_{\lceil n^x\rceil}\ge(1-o(1))n^x$. If volume crosses first this follows by inclusion. In either case the \emph{retained} law suffices for Corollary~\ref{v3:costs}. Test $\calB_{2W}$ separately for nonidentity elements moving at most $.48n$ points, also in the direct case. On this exit or the earlier $.32n$ exit, the original $\sigma_0$ supplies the four-point marginal with relative error at most $n^{-50}$ in the required ball. Part II, B2 then bounds every three-cycle displacement by $n^{b+o(1)}$, using $b=3$ in the direct case. Lemma~\ref{v3:diameter} charges at most $n^{5.34+o(1)}$ for these cases.

For every remaining vector apply Corollary~\ref{v3:costs}. The list of choices has fixed finite size. Lemma~\ref{v3:diameter} uses one branch with its own collision degree and radius, so the exponent is bounded by the largest of the following row costs. The last two columns are rounded upwards to nine places.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}\toprule
Row & $x$ & $b$ & Diameter exponent before $o(1)$\\\midrule
L1 & $1/104$ & 2.683307693 & 7.827698592\\
L2 & $1/98$ & 2.624000000 & 7.708967479\\
L3 & $1/82$ & 2.895000000 & 7.801719248\\
L4 & $.0134$ & 2.747600000 & 7.560100573\\
S1 & $1/88$ & 2.829181819 & 7.806518633\\
S2 & $1/78$ & 2.938717949 & 7.795426776\\
S3a & $.0135$ & 2.997500000 & 7.802565594\\
S3b & $.0135$ & 3.007500000 & 7.812565594\\
\textbf{S4} & $1/54$ & 3.340000000 & \textbf{7.828984047}\\
C1 & $.007$ & 2.358000000 & 7.819845130\\
C2 & $.0088$ & 2.579200000 & 7.812203558\\
C3 & $.0099$ & 2.642900000 & 7.758120522\\
C4 & $.0134$ & 2.585600000 & 7.398100573\\
H & $.0134$ & 2.723600000 & 7.536100573\\
Direct & $.0135$ & 3.000000000 & 7.811815594\\\bottomrule
\end{tabular}
\end{center}
The small-volume expression is $b+1/2+\log(1/x)$, while Direct adds $x/2$ to that expression. In S4 the entry contribution is $1.34$, the preparatory power costs $1$, and $(10+44)/54=1$. Thus $b=3.34$ and the largest expression is exactly $3.84+\log54$. The parity argument at the end of the preceding section gives the same limiting exponent for $S_n$.
\end{proof}

\subsection{What remains to be checked}
\lead{Entry} The use of the stronger absolute growth bound shortens the passage from pairs to $d_0$. Uniformity of the separation argument K1--J9, its conversion in K6 and the dependence on tuple degree in B3--B5 still require a complete audit against the external hypotheses. The small-support alternative uses the four-point calculation of B2 in both metrics.

\lead{Iteration} The main question is whether the proposed updates exhaust every possible input. In particular one must verify the history counts for repeated labels, the conditional redraw with the full weight, the seven long-prefix rows and the passage to the entire containment condition in the large-centralizer case. The tests for the low, middle and high ranges must preserve a common law throughout each increase of degree, including a change of precision immediately after such an increase. A failure of any of these requirements would invalidate the application to arbitrary generators.

\lead{Exit} The proof uses multi-coordinate recovery, a trace comparison adapted from Eberhard \cite{Ed}, and separation in direct sums of the regular representation. The tuple estimates, the estimates at the ends of the trace range and the spectral comparison are presented for scrutiny. No independent end-to-end verification is claimed.

\lead{Reproduction} Use Python 3.11 or later with assertions enabled. From the source directory run the following commands.
\begin{quote}\small\ttfamily
python3 anc/branches.py\\
python3 anc/check\_L1.py\\
python3 anc/check\_ranges.py\\
python3 anc/verify\_all.py
\end{quote}
The first file contains the raw L1 data and the remaining low-row inputs. The second independently parses those L1 data. The third treats middle and high numerical comparisons. The last runs the six checks for Part II only. None of these programs decides the two hypotheses.
\panel{\textbf{Conclusion of Part I.} The candidate exponent for arbitrary generators is $3.84+\log54$ subject to the entry and iteration hypotheses. Their full uniform verification remains open in this manuscript.}

\clearpage
\part{The earlier argument for exponent ten}\label{part:previous}
\panel[light]{This part retains the mathematical text of the previous version \cite{Ao2} for reference, including its separate quadratic lower bound. The proposed upper bound and its verification status here concern version 2. Step names, parameters, formula numbers in parentheses and descriptions of the six ancillary checks are local to this part. The changes in Part I apply only there.}

\noindent\textbf{Conventions for references.}
A label such as M4b identifies a step in a proof. A label in parentheses identifies a displayed formula.
BHK denotes \cite{BHK}, version 2. All asymptotic statements concern $n\to\infty$.
Quantities denoted by $o(1)$ in a uniform bound may depend on the fixed constants of the proof.
They are independent of the generating set, the orthogonal representation and the vector under consideration.

\medskip
\noindent\textbf{Reading the proof.} For the structure of the argument, start with 01, F1, A1 and Z1. The lower bound in Proposition~\ref{lower} can be read separately. The main steps of the upper bound, Claim~\ref{upper}, are as follows.

\begin{itemize}
\item[$\bullet$] Sections 2--4 construct the tuple law. The large initial volume case bypasses G1--G4.
\item[$\bullet$] Sections 5--6 increase displacement volume in the other case. Appendix A gives the harmonic estimates. Appendices B and C specify the low-range parameters.
\item[$\bullet$] Sections 7--8 use the original tuple law and the increased volume to control the displacement of three-cycles, then the diameter. Z2 lists the finite checks and their scope.
\end{itemize}

\section{The diameter problem and a quadratic lower bound}
Let $G$ be finite. For $S=S^{-1}\subseteq G$ generating $G$, let $B_R$ consist of all products of at most $\lfloor R\rfloor$ elements of $S$, including the empty product. Write
\[
 D(G,S)=\min\{R:B_R=G\},\qquad D(G)=\max_{S=S^{-1},\,\langle S\rangle=G}D(G,S).
\]
Symmetrization gives the same definition for an undirected Cayley graph with arbitrary generators.
For $G_\bullet=(G_n)$ equal to $(A_n)$ or $(S_n)$ define
\[
 c(G_\bullet)=\inf\{\alpha:D(G_n)=O(n^\alpha)\}
             =\limsup_{n\to\infty}\frac{\log D(G_n)}{\log n}.
\]
A bounded multiplicative constant disappears upon dividing logarithms by $\log n$.
Conversely, every exponent strictly above the limsup works eventually.
The equality $\log|G_n|=n\log n-O(n)$ gives $\log\log |G_n|/\log n\to1$. Thus the same infimum is obtained with $(\log|G_n|)^\alpha$.
The infimum need not itself be attained.

\begin{proposition}[Quadratic obstruction]\label{lower}
For $n\ge3$,
\[
 D(S_n)\ge \binom n2,\qquad D(A_n)\ge
 \left\lfloor\frac{1}{2}\binom n2\right\rfloor .
\]
In particular both exponents are at least $2$.
\end{proposition}
\begin{proof}
Put $s_i=(i\ i+1)$, $1\le i<n$, and let $N=\binom n2$. Right multiplication by $s_i$ swaps two neighboring entries of the one-line notation. The relative order of exactly one pair changes, so the inversion number changes by one in absolute value. Repeatedly interchanging an inverted adjacent pair sorts the list. Hence adjacent word length equals inversion number. The reversal has $N$ inversions and the diameter for these generators is exactly $N$.

For $A_n$ take $t_i=s_i s_{i+1}$, $1\le i\le n-2$, and their inverses. These consecutive three-cycles generate $A_n$. Indeed, an even permutation admits an even-length word in adjacent transpositions. For $i<j$ each pair satisfies
\[
                    s_i s_j=t_i t_{i+1}\cdots t_{j-1}.
\]
Reverse the product and invert the factors for $i>j$, and discard equal pairs.
Each of $t_i$ and $t_i^{-1}$ is a product of two adjacent transpositions. An even permutation of inversion number $2\lfloor N/2\rfloor$ is obtained by taking the reversal if $N$ is even and multiplying it on the right by $s_1$ otherwise. Its length in these generators is at least $\lfloor N/2\rfloor$.
\end{proof}

The same example for $A_n$ also has diameter $O(n^2)$. Starting at position $n$ and moving down to position $3$, place the correct symbol by rotating consecutive triples. A symbol can move two positions to the right by one rotation. If one step remains, rotate the last three unplaced positions in the appropriate direction. Previously placed symbols stay fixed. Parity forces the last two symbols into place. This costs at most $\sum_{j=3}^n\lceil(j-1)/2\rceil$ rotations. Thus the exponent two is attained by these particular families. The maximum over all generating sets may be larger. No quadratic lower bound holds for every generating set, since taking all nonidentity elements gives diameter one.

\begin{claim}[Proposed upper bound]\label{upper}
Uniformly over inverse-closed generating sets of $G=A_n$ or $S_n$,
\[
                 D(G,S)\le n^{9.853+o(1)}\le n^{10}
                 \qquad (n\ \text{sufficiently large}).
\]
\end{claim}

\pg{01}{Background and organization of the proof}
The quasipolynomial bound of Helfgott and Seress \cite{HS} preceded recent polynomial bounds. Buci\'c, He and Ku\v{c}er\'ak \cite{BHK} give a polynomial bound for both families. Eberhard \cite{Eblog} describes an approach due to Adam Thomas. Eberhard's project \cite{Ed} gives an $O(n^{18})$ bound for $A_n$. The present argument uses the growth theorem in \cite{Eg}, parts of the tuple and recovery arguments in \cite{BHK} and the trace method of \cite{Ed}. For related work on support reduction see Bamberg et al.\ \cite{BGHHSS}. No priority claim is made.

Work first in $A_n$. Put $x=.0083$. If $\log_n|B_{n^3}|<n^x$, the small increase between two successive word balls in F1 gives an almost uniform law on pairs at radius $n^{2+x+o(1)}$. The passage to larger tuples costs a further factor of at most $n^{.016+o(1)}$. In A1 we change to displacement in an arbitrary orthogonal representation. Conditional resampling increases the logarithmic volume to at least $(1-o(1))n^x$ at the cost of a factor $n^{1+121x+o(1)}$ in radius, unless we already have a suitable element of small support. In the other initial volume range we can skip this step.

The bridge to the trace argument is the collision estimate in R2. The averaging law there need only have controlled mean square displacement. We pass from tuples of order $n^x$ to tuples of order $n$ and recover a large ball by Markov's inequality. This gives short three-cycles in the displacement metric. The final argument uses a different walk on the generators for each spectral interval. Z1 collects the bounds and passes to $S_n$.

\pg{02}{Notation and the initial volume}
Write $L=\log n$, $D=D(A_n,S)$ and $T(R)=\log_n|B_R|$ until A1.
Unsubscripted logarithms are natural. We compose permutations from right to left.
Write $[n]=\{1,\ldots,n\}$, $(n)_j=n(n-1)\cdots(n-j+1)$ and $\Omega_j$ for the ordered $j$-tuples of distinct points of $[n]$.
We say $P_2(j)\le W$ if $B_W$ supports an inversion-invariant law such that for every $X,Y\in\Omega_j$,
\[
             \left|(n)_j\Pr(gX=Y)-1\right|\le n^{-2j}.
\]
Summing over completions preserves the relative error for any smaller number of specified images, including mixed queries about a permutation and its inverse when the resulting partial bijection is consistent. Our target is $d_0=\lceil1000L^2/\log L\rceil$.

We use the absolute growth result of \cite{Eg}. For nonabelian finite simple groups, uniformly in the generators, one has
\[
 \log |B_R|\ge c_*(\log R)^\alpha,\qquad
 1\le R\le D,\quad \alpha=2.99
\]
with an absolute $c_*>0$. This follows by weakening the exponent $1+3000000/1506600>2.99$ in the growth certificate cited in Z2. For every fixed $\theta>0$, this gives $T(n^\theta)\gg_\theta L^{1.99}$ if $D\ge n^\theta$. Otherwise the ball is $A_n$, whose logarithm to base $n$ is $(1-o(1))n$.
In particular $T(n)\ge4L^{1.98}>10^{100}L$ eventually.
This lower bound on $T(n)$ absorbs lists of length $O(L^{1.91})$ in the separation argument below. It does not directly supply $d_0$-tuple mixing.

\clearpage
\section{Small support and the initial pair law}
\pg{B1}{A general bound for a fixed number of points}
We follow the lazy walk argument of Buci\'c, He and Ku\v{c}er\'ak \cite[Lemma~1]{BHK} and then bound the radius of its endpoint.
For each fixed $j$ there is an inversion-invariant probability measure on $B_{n^{j+1+o(1)}}$ whose transitions on $\Omega_j$ have entrywise relative error at most $n^{-60}$. We will use $j=2,4$.

\lead{Walk length}Successively choose a generator outside the subgroup generated so far and include its inverse. Each enlargement at least doubles the subgroup order. We obtain a symmetric alphabet of size $q\le2\log_2(n!)$. Use the walk that stays put with probability $1/2$ and otherwise samples a uniform letter. Put $N=(n)_j$. The tuple graph is connected for $n\ge j+2$. Along a simple path between a maximum and a minimum of a real function, Cauchy--Schwarz bounds its squared range by $N$ times the sum of squared edge differences. Comparing with the Dirichlet form gives a spectral gap of at least $1/(2qN^2)$. Taking
\[
 t=\lceil2qN^2(100+j)L\rceil
\]
makes the norm of the $t$-step operator on mean-zero functions at most $n^{-100-j}$. This gives relative error at most $n^{-100}$.

\lead{Word radius}Let $P$ denote the one-step operator on the regular representation. Let $X_t$ be the position of a simple symmetric walk on $\mathbb Z$ started at zero, and $\mathcal T_m$ the Chebyshev polynomial of the first kind. The identity $\EE\cos(X_t u)=(\cos u)^t$ gives
\[
 P^t=\EE\mathcal T_{|X_t|}(P),\qquad
 r=\left\lceil\sqrt{4t\log|A_n|}\right\rceil.
\]
Every term has operator norm at most one. For degrees at most $r$, the matrix entry from the identity to any point outside $B_r$ vanishes. Thus the probability at each such point is at most $\Pr(|X_t|>r)\le 2\exp(-r^2/(2t))$. The total mass outside is at most $2/|A_n|$. Conditioning on the endpoint lying in $B_r$ preserves inversion symmetry and leaves the relative errors below $n^{-60}$. This bounds the shortest word length of the endpoint, with $r\le n^{j+1+o(1)}$.

\pg{B2}{Reducing small support to three-cycles}
\panel{Suppose $1\ne a\in B_H$ and $m=|\supp a|\le .48n$. Then
\[
               D(A_n,S)\le\max\{H,n^5\}\,n^{1+o(1)}.
\]
More generally, let $\ell$ be a symmetric subadditive length. If a nonidentity $a$ of support at most $.48n$ satisfies $\ell(a)\le H$ and the ball of radius $H$ for $\ell$ supports a four-point law with relative error at most $n^{-50}$, then every three-cycle has length at most $Hn^{o(1)}$.}

Write $M=\supp a$, $\delta=m/n$, $b=uau^{-1}$, $N=uM$, $I=M\cap N$ and $c=aba^{-1}b^{-1}$. Fix $z\in M$, a point $p\in M$ and a point $w\notin M$. Condition the four-point law on
\[
                        up=z,\qquad uw=az .
\]
This event has positive probability. Since $z\in N$ and $az\notin N$, $a$ fails to preserve the support of $b$, so $c\ne1$. Comparing $ab$ and $ba$ gives $\supp c\subseteq I\cup aI\cup bI$, as in \cite[Proposition~1]{BHK}. Indeed, if $ab(y)\ne ba(y)$, then $y$ belongs to $I$, $M\setminus N$ or $N\setminus M$. In the first case $ba(y)\in aI\cup bI$, in the second $a(y)\in I$, and in the third $b(y)\in I$ and $ba(y)=b(y)$. Consequently
\[
             |\supp c|\le 3|I|-|I\cap aI|-|I\cap bI|.
\]

\lead{From $.48n$ to $.30n$}Use the uniform law on $S_n$ as a reference. Before conditioning, $\EE|I|=m\delta$. Each subtracted term has expectation $m(m)_2/(n)_2=m\delta^2+O(1)$. For the first subtracted term count $y\in M$ with $y,ay\in uM$. For the second count $y\in M$ with $uy,uay\in M$. Under the reference law one can impose the two specified images in succession by swapping images. This leaves a uniform bijection of the remaining letters, and changes each count by $O(1)$ since only a bounded number of values of $u$ change.

Each indicator in these counts requires at most two further forward or inverse images. After the two prescribed images, every consistent list of answers therefore specifies at most four pairs in a partial bijection. Taking marginals and dividing by the probability of the two prescriptions, each list has probability within relative error $O(n^{-50})$ of the uniform conditional probability. This argument uses only the four-point estimates, even though the law is supported on $A_n$. The resulting additive error in each conditional mean is $O(n^{-49})$. Some choice of $u$ therefore gives
\[
             |\supp c|\le m(3\delta-2\delta^2)+O(1)
                        \le .9792m+O(1).
\]
For $.30n\le m\le .48n$ a bounded number of iterations suffices to reach $m\le .30n$.

\lead{From $.30n$ to a three-cycle}Under the same conditioning, $z\in I$ and $az\notin I$. The other $m-2$ points of $M$ each belong to $N$ with probability $(1+o(1))(m-1)/(n-2)$. Thus some choice gives
\[
                |I|\le 1+(1+o(1))(m-1)(m-2)/(n-2).
\]
The bound $|\supp c|\le3|I|$ first gives a fixed factor of contraction down to $.01n$, and then $m'=|\supp c|\le3+4m^2/n$. For $m\ge\sqrt n$ this implies $7m'/n\le(7m/n)^2$. Below $\sqrt n$, one further step gives bounded support. The intersection bound now allows $I=\{z\}$, in which case $c=(z,az,bz)$. There are $O(\log L)$ steps, each increasing the maximum of the current length and the conjugating length by at most a constant factor. Conjugate by elements given by the three-point marginal to obtain every three-cycle.

For ordinary word length apply B1 with $j=4$. Pairing the transpositions in a decomposition of an even permutation into at most $n-1$ transpositions expresses it as a product of at most $n$ three-cycles. This proves the word diameter bound.

\pg{F1}{Two initial volume ranges}
Fix $x=83/10000$ and consider $T(n^3)=\log_n|B_{n^3}|$. The construction in K1--K6, J1--J9, B3--B6 and G1--G4 starts with a law on pairs. It either produces a nonidentity element of support at most $.48n$, in which case B2 applies, or gives the required $d_0$-point law. The following bounds concern the latter outcome.

\lead{Large initial volume}If $T(n^3)\ge n^x$, B1 gives $P_2(2)\le n^{3+o(1)}$. Retain the entire ball $B_{n^3}$ while constructing the higher tuple laws. The volume in B6 already suffices, so we can omit G1--G4. The resulting ball of radius $n^{3+o(1)}$ contains both the initial ball and the support of the $d_0$-point law.

\lead{Small initial volume}Suppose $T(n^3)<n^x$. The action on ordered pairs of distinct points gives a connected graph on fewer than $n^2$ vertices. Hence every prescribed pair mapping is realized in $B_R$ for $R=n^2$. Choose the least positive integer $m$ satisfying
\[
                   |B_{2mR}|\le1.01|B_{(2m-2)R}|.
\]
Such an $m$ exists with $m\le\lceil n^x L^2\rceil$. Otherwise multiplying the successive growth ratios gives a ball with log cardinality greater than $n^x L$, still contained in $B_{n^3}$.

For a fixed input and output let $F$ count the distinct elements of $B_{(2m-1)R}$ realizing that pair mapping. Left multiply a largest output fibre in $B_{(2m-2)R}$ by a representative in $B_R$ taking its output to the specified one. Conversely, left multiply the specified fibre in $B_{(2m-1)R}$ to obtain disjoint copies for all the outputs in $B_{2mR}$. Thus
\[
            \frac{|B_{(2m-2)R}|}{(n)_2}\le F
                     \le\frac{|B_{2mR}|}{(n)_2}.
\]
The uniform law on the intermediate ball is symmetric and has relative error at most $.01$ on pairs. If $P$ is its transition matrix and $\Pi$ is the uniform projection, then $P^q-\Pi=(P-\Pi)^q$ and $|P^q-\Pi|\le(.01)^q\Pi$ entrywise. Taking $q=\lceil 4L/\log 100\rceil$ gives
\[
                        P_2(2)\le n^{2+x+o(1)}.
\]
The subsequent lifting steps give $P_2(d_0)\le n^{2+x+.016+o(1)}$. We collect the radius bounds, including those for all applications of B2, in A1.

\section{From pairs to six distinct points}
\pg{K1}{Raising the spectral gap from two points}
Section~3 of \cite{BHK} starts with $k\ge6$ and uses six-point relabelling. Here we handle $k=2,3,4,5$ by using more random labels with only two-point relabelling. The letters $D$ and $G$ in K1--J9 denote a degree bound and a matrix, respectively.

\panel{Fix $k\in\{2,3,4,5\}$. Let $\sigma$ be symmetric with spectral gap at least $1/2$ on $\Omega_k$, and suppose that $\xi$ has two-point relative error at most $n^{-50}$. Assume distinct elements of $\supp\nu$ agree on fewer than $.6n$ points and $\max_g\nu(g)\le n^{-4L^{1.98}}$. Put $\lambda=L^{-3}$ and $\epsilon=\lambda^{10}$. For all sufficiently large $n$, no set $E\subseteq\Omega_{k+1}$ of density $0<\theta\le1/2$ satisfies
\[
 \EE_{g\sim\rho}|E\triangle gE|\le\epsilon |E|
                    \qquad(\rho=\sigma,\xi,\nu).                 \tag{K1}
\]}

\lead{Marginals and trimming}Suppose such an $E$ exists. Let $p$ be the marginal of its uniform law on any $k$ coordinates. For every upper level set $B$ of $p$, the gap gives $\EE_\sigma |B\triangle gB|\ge |B|(1-|B|/(n)_k)$. Integrating in the level and comparing $p$ at two independent uniform inputs gives
\[
 \|p-\mathrm{Unif}\|_1\le 2\EE_\sigma\|p-gp\|_1\le 2\epsilon.
\]
Set $d=(n-k)\theta$ and $D=(1+\lambda)d$. In each projection deleting one coordinate, discard all extensions of any tuple with more than $D$ completions. Its marginal mass exceeds $(1+\lambda)/(n)_k$, so the discarded proportion in this projection is at most $2\epsilon(1+\lambda)/\lambda$. Since $k$ is fixed, the union of the discarded sets has size $O(\lambda^9)|E|$. The remaining relation $E_0$ has mean symmetric difference $O(\lambda^9)|E|$ under each of the three laws. In particular $E_0$ is nonempty and $D\ge1$.

\pg{K2}{Uniform control of row overlaps}
Take rows $x\in[n]$ and columns $B\in[n]^k$, with $G(x,B)=\ind_{E_0}(x,B)$ extended by zero for repeated labels. Write $H=(GG^*)^{1/2}$ and let $H^0$ be its average over all relabellings. Use the subscript $F$ for Frobenius norm. There exists $X_0$ of size $(1-o(1))n$ such that for all distinct $x,y\in X_0$,
\[
 \begin{aligned}
 \sum_B G(x,B)&\ge(1-o(1))\theta n^k,\\
 \sum_B G(x,B)G(y,B)&\le(\theta+o(1))\theta n^k .
 \end{aligned}                                                     \tag{K2}
\]
Row sums are at most $Dn^{k-1}$ and column sums at most $D$. By K1 the total is $(1-o(1))\theta n^{k+1}$, proving the first bound after removing $o(n)$ rows. Cauchy--Schwarz gives $\|H\|_{\rm op}^2\le D^2 n^{k-1}$. Simultaneously relabelling rows and columns of $G$, we have
\[
 \EE_\sigma\|H-gHg^{-1}\|_F^2
 \le2\EE_\sigma\|G-gG\|_F^2\ll\lambda^9\theta n^{k+1}.
\]
For the first inequality take absolute values of the self-adjoint block matrix with off-diagonal blocks $G,G^*$ and its relabelling. In the mixed eigenbases the Frobenius bound follows entrywise from $\big||u|-|v|\big|\le|u-v|$.

The entries of $H$ use only two labels. Apply the spectral gap on diagonal and off-diagonal entries separately, by lifting functions of one or two labels to $\Omega_k$. This gives $\|H-H^0\|_F^2\ll\lambda^9\theta n^{k+1}$. Removing a further $o(n)$ rows leaves row errors $o(\sqrt{\theta n^k})$ uniformly. The squared row norms of $H$ are exactly the row sums of $G$. With $J$ the projection onto constants, write $H^0=a(I-J)+bJ$, where $b^2\le D^2 n^{k-1}$ by convexity of the operator norm. Distinct rows of $H^0$ have inner product at most $b^2/n$. Reinstating both row errors and using $H^2=GG^*$ proves the second bound in (K2).

\pg{K3}{Sparse relations and sequences of graph choices}
First suppose $d\le\exp(L^{.2})$. Take $c=10^{-12}$ and put
\[
 m=\left\lfloor\frac{\log(cn)}{\log(2d)}\right\rfloor,\qquad
 q_i\in\{2,3\},\quad t_i=\prod_{j=1}^i(q_jd),\quad t_0=1 .
\]
Choose the $q_i$ so that $2cn/3\le t_m\le cn$. Start with all entries equal to two and change one at a time to three until the next change would exceed $cn$. Indeed, $D\ge1$ implies $m=O(L)$, while $m\gg L^{.8}$ and $(3/2)^m>2d$, so the prescribed range is reached.

To form each graph take a new independent uniform list $Z\in[n]^{k-1}$ and draw $z\to x$ if $(x,Z,z)\in E_0$. Both degrees are at most $D$, and the expected number of edges is at least $(1-O(\lambda^9))nd$. For fixed $x,z$, leaving one position in the list unexposed bounds the edge probability by $D/n$.

Start from a uniform singleton. At round $i$, take the union $U_i$ of all out-neighbours of the previous set in $q_i$ independent graphs shared by all sources. Record each path's sequence $\omega$ of graph choices. Write $U_{i,\omega}$ for the endpoints reached with that sequence and $P_i$ for the list of all labels used through round $i$, including the initial singleton. For each $z$ and independent $g$ drawn from either $\xi$ or $\nu$,
\[
 \begin{aligned}
 \Pr(z\in U_i)&\le\sum_\omega\Pr(z\in U_{i,\omega})
                            \le (1+\lambda)^it_i/n,\\
 \EE\sum_\omega |gU_{i,\omega}(P_i)\triangle U_{i,\omega}(gP_i)|
                            &\ll i\lambda^9t_i.
 \end{aligned}                                                     \tag{K3}
\]
The first line follows by induction using the in-degree bound. In the second, previous errors increase by a factor at most $q_iD$. Given $g$ and the new graphs, the first line controls the expected multiplicity of each source of a changed edge. Each graph has $O(\lambda^9nd)$ changed edges on average by K1. Divide by $t_i$ and sum, using $(1+\lambda)^m=1+o(1)$.

\pg{K4}{Coverage and common sequences}
Let $b_i=\EE(t_i-|U_i|)_+/t_i$. At an update take an independent $h\sim\xi$ and write $U(P)$ for the previous set. Then $U(hP)$ has the same law as $U(P)$. Replacing $U(hP)$ by $hU(P)$ costs $O(i\lambda^9)$ in $b_i$, by (K3) and the factor $q_iD$.

Before applying $h$, select any $u=\min(|U(P)|,\lceil t_{i-1}\rceil)$ points in the old set. Let $J$ count edges from their images, separately by graph. Conditional on the old set, one-point near-uniformity and $J\le q_i uD$ give
\[
 \EE J\ge(1-O(\lambda^9))q_iud,\qquad
 \EE(t_i-J)_+\le q_i d(t_{i-1}-u)_++O(\lambda)q_iud .
\]
By two-point near-uniformity, the expected number of unordered pairs of edges from different sources with a common endpoint is at most $(1+n^{-50})(u)_2 n(q_iD)^2/(2(n)_2)$. Collisions from the same source require different graphs. Exposing the first graph and using the single-edge bound on the second gives at most $u\binom{q_i}2D^2/n$ in expectation. Their sum is at most $100t_i^2/n$. Since removing duplicates loses at most this many pairs in expectation,
\[
 b_i\le b_{i-1}+O(\lambda)+100t_i/n .
\]
Every multiplier is at least $1.8$, so $\sum_{i=1}^m t_i/n\le3c$, whence $\EE|U_m|\ge .99t_m$.

\lead{A final independent relabelling}In one trial use $V_\omega=hU_{m,\omega}(P_m)$ with a new $h\sim\xi$. Each point belongs to at least one set with probability at least $c/2$. As each sequence reaches at most $D^m$ endpoints, for distinct $x,y$,
\[
 \Pr(\exists\omega:\ x,y\in V_\omega)
 \le(1+n^{-50})\frac{(\prod_i q_i)D^{2m}}{(n)_2}
 \le\frac{2c^2(1+\lambda)^{2m}}{\prod_i q_i}
 \le\exp(-.6m).
\]

\pg{K5}{Recovery from the images of the labels}
Repeat independently $M=\lceil C(L/m+\log L)\rceil$ times for a sufficiently large absolute constant $C$. In each trial label a point by the set of sequences whose endpoint sets contain it. For each fixed point, K4 and a Chernoff bound give probability $1-o(1)$ of receiving a nonempty label in at least $cM/4$ trials. By Markov's inequality, with probability $1-o(1)$ at least $.95n$ points satisfy this condition. For each pair of distinct points the probability of a shared sequence in at least $cM/8$ trials is at most
\[
             2^M\exp(-.6mcM/8)=o(n^{-2}),
\]
since $m\to\infty$ and $mM\ge CL$. Thus with probability $1-o(1)$ every pair in the selected set has different labels in at least $cM/8$ trials.

\lead{Prediction}Record only $hP_m$ in each trial, concatenating the lists into $\mathcal P$ of length $O(mM)=O(L\log L)$. Draw $g\sim\nu$ independently. Given $g\mathcal P$, predict $gV_\omega$ by $U_{m,\omega}(ghP_m)$. Inserting $gU_{m,\omega}(hP_m)$ and applying (K3) twice gives, for each trial,
\[
 \EE\sum_\omega |gV_\omega\triangle U_{m,\omega}(ghP_m)|
            \ll m\lambda^9t_m=o(n).
\]
Indeed $hP_m$ is again a list of independent uniform labels. The sum bounds the number of points with incorrectly predicted labels. Pairwise union bounds were applied only to the actual separation event.

\lead{Resampling}Keep the trials fixed and draw $g'$ independently from the conditional law of $g$ given $g\mathcal P$. Both permutations have marginal law $\nu$ given the trial data. Under the joint law of the trials and both permutations, with probability $1-o(1)$ each of $g,g'$ has fewer than $cM/24$ errors at each of at least $.99n$ points, by Markov's inequality. On the separation event at least $.88n$ images come from well-predicted, separated points on both sides. The predictions are identical, so by the Hamming triangle inequality these images must have identical preimages. Hence $g=g'$. Yet for each fixed list the equality probability is at most $n^{|\mathcal P|}\max_g\nu(g)=o(1)$, since each image fibre contributes at most its largest atom. This proves K1 in the sparse case.

\pg{J1}{Two-point tests for relations of large degree}
It remains to prove K1 for $2\le k\le5$ and $d>\exp(L^{.2})$. Retain the trimmed relation $E_0$ and write
\[
 f(x,b,z)=\ind_{E_0}(x,b,z),\qquad b\in[n]^{k-1},\quad x,z\in[n].
\]
All fresh labels are drawn independently and uniformly with replacement. J6 will condition on an event involving the entire list. For fixed $b$, draw $z\to x$ precisely when $f(x,b,z)=1$. Both degrees are at most $D$. For fixed $x,z$, leaving one of the $k-1\ge1$ coordinates of $b$ unrevealed gives $\EE_b f(x,b,z)\le D/n$. The expected edge count is $(1-O(\lambda^9))nd$, absorbing an error of order $1/n$.

The degree and overlap bounds in (K2) give a set $W$ of size $(1-o(1))n$ such that for distinct $x,y\in W$,
\[
 \EE_{b,z}|f(x,b,z)-f(y,b,z)|
 \ge (2-2\theta-o(1))d/n\ge d/(2n).                             \tag{J1}
\]
Put $A=\log d$ and $B=L-A$. If $B\le50000$, take $\lceil CL\rceil$ independent samples $(b,z)$, using $f(x,b,z)$ as the test value. Since $d/n\ge\e^{-50000}$, (J1), a Chernoff bound and a union bound over pairs show that for $C$ a sufficiently large absolute constant, with probability $1-o(1)$ every pair from $W$ differs in a fixed positive fraction of the tests. In this case put $Q=1$ and proceed to J8.

\panel{For $B>50000$, tests in each group share a random set $U$ constructed with $O(L)$ labels. Each test also uses a fresh set $V$ requiring only $O(L^{.8})$ labels and a fresh $b$. Its value is
\[
                  F_x=\sum_{z\in U\cap V}f(x,b,z).
\]
We choose the sizes of the two sets together and then show separation even when $U$ is shared.}

\pg{J2}{Choosing two stopping scales}
By Bertrand's postulate take a prime $L/4000<Q\le L/2000$. Choose the smallest integer $m$ for which $A'\ge A+100$, where
\[
 A'=\frac{mL-100}{Q},\qquad \delta=A'-A,\qquad B'=L-A'.
\]
Then $100\le\delta\le4100$, $B'>45000$ and $1\le m<Q$. Set $y_0=0$ and let $y_i$ be the nonnegative remainder of $iA'$ modulo $L$ for $1\le i<Q$. Since $im\bmod Q$ runs through the nonzero residues,
\[
 y_i=(im\bmod Q)L/Q-100i/Q.
\]
These scales are pairwise separated by at least $1900$, and $1900\le y_i\le L-1900$ for $i>0$.

\lead{First range}If $B>L^{.2}$ take $R=\fl{L/A'}=O(L^{.8})$. Since $R+1<Q$ and no positive index below $Q$ gives remainder zero, $RA'<L<(R+1)A'$. Using $QA'=mL-100$ gives
\[
 y_R=RA',\qquad y_{Q-R-1}=2L-(R+1)A'-100\ge B'-100.
\]
\lead{Second range}If $50000<B\le L^{.2}$, take $R=\ce{L^{.3}/B'}$. Then $(R+1)B'=o(L)$, so
\[
 y_R=L-RB',\qquad y_{Q-R-1}=(R+1)B'-100.
\]
In both ranges $R=O(L^{.8})$ and $y_{Q-R-1}\ge 2L^{.15}$ for sufficiently large $n$. We will construct deterministic scales $t_i$ with $|\log t_i-y_i|\le .01$. Write
\[
 s=t_{Q-R-1},\qquad v=t_R,\qquad \kappa=svd/n^2.
\]
Then $\log s\ge L^{.15}$, $v/n\le\e^{-1800}$ and, using $y_R+y_{Q-R-1}=2L-A'-100$, we have $\e^{-4205}\le\kappa\le\e^{-190}$.

\pg{J3}{Recursive construction and relabelling error}
Start with a uniform singleton $X_0$ and $t_0=1$. At step $i$ let $X=X_{i-1}$ and $t=t_{i-1}$. Use fresh independent labels and record all labels so far in a list $P$. Choose an integer $q$ from the target scale at this step, independently of the random samples.

\lead{Expansion}If $y_{i-1}+A'<L$, draw $q$ independent lists $b$ and let $X_i$ be the union of the out-neighbours of $X$ in their graphs. Take $t_i=qdt$ with $q$ the nearest integer to $\e^{y_i}/(dt)$, which lies in $\e^{\delta\pm.01}$.

\lead{Intersection}If $y_{i-1}+A'>L$, draw $q$ independent pairs $(b_j,z_j)$ and set
\[
 N_j=\{x:f(x,b_j,z_j)=1\},\qquad H=\bigcup_{j=1}^qN_j,\qquad X_i=X\cap H .
\]
Put $p=1-(1-d/n)^q$, $t_i=pt$. Choose the least $q$ giving $p\ge\e^{y_i}/t=\e^{\delta\pm.01}d/n$. The target is below $\e^{-45000}$. Each increment is at most $d/n$, and $q=\ce{2\e^{\delta+.01}}$ suffices. Both rounding procedures give $|\log t_i-y_i|\le.01$ and the absolute bound $q\le\e^{4102}$.

\lead{Error estimates}For $g\sim\rho$ independent of the labels, $\rho\in\{\xi,\nu\}$,
\[
 \begin{aligned}
 \max_x\Pr(x\in X_i)&\le(1+\lambda)^i t_i/n,\\
 e_i(\rho):=\frac{\EE|gX_i(P)\triangle X_i(gP)|}{t_i}
      &\ll i\lambda^9 .
 \end{aligned}                                                      \tag{J2}
\]
The first bound follows by induction using either the in-degree bound or $\Pr(x\in H)\le1-(1-D/n)^q\le(1+\lambda)p$ by concavity. The expected contribution of old discrepancies grows by a factor at most $qD$ or $(1+\lambda)p$, respectively. Conditional on $g$ and the new labels, the first bound controls the probability that a source of a changed edge or a changed member of a neighbourhood lies in $gX$. The mean numbers of changes are $O(\lambda^9nd)$ edges per graph and $O(\lambda^9d)$ points per neighbourhood. In an intersection step $qd\le2np$, since $qd/n\le\e^{4102-50000}$. Thus the normalized error is at most $(1+\lambda)$ times the previous error plus $O(\lambda^9)$. This proves (J2) since $Q\lambda=o(1)$.

\pg{J4}{Endpoint collisions in an expansion step}
Put $a_i=\EE(t_i-|X_i|)_+/t_i$, $e_i=e_i(\xi)$. Before updating, represent the old set by $X(hP)$ for an independent $h\sim\xi$, where $P$ here lists only the old labels. Its law is that of $X(P)$. Replacing it by $hX(P)$ adds at most $(1+\lambda)e_{i-1}$ to the estimate of $a_i$ by the discrepancy bound in J3.

Given $X(P)$, select any $u=\min(|X(P)|,\ce t)$ of its points before applying $h$. Retain only the images of these sources. Let $T$ be their total out-degree, counting different lists separately. By one-point near-uniformity and the expected number of edges,
\[
 \begin{aligned}
 T&\le quD,\qquad \EE T\ge (1-O(\lambda^9))qud,\\
 \EE(t_i-T)_+&\le qd(t-u)_++O(\lambda)qud.
 \end{aligned}
\]
The last inequality uses $(qud-T)_+\le quD-T$.

\lead{Different sources}Condition on the new graphs. Each endpoint has total in-degree at most $qD$. Two-point near-uniformity bounds the expected number of unordered pairs of edges with different sources and the same endpoint by
\[
                (1+n^{-50})\frac{(u)_2}{2(n)_2}\,n(qD)^2 .
\]
\lead{A common source}The lists must be distinct. Given the first list, each edge occurs in the second with probability at most $D/n$. The resulting bound on the expected number of collisions is $u\binom q2D^2/n$.

Since $u\le2t$ and $t\ge1$, the sum of both bounds is at most $100t_i^2/n$. Removing duplicates costs at most the number of collisions. Thus
\[
 a_i\le a_{i-1}+(1+\lambda)e_{i-1}+O(\lambda)+100t_i/n .         \tag{J3}
\]

\pg{J5}{Second moments for intersection steps}
First we show that
\[
             \EE\big||H|-np\big|\ll np(\lambda+d^{-1/2}).       \tag{J4}
\]
Indeed $|N_j|\le D$ and $\EE|N_j|=(1-O(\lambda^9))d$, so $\EE\big||N_j|-d\big|\ll\lambda d$. For each list draw an independent $h_j\sim\xi$. Replacing the identically distributed sets $N_j(h_jb_j,h_jz_j)$ by $h_jN_j(b_j,z_j)$ changes $O(q\lambda^9d)$ members of the union in expectation.

Fix the original $N_j$. Under independent uniform permutations the expected union size is
\[
 \mu=n\left(1-\prod_j(1-|N_j|/n)\right),\qquad
 |\mu-np|\le\sum_j\big||N_j|-d\big|.
\]
The probability that two distinct points both remain uncovered is at most the product of the two single-point probabilities, by sampling without replacement for each $j$ and multiplying. The variance is therefore at most $\mu\le qD$. With $\xi$ the probabilities of missing one or two points change by $O(qn^{-50})$. Hence the second moment about $\mu$ increases by at most $O(qn^{-48})$. Using $qd\le2np$ and $qD=O(qd)$ proves (J4).

Now replace the old set as in J4. For fixed $X,H$ write $Z=|hX\cap H|$ and $w=|X||H|/n$. Under uniform relabelling $Z$ has mean $w$ and variance at most $w$. Two-point near-uniformity gives $\EE_h(Z-w)^2\le w+O(n^{-48})$. Use
\[
 (pt-w)_+\le p(t-|X|)_+ + |X|\big||H|/n-p\big|.
\]
Independence of $X,H$ and $\EE|X|\le(1+\lambda)^Qt$ give $\EE w\le2t_i$. Cauchy--Schwarz and (J4) yield
\[
 a_i\le a_{i-1}+(1+\lambda)e_{i-1}
           +O(\lambda+d^{-1/2})+10/\sqrt{t_i}.                  \tag{J5}
\]

\pg{J6}{Recording the labels and sharing the first set}
By the spacing in J2, $\sum_{i=1}^{Q-1}(t_i/n+t_i^{-1/2})<\e^{-940}$, summing geometric series from both ends with ratios at most $\e^{-950}$ before rounding. Since $Q=O(L)$, (J3) and (J5) give
\[
 \max_i a_i\le100\e^{-940}+O(Q^2\lambda^9+Q\lambda+Qd^{-1/2}).
\]
Combining this with $\EE\big||X_i|-t_i\big|\le((1+\lambda)^Q-1+2a_i)t_i$ gives $\Pr(t_i/2\le|X_i|\le2t_i)\ge .99$.

\lead{Sampling}Take $i=Q-R-1$ or $R$. First sample $P$ conditional on the size event above, then draw an independent $h\sim\xi$. Use $T=hX_i(P)$, recording only $P'=hP$. These two choices give $U,V$ with scales $s,v$, respectively. Given $P$, the membership probabilities for a point and a pair of distinct points lie in
\[
 (1\pm n^{-50})|X_i(P)|/n,\qquad
 (1\pm n^{-50})(|X_i(P)|)_2/(n)_2 .
\]
Take an independent $U$ for each group and independent $V,b$ for each test within the group.

\lead{Prediction from images}Given $gP'$ for $g\sim\nu$, predict $gT$ by $\widehat T=X_i(gP')$ without knowing $h$. Then
\[
 \EE|gT\triangle\widehat T|\ll Q\lambda^9t_i,\qquad
 \max_x\Pr(x\in\widehat T\mid g)\le2t_i/n .                     \tag{J6}
\]
Dropping the conditioning on size costs at most a factor $1/.99$ in any upper bound on a nonnegative expectation. Without this conditioning compare $hX_i(P)$ with $X_i(hP)$ and then $gX_i(hP)$ with $X_i(ghP)$. As $hP$ remains a list of independent uniform labels given $h$, both comparisons use (J2). Its membership bound conditional on the independent permutations $g,h$ also yields the second assertion.

\pg{J7}{Separation with a shared set}
For distinct $x,y\in W$ put $w_z=\EE_b|f(x,b,z)-f(y,b,z)|$. We have $0\le w_z\le2D/n$ and $\sum_z w_z\ge d/2$ by (J1). For the set $U$ of one group,
\[
 \Pr\left(\sum_{z\in U}w_z<.1sd/n\right)\ll 1/s+n^{-50}.        \tag{J7}
\]
Indeed, condition on the original set of size $u\in[s/2,2s]$. Under uniform relabelling the sum has mean at least $ud/(2n)$ and variance at most $u(2D/n)^2$. Under $\xi$ the second moment about that mean increases by at most $O(n^{-50}u^2(D/n)^2)$. Apply Chebyshev's inequality.

Put $a=sd/n$ and $Y_x(b)=\sum_{z\in U} f(x,b,z)$. For fixed $x,b$, at most $D$ choices of $z$ satisfy the relation. The one- and two-point probabilities in J6 give $\EE_U Y_x(b)^2\le20(a^2+a)$. Call $x$ eligible in this group if
\[
                 \EE_bY_x(b)^2\le10^8(a^2+a).
\]
Each point is ineligible with probability below $10^{-6}$.

\lead{One test}Fix $U$ with $x,y$ both eligible and $\sum_{z\in U}w_z\ge.1a$. After sampling $V,b$, let $N$ count the $z\in U\cap V$ for which at least one of $f(x,b,z),f(y,b,z)$ equals one, and $N_*$ those for which they differ. Using the membership probabilities of $V$ gives
\[
 \EE N_*\ge .04\kappa,\qquad
 \EE(N)_2\le5(v/n)^2\EE_b(Y_x+Y_y)^2
          \le10^{10}(\kappa^2+\kappa v/n).
\]
When $N=N_*=1$ we have $F_x\ne F_y$. Since $N_*\le N$, the separation probability is at least $\EE N_*-\EE(N)_2\ge .02\kappa$ by J2.

\pg{J8}{Grouping the tests and bounding prediction errors}
For $B>50000$ take $J=\ce{L^{.91}}$ groups of $M=\ce{CL/J}$ tests each. By (J7), for a given pair from $W$ the probability that the event in (J7) occurs in at least $.1J$ groups is bounded by
\[
 2^J\big(O(1/s+n^{-50})\big)^{.1J}
       \le\exp(-cJL^{.15})=o(n^{-2}).
\]
Thus with probability $1-o(1)$ this happens to no pair. The expected number of points ineligible in at least $.1J$ groups is at most $10^{-5}n$. With probability at least $.99$ we can therefore discard at most $.01n$ such points. Every remaining pair from $W$ then satisfies the one-test hypotheses of J7 in at least $.7J$ groups.

Conditional on all the $U$'s, the remaining draws are independent across all tests. Each retained pair has at least $.7JM$ trials with separation probability at least $.02\e^{-4205}$ each. By a Chernoff bound and a union bound over pairs, choosing $C$ sufficiently large gives the following conclusion with probability at least $.95$. For $B\le50000$ the same conclusion follows from J1.

\panel{Let $T$ be the total number of tests. At least $.95n$ points have test vectors at pairwise Hamming distance at least $\gamma T$ for an absolute constant $\gamma>0$. The concatenated list $\mathcal P$, recording shared labels only once, has length at most
\[
              O(JQ+JM(R+1))=O(L^{1.91})
\]
when $B>50000$, and $O(L)$ otherwise.}

\lead{Prediction}Given $g\mathcal P$, replace $b$ by $gb$ in each test and the sets by their predictions from J6. Write $\widehat F$ for the result, using $gb,gz$ directly when $B\le50000$. For each individual test,
\[
 \EE_{g\sim\nu,\,\mathrm{samples}}\sum_x
             |F_x-\widehat F_{gx}|\ll Q\lambda^9 n .           \tag{J8}
\]

\pg{J9}{Identical images force agreement}
For $B\le50000$ the mean symmetric difference bound for $E_0$ proves (J8). In the other case first relabel $U,V,b$, temporarily using the actual images $gU,gV$. The sets $U,V$ are independent of each other and of $(g,b)$. Hence $\Pr(z\in U\cap V)\le9sv/n^2$ for each fixed $z$. Since a graph changes $O(\lambda^9nd)$ edges on average, the total error here is $O(\lambda^9n\kappa)$.

Now replace $gU,gV$ by $\widehat U,\widehat V$ in that order. The two draws are independent given $g$. In the first replacement only discrepancies belonging to $gV$ matter, and in the second only those belonging to $\widehat U$. Each such member contributes at most $D$ summed over $x$. Using (J6), the sum of these errors is at most
\[
 D\left(\frac{3v}{n}\EE|gU\triangle\widehat U|
       +\frac{2s}{n}\EE|gV\triangle\widehat V|\right)
      \ll Q\lambda^9 n\kappa .
\]
This proves (J8), averaged over all samples without conditioning on separation.

\lead{Resampling}Fix the original samples. Conditional on $g\mathcal P$, draw $g'$ independently from the corresponding conditional law under $\nu$. The predictions are identical, and given the original samples each permutation has marginal law $\nu$. By (J8), integrality of the test values, Markov's inequality and $Q\lambda^9=o(1)$, with probability $1-o(1)$ under the joint law of the samples and the two permutations each of $g,g'$ has at most $.01n$ points with at least $\gamma T/3$ incorrectly predicted entries.

On the separation event of J8, if retained points $x,y$ are well predicted for the respective permutations and $gx=g'y$, the triangle inequality gives $x=y$. The two image sets of well-predicted retained points intersect in at least $.88n$ points. Thus with probability at least $.9$, $g,g'$ agree on more than $.6n$ points and must coincide. But for any fixed labels and any image fibre of positive mass $p$, its contribution to the equality probability is $\sum_{g\text{ in fibre}}\nu(g)^2/p\le\max_g\nu(g)$. The total is at most
\[
                    n^{|\mathcal P|}\max_g\nu(g)=o(1).
\]
This contradiction proves K1 in the remaining case.

\pg{K6}{Converting separation into a six-point law}
Suppose $R\ge n$ and $P_2(2)\le R$. If $B_{2R}$ contains a small-support element as in B2, apply B2. Otherwise, let $\nu$ be uniform on $B_n$. The growth estimate gives $\max_g\nu(g)\le n^{-4L^{1.98}}$. Distinct support elements agree on fewer than $.52n$ points by taking their quotient.

Let $\xi$ be the fourteenth convolution power of the two-point law. By the entrywise convolution estimate of F1, its relative error is at most $(n^{-4})^{14}=n^{-56}$. The same bound holds for the operator norm on mean-zero functions of pairs by the absolute row and column sums after subtracting the uniform projection. Start with $\sigma=\xi$. For each $k=2,3,4,5$, given a symmetric law $\sigma$ with gap at least $1/2$ on $\Omega_k$, take
\[
        \rho=\tfrac12\delta_1+\tfrac16(\sigma+\xi+\nu).
\]
For every nonempty $E\subseteq\Omega_{k+1}$ of density at most one half, K1--K5 and J1--J9 give
\[
             \EE_\rho|E\triangle gE|>\epsilon |E|/6.
\]
The conductance is at least $\epsilon/12$, so the level-set argument in the proof of \cite[Proposition~2]{BHK} gives a spectral gap of at least $\epsilon^2/288$. Laziness ensures nonnegative spectrum. Thus $\rho$ raised to the convolution power $\lceil288\log(2)/\epsilon^2\rceil$ serves as the next $\sigma$. Each step costs a factor $L^{O(1)}$ in radius.

At six points take the further convolution power $\lceil200L\rceil$, giving absolute error below $n^{-100}$ and therefore
\[
                 P_2(6)\le R L^{O(1)}.
\]
This last law has sufficient relative accuracy for $\xi$ in B3.

\section{Recovering tuple distributions from volume}
\pg{B3}{Lifting one point at a time up to a sublogarithmic threshold}
Suppose $R\ge n$ and $B_R$ supports a symmetric six-point law $\xi$ with relative error at most $n^{-50}$. If we only have $P_2(6)\le R$, first take five convolution powers and enlarge $R$. Set
\[
                 k_*=\left\lceil4L/\log L\right\rceil.
\]
We may assume that B2 does not apply in $B_{2R}$. Take $\nu$ uniform on $B_R$. Distinct elements of its support agree on fewer than $.52n$ points. The initial growth estimate implies, for every fixed $C$ and sufficiently large $n$, that
\[
            \max_g\nu(g)<n^{-C(k+L)}\qquad(6\le k<k_*).
\]

\lead{One-step estimates}Apply Lemma~2 and the proof of Proposition~2 in \cite[Sections~3--4]{BHK} with $K=2$. Indeed $k_*<\lceil2L\rceil$ eventually, and the agreement bound above is below $.6n$. Given a symmetric law $\sigma$ with gap at least $1/2$ on $\Omega_k$, put
\[
    \epsilon=\tau^{10}(1+L/k)^{-40},\qquad
    \rho=\tfrac12\delta_1+\tfrac16(\sigma+\xi+\nu),
\]
where $\tau>0$ is the small absolute constant in \cite[Section~3]{BHK}. For each nonempty $E\subseteq\Omega_{k+1}$ of density at most one half we have $\EE_\rho|E\triangle gE|>\epsilon|E|/6$. Otherwise all three laws satisfy equation~(2) of \cite{BHK}, and Lemma~2 there contradicts the atom bound. As in K6, the conductance is at least $\epsilon/12$ and the spectral gap at least $\epsilon^2/288$.

Start with $\sigma=\xi$ and at each step take the convolution power $\lceil288\log(2)/\epsilon^2\rceil$ of the lazy law $\rho$. On reaching $k_*$ take a further power of order $k_*L$ to obtain the precision required by $P_2(k_*)$. The logarithm of the radius multiplier relative to $R$ is at most
\[
 \begin{aligned}
 &O_\tau(k_*)+80\sum_{k=6}^{k_*-1}\log(1+L/k)+O(\log L)\\
 &\hspace{12mm}=O_\tau\big(k_*\log(2+L/k_*)\big)=o(L),
 \end{aligned}
\]
by the factorial estimate in the denominator of the product. Keeping the individual step costs in the proof of Proposition 2 is essential here.

\pg{B4}{Recovering a law from volume}
Let $A\subseteq B_W$, $|A|\ge n^{m+1}$, $m=L^{O(1)}$, and suppose that any two distinct elements agree on at most $F\le .52n$ points. Suppose $P_2(k)\le W$ for $6\le k<J<m$. We keep the individual factors in a sequence of averaging operators so the criterion below can be used at $k=k_*$.

\panel{Put $b=k-1$. If, for some fixed $c>0$,
\[
        (F+1)\frac{\binom Jb}{\binom mb}\le n^{-c},             \tag{B}
\]
then $P_2(J)\le W L^{O(1)}$. We may decrease $c$ to ensure $c\le1$.}

Take $\mu$ uniform on $A$, let $\sigma$ be the available $k$-point law, and let $\nu=\mu*\sigma$ be the law of $ah$ with $a\sim\mu$, $h\sim\sigma$ independent. For an $i$-point prefix $P$ and permutation matrices $U_g$ define
\[
 M_{\nu,i}(P)=\EE[C^*C],\qquad C=\EE_{g\sim\nu}[U_g\mid gP].
\]
Here the images are specified pointwise. The matrix is unchanged by reordering the prefix. For $M=M_{\mu,m}$, the trace at each $m$-set is at most $F+1$. Indeed, resample independently in the same image fibre. The probability of equality averaged over the first draw is at most $(n)_m/|A|\le1/n$, and the trace is the expected number of agreements. Since $0\preceq M\preceq I$, the mean squared Hilbert--Schmidt norm is also at most $F+1$.

Use \cite[Lemma~3]{BHK} with $s=1$ and tuple degree $D=k$. Here $m\le n/2$ for large $n$. The relative error of $\sigma$ gives operator error at most $n^{-2k}$ by the absolute row and column sums. For $k\le i<J$ the lemma gives $M_{\nu,i}(P)\preceq Z_i(P)+E_i(P)$. Here $Z_i$ averages $M$ over $m$-sets containing the prefix, followed by uniform simultaneous relabelling of prefix and matrix indices. On the mean-zero space of the complement of $P$ it acts as a scalar, since it commutes with every permutation of that complement. The trace bounds this scalar by $(F+1)/(n-i-1)\le .52+o(1)$. Retaining the per-level factors in the proof of that lemma gives
\[
 \left(\EE_P\norm{E_i(P)}_{\rm HS}^2\right)^{1/2}
 \le\sqrt{F+1}\left(n^{-2k}+\sqrt{\binom{i}b/\binom mb}\right).
\]

\pg{B5}{A common measure for all prefix lengths}
The decomposition in the proof of \cite[Lemma~3]{BHK} defines degree at most $\ell$ by the span of the indicators $\ind_{\{A\subseteq P\}}$ with $|A|\le\ell$, applied entrywise. The exact degrees are the successive orthogonal differences. Below degree $b$ each spanning matrix unit with its indicator uses at most $b-1+2=k$ labels, so the relabelling operator differs from uniform averaging by at most $n^{-2k}$ in operator norm on these degrees, by the intertwining argument there. On degree $\ell\ge b$, the squared contraction factor from level $j$ to $j-1$ is
\[
 1-\frac{\ell(n-\ell+1)}{j(n-j+1)}
   \le1-\frac bj.
\]
An absent degree is sent to zero. Multiplying from $j=m$ down to $i+1$ gives $\binom ib/\binom mb$. The difference of the two relabelling operators has norm at most one on the high degrees, proving the estimate in B4.

By (B) and Markov's inequality, for each $i$ only an $O(n^{-c})$ fraction of prefixes are bad. For every other prefix and all mean-zero unit vectors $v$ supported on its complement,
\[
             \EE_{g\sim\nu}\norm{\EE[U_gv\mid gP]}^2\le .6 .
\]
Let $\rho=\nu^{*q}$ with $q=\lceil100L\rceil$. Conditional on the full trajectory of the prefix, the increments are independent. Their conditional mean matrices map the mean-zero space of each complement to that of the next. At each step, multiply the current vector by the indicator that the current prefix is good, then apply the conditional mean matrix. Given the past, the expected squared norm of the result is at most $.6$ times the current squared norm. Iterating gives a bound $.6^q$ on the contribution of trajectories starting every step at a good prefix. On other trajectories it is bounded by the probability of visiting a bad prefix. From a uniform starting prefix each step is uniform, so that probability averages to $O(qn^{-c})$. By Jensen's inequality the same bounds apply when conditioning only on the endpoint. They are uniform in $v$ for a fixed starting prefix, since the bad-trajectory probability is independent of $v$. Thus, for some fixed $\kappa>0$, the displayed estimate with $\rho$ in place of $\nu$ has upper bound $n^{-\kappa}$ except for a fraction at most $n^{-\kappa}$ of prefixes.

Let $X_i$ denote the norm of the transition operator of $\rho$ on the mean-zero space of $\Omega_i$. Decompose functions on $\Omega_{i+1}$ orthogonally into those ignoring the last coordinate and those with mean zero in that coordinate at every prefix. Both spaces are invariant. In the second space split further into good and bad input prefixes. For good inputs the squared norm multiplier is at most $n^{-\kappa}$ by the conditional mean bound and Jensen's inequality, averaging input rows given the output prefix. For bad inputs the output row norms are bounded by applying the prefix transition matrix to the input row norms. The function of input row norms is supported on a fraction at most $n^{-\kappa}$ of prefixes, so its constant projection has at most this fraction of its squared norm. The squared norm multiplier on this part is therefore at most $X_i^2+n^{-\kappa}$. Applying Cauchy--Schwarz to the sum of the two outputs gives
\[
            X_{i+1}^2\le X_i^2+2n^{-\kappa},\qquad X_k\le n^{-2k}.
\]
Hence $X_J^2\le n^{-\kappa/2}$, decreasing $\kappa$ if needed. Convolve $\rho$ with its inverse law and take the convolution power $\lceil6J/\kappa\rceil$. Each entry has absolute error at most $n^{-3J}$, proving the claim in B4 within radius $W L^{O(1)}$.

\pg{B6}{Three applications of the recovery criterion}
Whenever $A$ is a word ball below, first test twice its radius. Either B2 applies or $F\le .52n$. The elementary bounds used below are
\[
 \binom Jb\Big/\binom mb
    \le\min\left\{(J/m)^b,\ (1-b/m)^{m-J}\right\}.
\]

\lead{From six points to the input of G1}By B3 obtain a $k_*$-point law. For $A=B_n$ the growth estimate permits $m=\lfloor2L^{1.98}\rfloor$. Let $J=\lceil.005L\rceil$. Eventually $k_*<J$, and
\[
          n(J/m)^{k_*-1}=n^{1-4\cdot.98+o(1)} .
\]
Thus (B) holds. The two inputs for G1 cost a radius multiplier $n^{o(1)}$ relative to the six-point law, taking its radius to be at least $n$.

\lead{Using nearly all available volume}Suppose $t=T(W)\ge .99L^{1.98}$ and the $\lceil.005L\rceil$-point law is available at radius $W$. If $t<2d_0$, take $m=\lfloor t-1\rfloor$ and successively lift to
\[
 \lceil10^7L\rceil,\qquad \lfloor(1-e^{-12})t\rfloor,\qquad
                         d=\lfloor t-.113L\rfloor .
\]
The ratios of binomial coefficients are bounded respectively by
$n^{-\omega(1)}$, $(1-e^{-12})^{10^7L-O(1)}(1+o(1))$ and $(2e^{-12})^{.113L-O(1)}$. In the second bound the factor $1+o(1)$ allows the rounding of $m$, since $L/t=o(1)$. Each bound absorbs a factor $n$ with a fixed power to spare. If $t\ge2d_0$, use $m=2d_0-1$ and lift directly to $d_0$ at the second step.

\lead{Large initial volume}If $t\ge n^{.0083}$ then $t\ge 2d_0$ for all sufficiently large $n$. Use the preceding two-step construction and retain the entire initial ball. Throughout B6, at each use of B4 take the larger of the radius containing $A$ and that supporting the available tuple law.

\pg{C1}{Two counting arguments and a bound on fixed points}
Suppose $B_U$ sends any ordered $d$-tuple of distinct points to any other, where $d\to\infty$ and $d=L^{O(1)}$. Put $D_f=|B_{4U}|/(n)_d$ and $\gamma=(\log_nD_f)/d$. At most $D_f$ elements of $B_{3U}$ realize any prescribed image of a $d$-tuple, since left multiplication by representatives in $B_U$ gives $(n)_d$ disjoint copies in $B_{4U}$.

\lead{Common fixed points}Suppose $h_1,\ldots,h_s\in B_U$ have $f$ common fixed points and $b$ orbits of their generated subgroup together cover at least $d$ points. Then
\[
                      (f)_d\le n^bD_f^{s+1}.                   \tag{C1}
\]
For each ordered $d$-tuple $Z$ of common fixed points choose $v_Z\in B_U$ with $v_ZP=Z$, where $P$ is fixed. Record the conjugates $v_Z^{-1}h_iv_Z$. They all fix $P$, so there are at most $D_f^s$ possible records. For one record fix a representative $v_*$. Then $v_Zv_*^{-1}\in B_{2U}$ commutes with each $h_i$. On each of the $b$ orbits its values are determined by the image of a representative. These $b$ images specify at least $d$ values of $v_Zv_*^{-1}$, so the fibre bound gives at most $n^bD_f$ choices within the record. This proves (C1).
If B2 does not apply in $B_U$, then each nonidentity $h\in B_U$ moves more than $.48n$ points. Since $d=L^{O(1)}$, at most $\lceil d/2\rceil$ of its nontrivial cycles suffice to cover $d$ points. For $f\ge d^2$, use $(f)_d\ge f^d\exp(-O(d^2/f))$. Smaller $f$ satisfy $\log_n\max(1,f)=o(1)$. Thus
\[
 \log_n\max(1,|\fix h|)\le .5+2\gamma+o(1)
                       \qquad(1\ne h\in B_U).                 \tag{C2}
\]

\lead{A factorial gain for a whole ball}Let $g\in B_R$ fix the $j\le d$ points in a tuple $P$, and suppose $B_R$ has $d$-tuple coverage. For each reordering $Z$ of $P$ choose $v_Z Z=P$, and for each ordered $j$-tuple $Q$ choose $u_QP=Q$, with all representatives in $B_R$. Given $b\in B_W$, put $a=bv_Z$ and output $aga^{-1}u_{bP}$. The output sends $P$ to $bP$, since $a^{-1}bP=Z$ and $gZ=Z$. Thus we can recover $bP$ and remove the final factor. For fixed output, any two candidates $a,a'$ satisfy $a'^{-1}a\in C(g)\cap B_{2W+2R}$. From $a,bP$ we recover $Z=a^{-1}bP$ and then $b$. Consequently
\[
        |B_{2W+4R}|\ge |B_W|\,j!\,/\,|C(g)\cap B_{2W+2R}|.      \tag{C3}
\]

\pg{G1}{Starting from volume just below the squared logarithm}
Recall $L=\log n$, $T(W)=\log_n|B_W|$ and $d_0=\lceil1000 L^2/\log L\rceil$.

\panel{Suppose $T(W_0)\ge .99L^{1.98}$ and $P_2(\lceil.005L\rceil)\le W_0$. Then, for all sufficiently large $n$, either
\[
                      P_2(d_0)\le W_0 n^{.016}
\]
or $B_{W_0 n^{.016}}$ contains a small-support element as in B2. A law at $\lceil L^{1.98}\rceil$ points with the required precision would itself imply the volume hypothesis by tuple coverage.}

Take the constants $H_8,C_8$ of \cite[Proposition~8]{BHK} and fix a prime $p>1000(1+C_8)$. No numerical value of $C_8$ is required. The prime and all constants depending on it are fixed before choosing $n$.

\lead{Recovery and stopping}At each starting radius $W\ge W_0$ let $t=T(W)$, retaining the initial law and any special elements already obtained. Check $B_{2W}$ for a B2 element. If $t\ge2d_0$, B6 recovers the law at $d_0$ directly. Otherwise the three steps in B6 give
\[
         d=\lfloor t-.113L\rfloor,\qquad P_2(d)\le R,\qquad
                          W\le R\le WL^{O(1)} .
\]
If $d\ge d_0$ take the $d_0$-point marginal. Otherwise test growth from this radius. Fast growth leads to a new choice of $W$. In the slow case (C2) limits the number of fixed points of every nonidentity element in the relevant ball.

\pg{G2}{Updating the volume and controlling long cycles}
When $t<2d_0$, put
\[
 W_1=\lceil L^2R\rceil,\quad U=8W_1,\qquad
                  \Delta=10^{-12}L^{1.98}/p .
\]
Each time $W_1$ is set or updated, check $B_{64W_1}$ for the B2 alternative. If $T(32W_1)>t+\Delta$, replace $W$ by $32W_1$ and repeat the recovery. There are at most $O_p(L^{.02})$ such replacements since $t$ increases by more than $\Delta$ until $2d_0$ is reached. G3 allows a single additional restart by taking a power. The total logarithmic cost of the recoveries and the initial choices $W_1=\lceil L^2R\rceil$ is $O_p(L^{.02}\log L)=o(L)$.

When $T(32W_1)\le t+\Delta$, put $D_f=|B_{4U}|/(n)_d$ and $\gamma=(\log_nD_f)/d$ as in C1. Since $L=o(\Delta)$,
\[
 \log_n D_f\le\Delta+.113L+O(1)\le2\Delta,\quad
 d\ge .98L^{1.98},\quad \gamma\le3\cdot10^{-12}/p .
\]
By (C2), each nonidentity element of $B_U$ fixes fewer than $n^{.67}$ points. Thus a previously retained nonidentity power fixing at least $n^{.995}$ points would already give a contradiction.

If we have retained an element of order $p$, go to G4. Otherwise use the coverage in $B_R$ to obtain $g$ with a prescribed $p$-cycle and $d-p$ further fixed points. If $g$ has a cycle of length at least $n^{.005}$, then
\[
                     |C(g)\cap B_{2W_1+2R}|\le499n .
\]
Indeed, otherwise some $500$ distinct elements $c_i$ of this intersection agree at a chosen point on the cycle. The elements $h_i=c_1^{-1}c_i$ fix the entire cycle pointwise, and $h_i^{-1}h_j=c_i^{-1}c_j\in B_{4W_1+4R}\subset B_U$. Each pair agrees at fewer than $n^{.67}$ points. Outside $o(n)$ points all $500$ images are distinct, so orbits of size at least $500$ cover $n-o(n)$ points. Use at most $\lceil d/500\rceil$ of these orbits in (C1), omitting the identity $h_1$ from the list of generators. We obtain $.005\le1/500+500\gamma+o(1)$, a contradiction.

\pg{G3}{Total cost of long cycles and one short power}
In the long-cycle case use (C3) with the same $g,d,R$, setting $W_1'=2W_1+4R$. This gives
\[
 T(W_1')\ge T(W_1)+\log_n((d-p)!)-1-\log_n499 .
\]
Replace $W_1$ by $W_1'$ and rerun the tests in G2 before continuing. Prior to each such update, $T(W_1)\le t+\Delta$, so $d-p\ge .999T(W_1)$ for large $n$. Write $s=T(W_1)$. By Stirling's formula the right-hand side is at least
\[
           s\left(1+(.999-o(1))\frac{\log s}{L}\right).
\]
Consequently $\log\log s$ increases by at least $(.999-o(1))/L$ per long-cycle update. Other updates only increase $s$. Except for a possible last step beyond the threshold, the total increase is at most
\[
 \log\log(2d_0+\Delta)-\log\log(.99L^{1.98})=\log(2/1.98)+o(1).
\]
Since $W_1'/W_1\le2+4/L^2$, all long-cycle updates together add at most
\[
          (\log 2)\log(2/1.98)/.999+o(1)<.008
\]
to the radius exponent.

\lead{If no cycle is long}Let $m=\ord(g)$. If $m>n^{.005}$, choose a length $q<n^{.005}$ whose cycles cover the largest number of points. Then $g^q\ne1$ fixes at least $n^{.995}$ points. Retain this power. Otherwise take $h=g^{m/p}$, which has order $p$. In either case restart with $W=32W_1+\lceil n^{.005}R\rceil$. From then on the retained element remains available, so no further preparation of $g$ is needed. The exponent cost of this restart, including the radius of the power, is at most $.005+o(1)$.

\pg{G4}{Passing to an action of smaller degree}
Suppose an element $h$ of order $p$ has been retained and the volume test of G2 gives no update. Write $f=|\fix h|=n^y$. Choose $b=.97L^{1.98}-O_p(1)$ with $b\equiv d\pmod p$. At the time of construction at least $.98L^{1.98}-p$ points were fixed, so $f\ge b$.

\lead{Two counts}Form target tuples by ordering $\lfloor d/p\rfloor$ disjoint full cycles of $h$ in their cyclic orientations and appending the remaining fewer than $p$ prescribed fixed points. Since $h$ moves more than $.48n$ points and has order $p$, it has at least $.48n/p$ cycles of length $p$. With $d=L^{O(1)}$ this gives at least $n^{d/p-O_p(1+d/L)}$ such tuples. Choose $v\in B_U$ sending the same input tuple to each target, and group these representatives by $v^{-1}hv$. The conjugates have identical action on the input tuple and lie in $B_{3U}$, giving at most $D_f$ groups. In a largest group the quotients $vv_*^{-1}$ with a fixed representative commute with $h$ and belong to $B_{2U}$. On a tuple of $b$ fixed points and $(d-b)/p$ complete cycles they admit at most $f^b n^{(d-b)/p}$ images. Applying the fibre bound once more gives
\[
         2\log_n D_f\ge b(1/p-y)-O_p(1+d/L).
\]
By G2 and $d/L=o(b)$ this implies $y>.99/p$. Thus $f\gg d^2$. Applying (C1) to $h$ with $\lceil d/p\rceil$ full cycles gives $y\le1/p+2\gamma+o(1)<1.01/p$.

\lead{Action on a subset of fixed points}We now have $L^{20}\le f\le n^{.999}$, $d/L\to\infty$, $d\le f^{1/3}$, and $\log|B_{4U}|\le dL+10^{-7}d\log f$ because $\gamma\le3\cdot10^{-12}/p<10^{-7}y$. With the $d$-tuple coverage in $B_U$, the hypotheses of \cite[Lemma~12]{BHK} now hold at radius $U$. This gives a set of words in $B_{2U}$ preserving a set of size $f^{.9999}\le N\le f$. Their restrictions form a symmetric set generating a $16$-transitive group and contain at least $N^{.9998d}$ distinct elements. As $.9998d\ge H_8\log N$, \cite[Proposition~8]{BHK} applies at starting radius one in this action. Lifting the products gives at least $N!/2$ distinct elements in the original ball of radius $2U N^{C_8}$. Since $N$ is at least a fixed positive power of $n$, this suffices for the recovery of $d_0$ by B6, subject as always to the B2 alternative.
Finally $N^{C_8}\le n^{1.01 C_8/p}\le n^{.00101}$. Together with G3 this gives a total additional exponent at most $.008+.005+.00101+o(1)<.016$. This use of \cite[Proposition~8]{BHK} is independent of our proposed bound.\hfill$\square$

\section{Displacement and conditional resampling}
\pg{A1}{From word balls to displacement balls}
\lead{Word radii}In both cases of F1, K6 and its supporting estimates cost a factor of $L^{O(1)}$ to pass from pairs to six points. B3--B6 cost $n^{o(1)}$. If needed, G1--G4 cost at most $n^{.016}$, including the final test. All word-ball tests take place within radius $n^{3.1}$ for large $n$. If a small-support element is found, B2 gives $D\le n^{6+o(1)}$, completing this case.

Otherwise fix a finite-dimensional real orthogonal representation $\pi$ and a unit vector $\mathbf v$. Put $c_0=\max_{s\in S}\|\pi(s)\mathbf v-\mathbf v\|$. If $c_0=0$ then $\mathbf v$ is invariant and the comparison in S1 is automatic. For $c_0>0$ put
\[
 \ell(g)=d(g)=\|\pi(g)\mathbf v-\mathbf v\|/c_0,\qquad
 \mathcal B_W=\{g:\ell(g)\le W\}.
\]
Orthogonality and the triangle inequality give
\[
 \ell(g^{-1})=\ell(g),\qquad \ell(gh)\le\ell(g)+\ell(h),\qquad B_W\subseteq\mathcal B_W .
\]
From now on write $T(W)=\log_n|\mathcal B_W|$. Retain the inversion-invariant $d_0$-point law obtained from F1. Denote its starting radius by $U$, enlarged to include the word ball retained in F1 when necessary.

\lead{Two routes to R1}If $T(U)\ge n^x$, take $W=U\le n^{3+o(1)}$ and go directly to R1. Otherwise the small-volume case of F1 must hold and $U\le n^{2+x+.016+o(1)}$. By M1--M12c we may take
\[
 W=U n^{1+121x+o(1)}\le n^{4.0286+o(1)}.
\]
If a nonidentity element moving at most $.32n$ points is found in this ball, the retained four-point marginal and B2 give all three-cycles with displacement at most $W n^{o(1)}$. In the remaining case
\[
                       T(W)\ge(1-o(1))n^x .
\]

\panel{The original $d_0$-point law is supported in $\mathcal B_W$ throughout. R1 uses this law. The auxiliary measures in M1--M12c may satisfy only a second moment bound. The estimates are uniform over the choice of representation and vector.}

\pg{M1}{A dichotomy for displacement balls}
Write $\ell(g)=d(g)$ for the normalized displacement,
$T(W)=\log_n|\mathcal B_W|$, $L=\log n$ and $d_0=\lceil1000L^2/\log L\rceil$.
Assume that $\mathcal B_U$ supports an inversion-invariant distribution
whose $d_0$-tuple transition probabilities have entrywise relative error at most
$n^{-2d_0}$. Fix $0<x\le .0135$. The application in A1 uses $x=.0083$.

\panel{For $W_*=U n^{1+121x+o(1)}$, either $\mathcal B_{W_*}$ contains a
nonidentity element of support at most $.32n$, or $T(W_*)\ge(1-o(1))n^x$.
If $\mathcal B_U$ already contains a nonidentity element fixing at least
$n^{.871}$ points, one may take $W_*=U n^{121x+o(1)}$. In this case start in
the middle or high range, set $W=2U$ and omit the preparation of powers. This gives (M) immediately if needed.}

\lead{Preparation of powers}
Set $r=\lceil6L\rceil$. Bounding the primes in $(h,2h]$ by
$\binom{2h}h\le4^h$ and summing over dyadic intervals gives
$\sum_{p\le r}\log p\le4r$. For each prime $p\le r$, prescribe a cycle
of length the largest power of $p$ at most $r$, using disjoint sets of points.
Splitting the primes at $\sqrt r$ bounds the number of points used by
$r(\sqrt r+8r/\log r)\le d_0$. Tuple coverage supplies $g\in\mathcal B_U$
with these cycles. The $p$-adic valuation of each $\binom{r-1}j$ is at most
$\lfloor\log_p r\rfloor$, so each such coefficient divides the least
common multiple below. In particular,
\[
 \ord(g)\ge\operatorname{lcm}(1,\ldots,r)\ge 2^{r-1}/r>n .
\]
Set $W=10^9nU$. Then $\ell(g^j)\le 10^{-9}W$ for $1\le j\le n$,
and these bounds persist as $W$ grows.

\lead{Precision and radius}
Start with $d=d_0$ and the given law $\sigma$. Until we stop, each round starts with
$d_0\le d<n^x$ and $T=T(v_*W)<n^x$, where $v_*=.26$ in the low range
and $v_*=1$ otherwise. We maintain an inversion-invariant law $\sigma$
with relative error at most $n^{-\chi d}$ on $d$-tuples, where
$\chi=.145$ in the low range and $\chi=2$ in the middle and high ranges.
In the high range the law is supported on $\mathcal B_W$.
In the low and middle ranges we instead require that $u\sim\sigma$ satisfy
\[
 \EE\ell(u)^2\le(.703W)^2,\qquad
 \Pr(\ell(u)\le W\mid uX=Y)\ge .01                           \tag{M}
\]
for every $X,Y\in\Omega_d$. The initial choice $W=10^9nU$ suffices.
Summation over completions gives the same conditional lower bound for
shorter tuples. Thus $\mathcal B_W$ realizes all prescribed $d$-tuple images,
so $T(W)\ge\log_n(n)_d\ge(1-o(1))d$.

\pg{M1a}{A single truncation on entering the high range}
First test $\mathcal B_{10^{12}W}$ for a nonidentity element of support
at most $.32n$. Stop if one exists. Otherwise classify the round by the
largest number of fixed points of any nonidentity element in that ball.
All three middle ranges use the five-colour estimate of M9.
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Range & Number of fixed points & Estimates\\\midrule
Low & Below $n^{.871}$ & M2--M8a\\
Middle I & $[n^{.871},n^{.945})$ & M9--M10\\
Middle II & $[n^{.945},n^{.9997})$ & M9--M10\\
Middle III & $[n^{.9997},n^{1-.000005})$ & M9--M10\\
High & At least $n^{1-.000005}$ & M9--M11c\\\bottomrule
\end{tabular}
\end{center}

Upon first entering a middle or high range, enlarge the current ball
by a factor of at most $10^{12}$ to include a witness for its lower
threshold, then repeat the test. This may skip some ranges. The radius
never decreases, so each witness remains available. Stop as soon as the
volume target is reached. Use M1b once, when first entering any of the
three middle ranges, to obtain the stronger precision. Truncate only on
first entering the high range, as described below. Repeat the test after
each change of radius. Retain the initial law on $d_0$ points for M9.

\lead{Conditional mass}
Condition the current low- or middle-range law $\sigma$ on $\mathcal B_W$.
This preserves inversion invariance. By (M), each entry of its transition
matrix on
$\Omega_d$ is at least $.005/(n)_d$. Writing $\Pi$ for the uniform matrix,
we can express the transition matrix as
\[
                       .005\Pi+.995R
\]
with $R$ doubly stochastic. After $k=\lceil800dL\rceil$ convolutions the
absolute error in each entry is at most $.995^k\le n^{-4d}$, giving
relative error at most $n^{-2d}$. The new law is supported on
$\mathcal B_{kW}$, at a cost of at most $n^{x+o(1)}$ in the radius.
If we already have the stronger precision and support in the ball,
we may omit this step.

\lead{Updates within a range}
The low and middle ranges retain the full convolution law after each
increase in $d$. Sections M12b and M12b$'$ prove that it satisfies (M).
In M2 the radius restriction applies only to the auxiliary relabelling
used in the count of records.

\pg{M1b}{Shorter convolutions and preimages}
\lead{Entry into a middle range}
If a law with the stronger precision is already supported on
$\mathcal B_W$, doubling $W$ gives (M). Otherwise take fourteen
independent copies of the current low-range law and multiply them.
Increase the radius from $W_{\rm old}$ to $W=30W_{\rm old}$.
Double stochasticity gives entrywise relative error at most
$n^{-14\cdot .145d}\le n^{-2d}$ for the product. Indeed, when two
transition matrices are multiplied, the errors from the uniform
projection multiply as matrices. Each half of seven factors already
has entrywise relative error $o(1)$.

Conditional on any prescribed final $d$-tuple image, the marginal
density of each half relative to its original law is $1+o(1)$, as
in M12b$'$. Subadditivity and Cauchy--Schwarz therefore bound both
the unconditional and the conditional mean squared displacements by
\[
 (1+o(1))14^2(.703W_{\rm old})^2<.703^2W^2.
\]
Markov's inequality gives the conditional probability in (M).
The middle ranges retain this untruncated law until the next update.

\lead{An auxiliary law in the low range}
After a low-range increase of the tuple length, use $Q,p$ and the
new radius of M12a--M12b$'$. Put $k=\lfloor p/5\rfloor$.
For both T2a and T3, with the corresponding parameters, we have
\[
                (2k-1)\eta>\delta+.0001 .
\]
Thus $Q^{*2k}$ has entrywise relative error $o(1)$ at the new level.
In the remainder of this paragraph let $d,W$ denote the new level
and radius. As $Q$ is inversion-invariant, the auxiliary law
$\xi=Q^{*k}$ satisfies, for every $Z\in\Omega_d$,
\[
 \begin{aligned}
 \sum_{X\in\Omega_d}\Pr_{u\sim\xi}(uZ=X)^2
 &=\Pr_{u\sim Q^{*2k}}(uZ=Z)\le\frac{1+o(1)}{(n)_d},\\
 \EE_\xi\ell(u)^2&\le\frac{W^2}{5(1.424)^2}<.32^2W^2.
 \end{aligned}
\]
The second inequality follows from the moment estimate of M12b$'$
with $j=k$. A volume increase alone preserves both bounds. Initially
the original law suffices.

Markov's inequality gives a fixed positive lower bound for the mass
of $\mathcal B_{.32W}$ under $\xi$. By Cauchy--Schwarz and the first
bound, at least a fixed positive fraction of $\Omega_d$ is reachable
from each $Z$ using elements of this ball. For any set $F$ with
$|F|\ge d$, count these pairs $(Z,X)$ over $Z\in\Omega_d(F)$.
Some $X$ has at least a constant times $(|F|)_d$ such preimages.
We use this conclusion only in M4a. The law retained for the next
round remains $Q^{*p}$.

\pg{M2}{Conditional resampling and the information retained}
Fix $d<j\le d'$ and write $j=i+s$. Let $P=(P_0,R)$ be an ordered prefix
with parts of lengths $p,b$, where $p+b=i$ and $b\le d$. Let $\varphi$
be a real harmonic unit vector on the ordered $s$-tuples in the complement
of $P$, extended by zero elsewhere. Harmonicity means that summing over
any coordinate, with the others fixed, gives zero. We use counting norm
and write $U_g\varphi(Y)=\varphi(g^{-1}Y)$. For $A$ uniform on
$\mathcal B_V$ and $u\sim\sigma$ independent of $A$, we estimate
\[
 M_P(\varphi)=\EE\norm{\EE[U_{Au}\varphi\mid AuP]}^2 .
\]
Suppose that to each point of $E$ we have assigned a list of at most
$n^\lambda$ possible images. For $v$ in an auxiliary family $\mathcal A$ let
$E_v$ be the set of inputs where $v$ agrees with its list, and assume
$|E_v|\ge b$. Choose $v$ independently and uniformly in $\mathcal A$.
In the base experiment draw $w\sim\sigma$ conditional on $uR\subset wE$,
where tuple containment refers to its set of entries. Record
\[
 z=Awv^{-1},\qquad \mathcal O=(u,w,z,AuP_0),\qquad J=AuR .
\]
Conditional on $\mathcal O$, the compatible pairs $(A,v)$ are uniform.
Draw a conditionally independent copy $(A',v')$. Its law only uses
$w,z,uP_0,AuP_0$, since the normalizing probability in sampling $w$
is common to all candidates in the same record.

Set $G(w)=\ind_{\ell(w)\le W}$. Change the condition on $w$ to
$uR\subset wE_v,\ G(w)=1$, retaining the marginal law of $(A,u,v)$.
By inversion invariance, the accuracy for $b$-tuples and (M), the density
of the new law on the support of the base experiment satisfies
\[
\begin{aligned}
 L_v&=G(w)\ind_{uR\subset wE_v}
 \frac{\Pr_{\widetilde w}(uR\subset\widetilde wE)}
      {\Pr_{\widetilde w}(uR\subset\widetilde wE_v,G(\widetilde w)=1)},\\
 0\le L_v&\le K=200\max_v\frac{(|E|)_b}{(|E_v|)_b}.
\end{aligned}
\]
On $L_v>0$, the formula $J=zvw^{-1}uR$ leaves at most $n^{\lambda b}$
possibilities given $\mathcal O$. Write $\EE_0$ for expectation in the
base experiment and set $p_y=\EE_0[L_v\ind_{J=y}\mid\mathcal O]$,
$J'=A'uR$. Since $(\mathcal O,J)$ determines $AuP$, conditional Jensen gives
\[
 M_P(\varphi)\le \EE_0[D C],\quad
 D=\frac{L_vL_{v'}\ind_{J=J'}}{p_J},\quad
 C=\langle U_{Au}\varphi,U_{A'u}\varphi\rangle .
\]
A zero denominator gives a zero summand. Indeed, for a given record
and each $y$, take the squared norm of
$\EE_0[L_v\ind_{J=y}U_{Au}\varphi\mid\mathcal O]$, divide by $p_y$,
and sum over $y$. Expanding the square gives the displayed bound.
In particular $\EE_0D=1$, though the conditional mean
$\EE_0[D\mid\mathcal O]=\sum_y p_y=\EE_0[L_v\mid\mathcal O]$
can depend on the record.

\pg{M3}{Diagonal, near and far contributions}
Suppose $G(w)=1$ implies $z\in\mathcal B_Z$. Fix $u,w$. On each nonempty
positive-weight fibre of $(z,AuP_0,J)$, the weighted diagonal contributes
$\sum L_v^2/\sum L_v\le K$ before division by $|\mathcal B_V||\mathcal A|$.
Indeed, $z,w,A$ determine $v$. Counting possible records gives
\[
 \EE_0[D\ind_{A=A'}]
 \le\frac{|\mathcal B_Z|n^{p+\lambda b}K}{|\mathcal B_V||\mathcal A|}.
\]
If each list has one entry and $E_v=E$ for every $v$, then $\mathcal O$
already determines $J$ in the base experiment. Hence $D=L_v$ depends
only on $u,w$ and is at most $200G(w)$. Since $\EE_0[C\mid\mathcal O]$
is the squared norm of a conditional mean,
\[
                         M_P(\varphi)\le200\EE_0[G(w)C].
\]
For the diagonal on the right, count records with $K=1,\lambda=0$ and
multiply by $200$. Keep the signs in the off-diagonal terms.

\lead{Lists with several entries or partial agreement}
In the expansion of $C$, call a pair of suffix tuples near if their
intersection has size at least $(u_0+v_0)s$, and far otherwise.
Count the diagonal $A=A'$ only once. On $D>0$, the quotient
$\pi=(A')^{-1}A$ fixes $uP$ pointwise. Conditional on
$uP,w,A,v,A',v'$, the remaining law of $u$ is exactly $\sigma$ conditional
on $uP$. The sampling and resampling probabilities and the weights only
read the specified data. A direct bound on near entries requires at most
\[
             \max\{\lceil u_0s\rceil,2\lceil v_0s/3\rceil\}
\]
additional labels. Indeed, if $A\ne A'$ and $|\fix\pi|\le n^{1-\beta}$,
a near entry requires at least $u_0s$ loops or at least $v_0s$ nonloop
arrows internal to the relabelled suffix. In the latter case a greedy
selection retains at least one third of the arrows with disjoint endpoints.
Choose the source positions, then specify a target position in at most
$s$ ways per retained arrow. The choice of position sets costs only
$2^{O(s)}$. As $s\le n^{.0135}$, the row sums in both directions are at most
$n^{-s\min(\beta u_0,.986v_0/3)+o(s)}$. This uses the conditional
$d$-tuple accuracy when the extra labels fit within $d-i$.
Averaging against the probability weight $D$ costs no factor $K$.
When there are too few labels use M8b--M8c.

For the far part work in the base experiment. Since $L_v^2\le K L_v$,
summing over $J=y$ gives $\EE_0[D^2\mid\mathcal O]\le K^2 n^{\lambda b}$.
Cauchy--Schwarz bounds its absolute contribution by
\[
                    K n^{\lambda b/2}(\EE_0 C_{\rm far}^2)^{1/2}.
\]

\pg{M4}{Separate radii for coverage and counting}
In the low range, $W$ controls (M) and we count in the smaller ball
$\mathcal B_{v_*W}$, where $v_*=.26$ and $T=T(v_*W)$.
Perform the two preliminary tests in T2. If either threshold is exceeded,
increase the radius as specified there, retaining $\sigma,d$. Otherwise,
\[
 T(.521W)\le1.0176T,\quad T(1.52W)\le1.0452T,\quad
 T\ge(1-o(1))d/1.0452 .
\]
Use T1--T1a to select a cycle length $\ell$ with parameters $(a,z)$.
Let $F$ be the union of the $\ell$-cycles and put $h=g^\ell$.
By M1 each $g^q$, $1\le q\le n$, is nonidentity and has small displacement.
Consequently the cycles of each given length in $g$ cover fewer than
$n^{.871}$ points.

\lead{Repeated tests of the same radii}
Set $b_*=.32$ and use $R_0=.26,R_1,\ldots$ from T2. The main row specifies $K,l,N,\omega$
with $T(R_KW)\ge(1+l)T$. For $1\le j\le N$ write $R=R_{j-1},R'=R_j$ and
\[
 \rho_j=\frac{T(R'W)-T(RW)}T,\qquad
 c_j=\max_{1\le |j_0|\le10^4}\log_n|\mathcal B_{2(R+b_*)W}\cap C(h^{j_0})|,
\]
where $C(\cdot)$ denotes the centralizer. Each subrow supplies $r_j$.
Continue while $\rho_j>r_j$. At the first $\rho_j\le r_j$ write
$r=r_j,c=c_j,\rho=\rho_j$. Sections M4a--M4b give $ad\le c+rT$
and a bound for preimages of lists of arbitrary length. If
$c<(\omega-r)T$ use M5, and otherwise use M4c.

\lead{If all thresholds in the row are exceeded}
Telescoping from $R_0=.26$ and using $T(R_0W)=T$ gives
\[
             T(R_NW)\ge (1+\textstyle\sum_{j=1}^N r_j)T .
\]
Pass this bound to the next row without changing $W,d,\sigma,T$.
If this was the last row, increase the volume as in T2. Each new row
restarts at $j=1$ with its own thresholds. The only information carried
forward is the lower bound at the specified radius. No increment is
added twice.

\pg{M4a}{Representatives in image fibres}
For an arbitrary list $X$, repetitions allowed, set
\[
  \mathcal P_F(X)=\{Z\in F^{|X|}:\exists v\in\mathcal B_{b_*W},\ vZ=X\}.
\]
Choose one such $v_Z$ for each $Z$. For each $Y\in\mathcal B_{RW}X$
independently choose $u_Y$ uniformly from the fibre of elements of
$\mathcal B_{RW}$ sending $X$ to $Y$. Independently choose
$u\in\mathcal B_{RW}$ uniformly. For fixed $Z$ put $\tau=uv_Z$.
Section M4b gives an independent choice of $1\le |j|\le10^4$ such that
\[
      \Pr\big(\ell(\tau h^j\tau^{-1}u_{uX})\le R'W\big)\ge.001,
\]
including the randomness of the representatives. Sum over all $(u,Z)$
and fix one system of representatives so that at least a proportion $.001$
of these pairs admit some qualifying $j$. For each such pair choose one
and record
\[
                    (j,\ \tau h^j\tau^{-1}u_{uX}).
\]
As $h^j$ fixes $Z$ and $\tau Z=uX$, the recorded permutation sends $X$
to $uX$. This recovers $uX$ and allows cancellation of $u_{uX}$.
For two candidates $\tau_1,\tau_2$ in one record, $\tau_2^{-1}\tau_1$ lies in
$\mathcal B_{2(R+b_*)W}\cap C(h^j)$, giving at most $n^c$ possibilities.
From $\tau$ recover $Z=\tau^{-1}uX$ and $u=\tau v_Z^{-1}$. Hence
\[
\begin{aligned}
 .001|\mathcal B_{RW}|\,|\mathcal P_F(X)|&\le
                 2\cdot10^4|\mathcal B_{R'W}|n^c,\\
 |\mathcal P_F(X)|&\le 2\cdot10^7 n^{c+\rho T}.
\end{aligned}
\]
By M1b some $X\in\Omega_d$ has at least a constant times
$(|F|)_d$ such preimages.
The strict margin in T1 gives a base-$n$ logarithm at least $ad$ even
after subtracting $\log_n(2\cdot10^7)$. Therefore $c+rT\ge ad$.

\panel[light]{If $c<(\omega-r)T$, every history of any length has at most
$2\cdot10^7 n^{\omega T}$ preimages, also when the ball is restricted to
$\mathcal B_{.26W}$. The constant adds only $O(1/L)$ to the entropy bound
in M5.}

\pg{M4b}{Averaging over short powers}
Normalize $e=\mathbf v/(c_0W)$, so $\|\pi(s)e-e\|=\ell(s)/W$.
Use $U,V,U',D$ for the representation matrices of $u,v_Z,u_{uX},h$,
respectively. Conditional on $Y=uX$, the matrices $U,U'$ are independent
and identically distributed, and $V$ is fixed. Put
\[
          a=V^*U^*e-e,\qquad b=V^*U^*U'e-e .
\]
Since $h=g^\ell$ with $\ell\le n$, we have $\|D^je-e\|\le |j|10^{-9}$.
Applying $(UV)^*$ to the displacement vector gives
\[
 \ell(\tau h^j\tau^{-1}u_{uX})/W
 =\|a-D^jb+e-D^je\|\le\|a-D^jb\|+|j|10^{-9}.
\]
Initially take $j=i_1-i_2$ for independent
uniform $i_1,i_2\in[10^4]$. Then $P=\EE_jD^j$ is the product of the
short-power average with its adjoint, hence a positive semidefinite
contraction. Write $g=Ue-e$, $\bar g=\EE[g\mid Y]$, $x^2=\EE\|\bar g\|^2$.
Since $\EE[b\mid u]=a+V^*U^*\bar g$, completing the square yields
\[
 \EE\langle a,Pb\rangle
 \ge -\tfrac14\EE\|P^{1/2}V^*U^*\bar g\|^2\ge-x^2/4 .
\]
Set $v=Ve-e$, $k=Uv$. We have $\|g\|\le R,\ \|k\|\le b_*$, and inversion
invariance of the uniform law on the ball gives
\[
 C=\EE\langle g,k\rangle=-\langle\EE g,v\rangle\le b_*x .
\]
Left multiplication by $UV$ sends $a,b$ to $-g-k$ and $U'e-e-g-k$.
Conditional independence gives
\[
 \begin{aligned}
 \EE(\|a\|^2+\|b\|^2)
 &\le3R^2+2b_*^2+4C-2x^2-2\EE\langle\bar g,k\rangle\\
 &\le3R^2+2b_*^2+2b_*x-2x^2+2Rb_* .
 \end{aligned}
\]
The last line uses $\EE\langle g-\bar g,k\rangle\le Rb_*$. Thus
\[
 \begin{aligned}
 \EE\|a-D^jb\|^2
 &\le 3R^2+2Rb_*+2b_*^2+2b_*x-3x^2/2\\
 &\le 3R^2+2Rb_*+8b_*^2/3 .
 \end{aligned}
\]
Conditioning on $j\ne0$ increases this bound by a factor at most
$10000/9999$. By T2 and Markov's inequality, $\|a-D^jb\|\le R'-.00001$
with probability at least $.001$. The remaining $|j|10^{-9}$ fits in the
allowance $.00001$.

\pg{M4c}{Using several long cycles}
Suppose $c\ge(\omega-r)T$. Take $j_0$ attaining the maximum. By T1, $h$
has at least $d$ cycles of length at least $n^z$. From each choose one
cycle of $h^{j_0}$, of length at least $n^z/10^4$. Let $E$ be the union
of $\lfloor10^{-6}d\rfloor$ such cycles. Partition
$\mathcal B_{2(R+b_*)W}\cap C(h^{j_0})$ by the images of a single point on
each selected cycle. Commutation determines all the images on $E$.
The largest class $\mathcal A$ satisfies
\[
 \log_n|\mathcal A|\ge c-10^{-6}d,\qquad |E|\gg d n^z .
\]
Thus M7 can use $\gamma=z-.0001$. Each cycle is contained in an original
cycle, so $|E|\le dn^{.871}$.

\lead{The first interval of slow growth}
Put $L_{j-1}=\sum_{i<j}r_i$. Take $F_*=R_K$ if $l\ge L_{j-1}$, and
$F_*=R$ otherwise. Then $T(F_*W)\ge b_0T$ for $b_0=1+\max(l,L_{j-1})$.
Set $D=2R+1.64,H=10^5$ and $V_h=(F_*+hD)W$, now using $h$ as an integer
index. Seek the first $0\le h<H$ with
\[
                  T(V_{h+1})-T(V_h)\le\theta T .
\]
If none exists use the volume update of T3. Otherwise take $V=V_h$,
$Z=V_{h+1}$. Then $T(V)\ge(b_0+h\theta)T$. On $G(w)=1$ we have
$\ell(Awv^{-1})\le V+W+2(R+b_*)W=Z$. The displacement of $(A')^{-1}A$
is at most $2V<10^{12}W$. Since $c+rT\ge\max\{ad,\omega T\}$,
\[
                   c-\theta T\ge a(1-(r+\theta)/\omega)d .
\]

\lead{Diagonal contribution}
Revert to $j$ for the tuple length in M2 and omit the primes on the
parameters from T3. Take $m=\lfloor\mu d\rfloor$, $s=\lfloor td\rfloor$,
$\Delta=j-d\le\delta d$, $b=d-m$, $p=m-s+\Delta$.
By M3 the base-$n$ logarithm of the diagonal bound is at most
\[
  [\mu-t+\delta+10^{-6}-a(1-(r+\theta)/\omega)]d+O(1)<-\eta d .
\]

\pg{M5}{Sampling histories and fixing common lists}
Suppose $c<(\omega-r)T$, so $d/T\le\omega/a$. Choose $A$ uniformly
in $\mathcal B_{.26W}$ and independently sample $k=\lfloor\kappa T\rfloor$
points $P_i$ uniformly with replacement from $F$. Write $X_i=AP_i$.
For entropy to base $n$, the chain rule, exchangeability and conditioning
give
\[
 k\Ent(P_k\mid X,P_{<k})\le\Ent(P\mid X)\le\omega T+O(1/L) .
\]
A history consists of the first $k-1$ pairs $(X_i,P_i)$. For each output
history at most $2\cdot10^7 n^{\omega T}$ input histories are possible.
The probability of each history is the number of compatible permutations
divided by $|F|^{k-1}n^T$. Since $|F|\ge n^a$, histories with fewer than
$n^{[1-(1-a)\kappa-\omega-\epsilon]T}$ compatible permutations have total
probability at most $n^{-\epsilon T+O(1)}$.

Choose $\lambda_1$ with $\omega/\kappa<\lambda_1<\lambda/2$,
using $2\omega<\kappa\lambda$. Fix a history attaining the count above
for which the entropy of the last preimage conditional on the last
image is below $\lambda_1$. This is possible by the entropy bound and
the vanishing exceptional probability. Choose $\lambda_1<\lambda_2<\lambda/2$.
At each output keep the preimages of conditional probability at least
$n^{-\lambda_2}$. Use the empty list at any output of probability zero. Markov's inequality applied to the negative logarithm
of the conditional probability gives agreement probability at least
$1-\lambda_1/\lambda_2$. The compatible permutations are uniform given
the history, independently of $P_k$. A positive proportion of them
therefore agree with these lists on a positive proportion of $F$.

Choose two such permutations $A,B$ independently and uniformly, and
choose $j$ uniformly in $[n]$. Section M5a gives an expected number
$\gg |F|$ of simultaneous agreements and an expected number at most
$|F|n^{2\lambda_2+o(1)}$ of candidate pairs. The first bound uses the
mean density on each cycle. The second conditions on $j\bmod q$ and
uses T1. We may thus fix $j$ so that a positive proportion of pairs have
both $\gg |F|$ simultaneous agreements and at most
$|F|n^{(\lambda+2\lambda_2)/2}$ candidates.

Group the successful pairs by the product $Ag^jB^{-1}$ in
$\mathcal B_{.521W}$, using $\ell(g^j)\le 10^{-9}W$,
and take the first components of the largest group as $\mathcal A$.
The product and the first component determine the second. Any reference
pair in this group supplies common image lists. Discarding excessively
long lists loses only $o(|F|)$ inputs. We obtain $E=F$, $|E_v|\gg|F|$,
$V=.26W$ and $Z=1.52W$, since on $G(w)=1$ the record has
displacement at most $(.26+1+.26)W$. Thus
\[
 \log_n|\mathcal A|\ge [1-2(1-a)\kappa-2\omega-.0176-3\epsilon]T .
\]
Indeed the two permutations cost at most $2\epsilon T$ in the exponent
from the history threshold, and the remaining $\epsilon T$ absorbs the
constant proportions.

Take $m=\lfloor d/2\rfloor,b=d-m$. In M3, $K=n^{o(d)}$ since the
agreement proportions are bounded below and $d=o(|F|)$. With
$p\le(.5-t+\delta)d+1$, the base-$n$ logarithm of the diagonal bound
divided by $T$ is at most
\[
\begin{aligned}
 &-1+2(1-a)\kappa+2\omega+.0628\\
 &\qquad+\big((1+\lambda)/2-t+\delta\big)\omega/a
         +3\epsilon+o(1)<-\eta\omega/a .
\end{aligned}
\]
With $\epsilon=10^{-5}$ this still saves strictly more than $\eta d$
in the exponent.

\pg{M5a}{From candidate preimages to common image lists}
Write $f=|F|$ and denote the preimage list at $x$ by $I_x$,
where $|I_x|\le n^{\lambda_2}$. For each retained permutation $A$ set
$G_A=\{y\in F:y\in I_{Ay}\}$. Use $A,B,j$ as in M5. Every residue of $j$
modulo $\ell$ has probability at least $1/(2\ell)$. Averaging around each
cycle and using Cauchy--Schwarz gives
\[
 \EE|G_A\cap g^jG_B|\ge
  \tfrac12\sum_{C:\,\ell\text{-cycle}}\frac{(\EE|G_A\cap C|)^2}{\ell}
  \ge(\EE|G_A|)^2/(2f)\gg f .
\]
Count candidate pairs $(x,y)\in[n]\times F$ satisfying
\[
                  y\in I_{Ax},\qquad g^{-j}y\in I_{Bg^{-j}x}.
\]
If $x$ lies on a $q$-cycle, condition on $j\bmod q$. This fixes the
second list. The point $g^{-j}y$ runs periodically through
$\ell/\gcd(q,\ell)$ positions, each with probability at most
$\gcd(q,\ell)/\ell+2q/n$ since $q\le n^{.871}$. Combining the two list
sizes gives the following bound on the expected count, by T1,
\[
 n^{2\lambda_2}\sum_q f_q\left(\frac{\gcd(q,\ell)}{\ell}+\frac{2q}n\right)
 \le f n^{2\lambda_2+o(1)} .
\]
The simultaneous agreement count is at most $f$, so the two requirements
in M5 hold together with probability bounded away from zero.

If $Ag^jB^{-1}=A_*g^jB_*^{-1}$ and $Ay=A_*x$, then
$Bg^{-j}y=B_*g^{-j}x$. Apply the candidate count to the reference pair
$(A_*,B_*)$ and include $A_*x$ in the image list for each corresponding
$y$. Indeed, for any pair $(A,B)$ in the chosen group and any
$y\in G_A\cap g^jG_B$, take $x=A_*^{-1}Ay$. The two identities imply
$y\in I_{A_*x}$ and $g^{-j}y\in I_{B_*g^{-j}x}$. Consequently the
common list at $y$ contains $A_*x=Ay$.
Emptying all lists longer than $n^\lambda$ costs at most
$O(fn^{\lambda_2-\lambda/2})=o(f)$ inputs, uniformly for every
permutation in the group.

\pg{M6}{Initial conditioning and the signed density difference}
We compare $\EE_0 C_{\rm far}^2$ or
$\EE_0[G(w)\ind_{A\ne A^\prime}C]$, according as $q=4$ or $q=2$,
with a reference experiment. Here $q$ counts all the tuples in the
$q/2$ ordered pairs $(X_l,Y_l)$, with the far restriction on both
pairs when $q=4$. The reference first draws $w\sim\sigma$,
then $u$ uniformly among all permutations satisfying $uR\subset wE$.
The remaining steps use the same sampling and resampling rules as before.
Put $m=\lfloor\mu d\rfloor$, $b=d-m$, $p=m-s+\Delta$,
$\Delta=j-d$, $e=|E|$ and $\xi=n^{-.145d}$.
In the base experiment we may draw $u,w$ independently from $\sigma$
and insert the weight
\[
                 \ind_{uR\subset wE}(n)_b/(e)_b .
\]
Indeed the normalizing probability for each fixed $u$ has relative error
$O(\xi)$ by $b\le d$. Since $|C|,C_{\rm far}^2\le1$ (a restriction of
a permutation matrix to a subset of its entries is a contraction),
this costs $O(\xi)$ once, before expansion. In the reference experiment
the corresponding normalizing probability is exactly $(e)_b/(n)_b$
for each $w$.

Split $R=(R_1,R_2)$ into lengths $a_*=d-2m$ and $m$. First decompose by
$uR_1=wY_1=Z_1$ for $Y_1$ from $E$. Including the factor
$(n)_{a_*}/(e)_{a_*}$ gives first-batch weights with entrywise relative
error $O(\xi)$. Conditional on these prescribed images, initially sample
the two remaining maps under their separate conditional laws. Each has
$2m$-tuple relative error $O(\xi)$ or better. Now insert the second weight
\[
           \ind_{uR_2\subset w(E\setminus Y_1)}(N)_m/(e-a_*)_m,
                   \qquad N=n-a_* .
\]
For each first batch the conditional mean of this weight is $1+O(\xi)$.
After weighting the two maps can be dependent.

In a matrix entry let $B$ list the distinct labels of $P_0$ and
the $q$ suffix tuples. Then $t=|B|\le m+(q-1)s+\Delta\le2m$.
Given $uB=Z$, let $P_Z,P_Z^0$ denote the actual and reference
conditional densities of the unordered set underlying $uR_2$, relative
to the uniform probability measure on $m$-subsets of the $N$ remaining
labels. These densities are taken before inserting the second weight.
Set
\[
             F_Z=(N)_t\Pr(uB=Z)P_Z-P_Z^0 .
\]
This incorporates the error in the marginal law of $Z$, so we can
sum using uniform $Z$.

\lead{The order of sampling}
For instance, take $b=1$, $R=(1)$, $E=\{1\}$, with $w$ drawn from
a mixture of the uniform law and the identity with weights
$1-\alpha,\alpha$. Drawing a uniform $u$ first and then conditioning
$w$ on $w1=u1$ gives $\Pr(u1=1)=1/n$. Drawing $w$ first and completing
$u$ uniformly gives $(1-\alpha)/n+\alpha$. The distinction persists
for every $\alpha>0$.

\pg{M7}{Inclusion operators and the actual relabelling law}
Put $h_0=\min(m,2m-t)$. For $r\le h_0$ the density difference on
a random $r$-subset of $uR_2$ is pointwise $O(\xi)$, since the joint
specification uses at most $2m$ images. The reference density is at most
two by $mt/N=o(1)$. For $r>h_0$ constrain only the first $h_0$ labels
in a random ordering. This gives density at most $O(n^{r-h_0})$.
Both nonnegative densities have bounded total mass, so the squared
norm of their difference is also $O(n^{r-h_0})$ in the latter case.

Let $M_Z(w)$ be the average of $F_Z$ over all $m$-subsets of
$w(E\setminus Y_1)$. Section M7a gives the squared singular value
$(1-r/j)(1-r/(N-j+1))$ for one level of the inclusion operator.
Consequently, recovering the squared norm of the exact degree-$r$
component from the $r$-subset marginal costs at most $2\binom mr$.
Averaging up to level $e-a_*$ multiplies its squared norm by at most
$(m/(e-a_*))^r\le n^{-\gamma r}$, with $\gamma=a-.0136$ or $z-.0001$
in M5 or M4c, respectively.

Write $\EE_*$ for expectation when $w$ is completed uniformly after
the first batch. Since $m-h_0\le(q-1)s+\Delta$,
\[
 \EE_* |M_Z|^2\le n^{o(d)}\big(\xi^2+n^{(q-1)s+\Delta-\gamma m}\big).
\]
Returning to the actual law of $w$, the quadratic expansion uses at most
$2m$ images. Its extra error is $O(\xi)\EE_*(\operatorname{av}|F_Z|)^2$.
Since $P_Z^0\le2$, we have $\operatorname{av}|F_Z|\le |M_Z|+4$.
The same bound therefore holds with $\xi$ in place of $\xi^2$.
Bounding this term directly by $\norm{F_Z}_2^2$ could introduce a large
loss.

\lead{Resampling kernel}
For fixed $Z,w$, the image $uP_0$ is known. The conditional probability
$\psi(Z,w)$ of all the suffix equations $AuX_l=A'uY_l$ is independent
of the remaining value $uR_2$, since resampling uses the base law.
For $q=2$, include $G(w)\ind_{A\ne A^\prime}$ in the event. After the first-batch comparison, the error
for a matrix entry is the average of $M_Z(w)\psi(Z,w)$.

\pg{M7a}{Exact losses for the inclusion operators}
Equip the $j$-subsets of an $N$-element set with the uniform probability
inner product. Let $D_j$ average over all $j$-sets containing a specified
$(j-1)$-set. Its adjoint $U_{j-1}$ averages by deleting a uniform point.
For $|A|=r$ put $f_A(S)=\ind_{A\subset S}$. Counting gives
\[
 \begin{aligned}
 D_j f_A&=\big(1-r/(N-j+1)\big)f_A+
                   \frac{\sum_{a\in A} f_{A\setminus\{a\}}}{N-j+1},\\
 U_{j-1} f_A&=(1-r/j)f_A .
 \end{aligned}
\]
For $r=j$ the first term on the right in the first identity vanishes
identically. Both operators preserve the filtration spanned by the
$f_A$ of degree at most $r$. By adjointness they preserve the corresponding
orthogonal differences as well. Computing $U_{j-1}D_j$ modulo lower degree
now yields the squared singular value in M7. The down operator kills
degree $j$.

For a random $r$-subset marginal of an $m$-set density the squared factor
on exact degree $r$ is
\[
  \binom mr^{-1}\prod_{j=r+1}^m(1-r/(N-j+1))
                         \ge \tfrac12\binom mr^{-1},
\]
since $m^2/N=o(1)$. Averaging up from $m$ to $e'=e-a_*$ gives squared
factor at most
\[
          \prod_{j=m+1}^{e'}(1-r/j)=\frac{(m)_r}{(e')_r}
                           \le(m/e')^r .
\]
For $r>h_0$ the combined exponent is at most $r-h_0-\gamma r$, largest
at $r=m$. The lower degrees use the $\xi^2$ bound. The factor
$2^{O(m)}$ in summing over degrees is $n^{o(d)}$. Here $e'\le n^{.885}$,
so every level lies below the middle layer.

\pg{M7b}{The weights in a matrix entry}
Fix the first batch $Y_1,Z_1$. Draw the remaining parts of $u,w$
independently and record $uB=Z$ on the distinct labels. Let $S$ be
the set underlying $uR_2$ and $H=w(E\setminus Y_1)$. For fixed $Z,w$,
resampling $(A',v')$ uses $uP_0,w$ and the record determined by $A,v$.
It reads neither $S$ nor the order of the images of $R_2$. This justifies
the representation of the remaining event by a function
$\psi(Z,w)\in[0,1]$.

If $S$ has density $P_Z$, the conditional mean of the second weight is
\[
  \frac{(N)_m}{(e-a_*)_m}
        \frac{\sum_{S\subset H,\ |S|=m} P_Z(S)}{\binom Nm}
           =\operatorname{av}_{S\subset H,\ |S|=m}P_Z(S).
\]
Including the marginal factor, the difference is
$\EE[M_Z(w)\psi(Z,w)]$ for uniform $Z$ and actual $w$. In both models
$w$ has the same untruncated remaining law. The first-batch weights can
be compared on the entire bounded expression before its expansion, at
a single cost $O(\xi)$, using the uniform bound on the conditional mean
of the second weight.

\lead{Quadratic expansion}
For $m$-sets $S,S'$ their union has size at most $2m$. Thus
$\Pr_w(S\cup S'\subset H)$ has relative error $O(\xi)$ compared to
uniform completion. Taking absolute values of the coefficients in
this expansion gives
\[
  |\EE M_Z^2-\EE_* M_Z^2|
      \ll \xi\EE_*(\operatorname{av}|F_Z|)^2
      \ll \xi(1+\EE_* M_Z^2).
\]
This uses $\operatorname{av}|F_Z|\le |M_Z|+4$ before squaring.

\pg{M8}{Summing the suffixes and estimating the reference law}
The reference density $P_Z^0$ is at least one on sets avoiding $Z$.
Hence its average inside $w(E\setminus Y_1)$ is at least
$1-mt/(e-a_*)>1/2$. Write $p_{\mathbf X\mathbf Y}$ for the probability
of the corresponding event in the reference experiment conditional
on the first batch. Under independent uniform $Z$ and actual $w$,
$\EE\psi^2\le2p_{\mathbf X\mathbf Y}$. For fixed $\mathbf X$,
$\sum_{\mathbf Y}p_{\mathbf X\mathbf Y}\le1$, since all entries use
the same reference experiment. Put $U_{\mathbf X}=\prod_l|\varphi(X_l)|$,
where there are $q/2$ suffixes in $\mathbf X$ and $q/2$ in $\mathbf Y$.
For each $\mathbf X$ the sum of $U_{\mathbf Y}\sqrt{p_{\mathbf X\mathbf Y}}$
over $\mathbf Y$ is at most one by Cauchy--Schwarz. Since
$\|U\|_1\le n^{qs/4}$,
\[
 \sum_{\mathbf X,\mathbf Y}U_{\mathbf X}U_{\mathbf Y}
      \sqrt{p_{\mathbf X\mathbf Y}}\le n^{qs/4}.
\]
Applying Cauchy--Schwarz to $\EE[M_Z(w)\psi(Z,w)]$ and using M7 gives
a total error $n^{-ed+o(d)}$, with $t_0$ the tabulated value of
$s/d+o(1)$ and
\[
 e=\tfrac12\left(\min\{.145,\gamma\mu-(q-1)t_0-\delta\}-qt_0/2\right).
\]

\lead{Reference law}
Condition only on $uP,w,A,v,A',v'$. Conditioning on $\mathcal O$
would reveal all of $u$. With the stated conditioning the resampling
kernel only reads $uP_0$ from $u$, so the remaining bijection is uniform.
In the case of complete agreement with singleton lists, the quotient
preserves the complement since $v,v'$ agree on $E$. By H1 the
off-diagonal expectation is at most $n^{-.129s+o(s)}$.
Indeed $s\le n^{.0135}$ gives $s/(n-i-s)\le n^{-.986+o(1)}$, whose
cube root is below $n^{-.129}$ by a fixed power.

For lists with several entries the quotient need only induce a partial
injection on the complement. In the pattern count of H2 each compatible
pattern saves at least $(1-u_0-v_0)s$ in the exponent. Eliminating
singleton variables and enumerating patterns costs at most
$2^{4s}(4s)^{4s}(4s+1)$, or $.054s+o(s)$ in the exponent. Add the reference
and transfer bounds before taking the square root. Both save more than
$(\lambda/2+2\eta)d$ in the exponent. Since $b=\lceil d/2\rceil$, the
factor $n^{\lambda b/2}$ still leaves a saving of $\eta d$.
See M8a for margins.

For T2a take $u_0=U/t,\ v_0=3Y/t$, where $U=q_*/.129,\ Y=q_*/.986$,
and $q_*$ is the near-term parameter. The direct estimate for near terms
requires enough unused labels among the $d$ controlled images. Sections
M8b--M8c reduce the number of list values paid for in the second moment,
while preserving all matching conditions. T3 uses the complete singleton
case of M3 and requires no near-term estimate.

\pg{M8b}{Revealing some list values in advance}
For T2a let $b=\lceil d/2\rceil$, $0<\rho_*<.5$, $m_*=\lfloor\rho_*d\rfloor$.
Use $m_*$ only in the near-term proof. Split $R=(R_1,R_2)$ into parts of
lengths $b-m_*,m_*$. Keep the base experiment and $L_v$ of M2. Enlarge
the original record to
\[
     \mathcal O_*=(\mathcal O,AuR_1),\qquad J_*=AuR_2 .
\]
Draw $(A',v')$ independently conditional on $\mathcal O_*$. Put
$p_y^*=\EE_0[L_v\ind_{J_*=y}\mid\mathcal O_*]$ and replace $D$ by
\[
      D_*=\frac{L_v L_{v'}\ind_{J_*=J_*'}}{p_{J_*}^*}.
\]
For any function of the two candidates the weighted expectation is
unchanged. Indeed, given $\mathcal O$, let $p_a$ be the base probability
of $AuR_1=a$, and write $p_{(a,y)}$ for the original weighted mass
of $J=(a,y)$. For $p_a>0$, the new kernel multiplies the joint probability
of any pair with common first part $a$ by $1/p_a$. Its denominator is
$p_y^*=p_{(a,y)}/p_a$, exactly cancelling this factor. Pairs with unequal
first parts have zero weight in either calculation.

\lead{Second moment}
Given $\mathcal O_*$, only the final $m_*$ list values remain unspecified
on $L_v>0$. The argument of M3 now gives
\[
             \EE_0[D_*^2\mid\mathcal O_*]\le K^2 n^{\lambda m_*}.
\]
Here $K$ is the density bound in M2, with $K=n^{o(d)}$ in T2a.
For a row event $\mathcal D$ of the near part, Cauchy--Schwarz gives
\[
     \EE_0[D_*\ind_{\mathcal D}]
               \le n^{\lambda m_*/2+o(d)}\Pr_0(\mathcal D)^{1/2}.
\]
This also holds for $\lambda=0$. In M8c the base probabilities use the
enlarged resampling record. Once $w,z,uP_0,uR_1$ and the corresponding
$A$-images are known, the kernel never reads $uR_2$.

\pg{M8c}{Near row sums for long prefixes}
Fix an input suffix. Include $A\ne A'$ and $G(w)=1$ in $\mathcal D$,
as required for a nonzero off-diagonal weighted term. A near entry
forces $\pi=(A')^{-1}A$ to have at least $Ud-O(1)$ loops or at least
$3Yd-O(1)$ nonloop arrows within the $u$-image of that suffix.
In the latter case select at least $Yd-O(1)$ arrows with disjoint
endpoints. There are only $2^{O(s)}$ choices of position sets when
we specify source and target sets but allow arbitrary pairings.
Fix one choice for now.

In the reference experiment of M6, conditional on $uP,w,A,v,A',v'$,
the rest of $u$ is uniform. The nonidentity quotient has fewer than
$n^{.871}$ fixed points, since $\ell(\pi)\le 2V$. Both event
probabilities are at most $n^{-q_*d+o(d)}$. Loops give
$.129U=q_*$, and permuting $y=Yd+O(1)$ targets costs at most
$y!\le n^{.0135y+o(d)}$.

\lead{Transfer to the actual relabelling}
As in M6, first specify $uR_1=wY_1$. Each remaining law has precision
on $d-b+m_*\ge2m_*$ labels. Combine $P_0$ and the tested positions into
a list $B$ of length at most $p+Ud+O(1)$, since $2Y<U$. This fits in the
remaining precision by $p=\lfloor d/2\rfloor-s+\Delta$ and T2a.
In M7 put $m=m_*$, $h_0=\min(m_*,d-b+m_*-|B|)$. Then
\[
 m_*-h_0\le\max\{0,(\delta-t+U)d+O(1)\}.
\]
If $h_0=m_*$ there is no high-degree error. Otherwise T2a gives
$(a-.0136)\rho_*>\delta-t+U+q_*$. In both cases
$\EE |M_Z|^2\le n^{-q_*d+o(d)}$. Retain $A\ne A'$ and $G(w)=1$ in the
event when applying the transfer estimate. By M8b its kernel only uses
$uB,w$ and the first batch. The lower bound for the reference density
average in M8 therefore gives $\EE\psi^2\le n^{-q_*d+o(d)}$ upon averaging
over the first batch as well. Cauchy--Schwarz with these same averaging
variables bounds the probability error by $n^{-q_*d+o(d)}$.
Sum over position choices and apply M8b. The row sum is at most
$n^{-(q_*-\lambda\rho_*)d/2+o(d)}$. Exchange the two candidates for the
column sum. The row and column bounds imply the claimed operator estimate.

\pg{M8a}{Margins in the low range}
Set $\epsilon=10^{-5}$ in T2a. The parameter $q_*$ measures reference
decay for near terms. For $\rho_*=0$ use M3 directly. For $\rho_*>0$
use M8b--M8c. Both compute near terms for the same $D$-weighted pair law
and the diagonal is counted once. Write $e$ for the transfer exponent
in M8.

\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Case & Margin after subtracting the required exponent & Lower bound\\\midrule
T2a & Diagonal, per unit of $T$ & $.00071$\\
T2a & $q_*-\eta$, direct estimate & $1.50\cdot10^{-7}$\\
T2a & $q_*-\lambda\rho_*-2\eta$, enlarged record & $1.49\cdot10^{-7}$\\
T2a & $(1-.054)t-U-3Y-\lambda/2-2\eta$ & $4.05\cdot10^{-6}$\\
T2a & $e-\lambda/2-2\eta$ & $5.00\cdot10^{-6}$\\
T3 & Diagonal, per unit of $d$ & $.0000199$\\
T3 & $.129t'-\eta'$ & $1.99\cdot10^{-7}$\\
T3 & $e-\eta'$ & $4.99\cdot10^{-6}$\\\bottomrule
\end{tabular}
\end{center}

In T2a, $d/T\le\omega/a$, so the diagonal has a strict margin per unit
of $d$ as well. Taking square roots halves the relevant margins.
A uniform extra saving of $10^{-8}d$ can still be retained after
absorbing rounding, $n^{o(d)}$ factors, and summation over levels.

\lead{Denominators and truncation}
The denominator in M2 may depend on $uR$. For complete singleton lists
M3 uses a nonnegative squared norm. For partial agreement or multiple
entries, use the second moment in M3 on the far part and M3 or M8b on
the near part. These steps eliminate the denominators before applying
M7. The indicator $G(w)$ enters only the relevant event kernel.
The quadratic expansion of $M_Z$ still uses the full relabelling law.

Tables T4--T15 give the parameters for the rational comparisons in
T2a and T3.

\section{Many fixed points and amplification}
\pg{M9}{Counting conjugates with five or twenty colours}
We construct the auxiliary family from a nonidentity witness $h\in\mathcal B_W$
for the lower fixed-point threshold. On each nontrivial $q$-cycle of $h$
take $\lfloor q/2\rfloor$ disjoint edges joining consecutive points.
Write $\theta$ for the fraction of points covered. In a middle range the
fraction of fixed points is $o(1)$, so $\theta\ge .66$ for large $n$ and
we take $m=5$. In the high range $\theta\ge .32\cdot 2/3$ by the
small-support test, and we take $m=20$. Independently relabel this
matching $m$ times, giving one colour per relabelling. In the middle
ranges use the original $d_0$-tuple law supported on $\mathcal B_U$.
The current law need only satisfy (M) and the specified accuracy there.
In the high range use the current law $\sigma$ supported on
$\mathcal B_W$. Thus every relabelling has displacement at most $W$.
In each case $B=(m-1)\theta>2$.

Set $R=\lceil4L\rceil$. From $z$ count paths of length $R$ with distinct
vertices and different colours on consecutive edges, giving each path
weight $(m\theta)^{-1}B^{1-R}$. Let $P_z(y)$ denote the total weight
ending at $y$, and $Z_z$ the total weight from $z$.
The existence of one or two specified coloured paths can be expressed
as a disjoint sum of specifications of preimages using at most $4R+4\le d_0\le d$
labels. By inversion invariance and the tuple estimate, these nonnegative
moments can be computed in the independent uniform model up to a relative
error $O(n^{-2d_0})$.

Successive exposure gives $\EE Z_z=1+O(R^2/n)$. Indeed, at a new vertex
each permitted colour supplies a fresh edge leading outside the vertices
already visited with conditional probability $\theta+O(R/n)$.
Now fix a first path. After a second path diverges, its expected one-step
weight entering the first path from outside is $O(R/n)$. Inside the first
path at most two known edges are available, so the expected weight
remaining inside is at most $2/B+O(R/n)<1$. From either location the
expected weight moving outside is at most $1+O(R/n)$. Section M9a gives
the resulting bounds $O(R/n)$ on the inside weight after divergence and
$O(R^2/n)$ on the cumulative increase of the outside weight.
A shared initial segment of length $j\ge1$ has weight
$(m\theta)^{-1}B^{1-j}$ and leaves $m-2$ colours at divergence.
Summing gives
\[
 \begin{aligned}
 \EE Z_z^2&\le\frac{m-1}{m}+
 \frac{m-2}{(m-1)m\theta(1-1/B)}+o(1)<1.3,\\
 \EE\sum_y P_z(y)^2&=O(R/n).
 \end{aligned}
\]

The quantity $2Z_z/1.3-Z_z^2/1.3^2$ is at most one and has expectation
at least $1/1.3-o(1)$. The event that its average over $z$ exceeds $.73$
therefore has probability at least
$(1/1.3-.73-o(1))/(1-.73)>.1$. By Markov's inequality the event that
$\sum_{z,y} P_z(y)^2$ exceeds one hundred times its expectation has
probability at most $.01$. Hence we can simultaneously make the first
average exceed $.73$ and arrange $\sum_{z,y}P_z(y)^2=O(R)$. More than $.72n$ points
then satisfy $Z_z>.001$. Discard all components of the coloured graph
where fewer than $.01$ of the vertices satisfy this inequality.
The remaining components cover more than $.68n$ points. In a component
of size $k$ each qualifying vertex contributes at least $(.001)^2/k$
to the sum of squares by Cauchy--Schwarz on endpoints. Thus each such
component contributes at least $.01(.001)^2$, and there are $O(L)$ of them.

For $b\in\mathcal B_W$ record the $b$-conjugates of the $m$ relabelled
witnesses and the images of one representative per retained component.
As shown below, this determines $b$. Since $T=T(W)\ge(1-o(1))d$
and $T/L\to\infty$, the product of the numbers of possible conjugates
in the $m$ colours is at least $n^{T-O(L)}$. Some colour thus provides
at least $n^{.199T}$ distinct conjugates for $m=5$, or $n^{.049T}$ for $m=20$.

\pg{M9a}{Re-entry into the first path}
Reveal just the matching edges prescribed by the first path. For each
colour, the remaining matching is uniform with the remaining size on
the unused points of that colour. Classify the second path by its common
initial segment with the first. After divergence let $U_j,I_j$ be the
expected weights outside and inside the first path after $j$ further
steps, factoring out the weight of the common segment. A fresh edge
meets the first path with conditional probability $O(R/n)$. At most two
known edges of the first path are available at a vertex inside it. The
second path cannot reuse one of its own traversed edges by vertex
distinctness. Choose $\rho$ strictly between the uniform upper bound
for $2/B$ and one. For large $n$,
\[
  U_{j+1}\le(1+O(R/n))(U_j+I_j),\qquad
  I_{j+1}\le O(R/n)U_j+\rho I_j .
\]
Immediately after divergence $I_0=O(R/n)$. Summing the second inequality
and substituting into the first permits absorption of
$O(R^2/n)\max_j U_j$. We obtain $U_j\le U_0+O(R^2/n)$ and $I_j=O(R/n)$.

Divergence at the starting vertex allows $m-1$ colours and contributes
$(m-1)/m+O(R/n)$ at the first step. After $j\ge1$ common steps extract
$(m\theta)^{-1}B^{1-j}$. The step of divergence then contributes
$(m-2)/(m-1)+O(R/n)$. Complete agreement has weight
$O(B^{-R})=o(1/n)$. The geometric sum gives the first bound of M9,
and equal endpoints require the second path to end inside the first,
giving the second bound.

\lead{From paths to conjugates}
Write $h_i=w_i h w_i^{-1}$ for the witnesses in the $m$ colours. Each
edge of colour $i$ joins two points on an orbit of $h_i$. If two candidates
give the same record, their quotient commutes with all $h_i$ and fixes
every recorded representative. It therefore fixes all vertices of
the retained components. Its displacement is at most $2W$ and its support
is less than $.32n$, so the small-support test forces it to be the identity.
Every $b h_i b^{-1}$ has displacement at most $5W$ and as many fixed
points as $h$.

\pg{M10}{The three middle ranges}
Let $n^{1-\alpha}$ be the lower bound on the fixed points of the witness
already in $\mathcal B_W$, and $n^{1-\beta}$ the upper bound for
nonidentity elements of $\mathcal B_{10^{12}W}$. Set
$s=\lfloor.2499d\rfloor$, $d'=d+\lfloor\delta d\rfloor$ and use near
threshold $2u_0s$ with $v_0=u_0$.
\begin{center}\small
\begin{tabular}{@{}lccccc@{}}\toprule
Range & $\alpha$ & $\beta$ & $\delta$ & $u_0$ & $\eta$\\\midrule
Middle I & $.129$ & $.055$ & $.15$ & $.005$ & $.00006$\\
Middle II & $.055$ & $.0003$ & $.23$ & $.04$ & $.0000025$\\
Middle III & $.0003$ & $.000005$ & $.235$ & $.059$ & $.000000072$\\\bottomrule
\end{tabular}
\end{center}

If $T(7W)>1.05T$, replace $W$ by $7W$ and retain $\sigma,d$. Otherwise use the family from
the five-colour argument with $E=[n]$ and the singleton list $\{x\}$
at each $x$. Take $b=i$, $p=0$, $V=W$, $Z=7W$.
Here $E_v=\fix(v)$ and $|E_v|\ge n^{1-\alpha}$. Retain the indicator
$G(w)$ in M2. On $G(w)=1$ the displacement of $Awv^{-1}$ is at most
$W+W+5W=7W$. By (M), the density bound in M2 satisfies
$K\le 200(n)_i/(\lfloor n^{1-\alpha}\rfloor)_i\le n^{\alpha i+o(d)}$.
In the base experiment the condition $uR\subset wE$ is automatic and
$P_0$ is empty, so the resampling kernel is independent of $u$.
The square of the far part uses
at most $4s\le d$ labels. The product of the four $\ell^1$ norms
of the suffix vectors bounds the error in transferring to uniform
relabelling by $n^{2s-2d}$.

By M3 and H2 the base-$n$ logarithms of the diagonal, near and far
bounds, respectively, are at most
\[
 \begin{aligned}
  &(.05-.199)T+\alpha i+o(d),\\
  &-\beta u_0s+o(s),\\
  &\alpha i-(1-2u_0-.054)s/2+o(d).
 \end{aligned}
\]
Here $i\le (1+\delta-.2499)d+1$. All three ranges satisfy
$d-i>u_0s+2$ for large $n$, supplying the labels for the near estimate.
Each displayed bound is strictly below $-\eta d$, with a fixed positive
margin per unit of $d$. For instance, the first far estimate uses
$.468\cdot.2499-.129\cdot.9001=.0008403$, and the third near estimate
uses $.000005\cdot.059\cdot.2499=.0000000737205$.
The smallest margin in the three rows exceeds $1.7\cdot10^{-9}$
per unit of $d$. In particular we can retain $10^{-10}$ after absorbing
rounding and the uniform error terms. In the high range we use twenty
colours and two selection procedures.

\pg{M10a}{Two selection procedures and their stopping rules}
A nonidentity element of $\mathcal B_W$ now fixes at least $n^{1-a_0}$
points, where $a_0=.000005$. By M9, twenty colours give at least
$n^{.049T}$ distinct conjugates in $\mathcal B_{5W}$. Retain these
conjugates without translating them yet.

Start at $a=a_0$ and set
\[
             r=1.6(a_0/a)^{1/5}.
\]
If some centre in the current family has a proportion greater than
$n^{-300ar^2T}$ of members agreeing with it on more than $n^{1-a/2}$
positions, keep exactly those members, record the centre, halve $a$
and recompute $r$. The centre belongs to its own neighbourhood.
At every stage the cumulative logarithmic loss divided by $T$ is at most
\[
            \sum_{j\ge0}300a_0(1.6)^2\,2^{-3j/5}<.016 .
\]
Thus at least $n^{.033T}$ members survive. After each selection some
surviving member differs from the recorded centre. Their quotient lies
in $\mathcal B_{10W}$ and fixes more than $n^{1-a}$ points for the updated
$a$. The small-support test implies $aL\ge\log(1/.68)>.38$.
Consequently the procedure terminates.

If a selection occurred, left multiply all surviving members by the
inverse of the last centre. Otherwise leave the family unchanged.
We obtain $\mathcal C\subset\mathcal B_{10W}$, each member fixing at
least $n^{1-a}$ points. Each centre has a proportion at most
$n^{-300ar^2T}$ of partners agreeing on more than $n^{1-a/2}$ points,
since simultaneous left translation preserves agreement. In particular,
\[
 .38/L\le a\le .000005,\qquad r=O(L^{1/5}),\qquad
 ar^2\le1.28\cdot10^{-5}.
\]

\lead{Common fixed points}
Start with $E=[n]$, put $E_v=E\cap\fix(v)$, and define
$\epsilon=.008a/r$, $\delta=n^{-2arT}$. If a proportion greater than
$\delta$ of ordered pairs satisfies
\[
            |E_v\cap E_{v'}|> n^\epsilon |E_v|\,|E_{v'}|/|E|,      \tag{21}
\]
choose a member $v$ with a proportion greater than $\delta$ of such
partners, keep only these partners, and replace $E$ by $E_v$.
Each selection multiplies the lower bound on the fixed-point density
of every surviving member in the new reference set by $n^\epsilon$.
The initial lower bound is $n^{-a}$, so at most $125r$ steps are possible.
The additional logarithmic loss is at most $250ar^2T<.0045T$.
Denote the resulting family by $\mathcal A$, of size at least $n^{.028T}$.

\pg{M10b}{Removing members with too many bad partners}
Still writing $E_v=E\cap\fix(v)$, each change of reference set retained
a fraction at least $n^{-a}$. Hence
\[
 |E_v|\ge n^{-a}|E|,\qquad |E|\ge n^{1-125ar},\qquad
 |E_v|\ge n^{1-(125r+1)a}.
\]
At most a fraction $\delta$ of ordered pairs satisfies (21).
For each centre the fraction of partners from the first type of bad
pair is at most $n^{-50ar^2T}\le\delta$, accounting for the second
selection loss. Together the two types comprise at most a fraction
$2\delta$ of all pairs, including equal members.

\lead{Choosing an interval of slow growth}
Beginning at $V=W$ take $\lceil10/(a^{1.06}r)\rceil$ consecutive
intervals of length $11W$. If every interval satisfies
\[
                  T(V+11W)-T(V)>.1arT ,
\]
the final volume parameter is at least $T/a^{.06}$ at radius at most
$130W/a^{1.06}$. This is the volume update of M12c. Otherwise fix a
left endpoint $V$ with increment at most $.1arT$.

Before sampling, remove members with more than $8\delta|\mathcal A|$
bad partners. This removes at most a quarter of the family.
Keep the notation $\mathcal A$ for the remaining members, each with
at most $12\delta|\mathcal A|$ bad partners.

Draw independently $A$ uniformly in $\mathcal B_V$, $v$ uniformly in
$\mathcal A$, and $u,w\sim\sigma$. Set $z=Awv^{-1}$. Resample $(A',v')$
conditional only on $w,z$, revealing no prefix images. For each fixed
$w$ the compatible $(A,v)$ are uniform in the fibre. Given a member
$v$ there, each partner $v'$ determines at most one $A'$. Thus
\[
 \Pr((v,v')\text{ bad})\le
         12\delta |\mathcal B_{V+11W}|/|\mathcal B_V|\le 12 n^{-1.9arT}.
         \tag{22}
\]
In detail, a fibre of size $m_z$ has at most $12\delta|\mathcal A|m_z$
bad pairs. The conditional joint probability of a pair is $m_z^{-2}$,
and the fibre probability is $m_z/(|\mathcal B_V||\mathcal A|)$.
Multiplication cancels $m_z$. Summing over $z\in\mathcal B_{V+11W}$
gives (22).

\pg{M11}{A mean-square estimate for long prefixes}
Take $s=\lfloor.10d\rfloor,\ d'=\lfloor rd\rfloor$. For $d<j\le d'$
put $i=j-s$, which may exceed $d$. For a set $H$ write
$\rho_H=(|H|)_i/(n)_i$. We first prove an absolute error bound valid
even for very small sets.

Suppose the images of at most $2s$ labels under $u$ have been prescribed.
On the $N$ remaining inputs and outputs the conditional law still has
relative error $O(n^{-2d})$ for at least $d-2s$ images. For every
subset $H'$ of the remaining target and uniform $i$-tuple $P$ of
remaining inputs,
\[
 \left\|\Pr_u(uP\subset H')-\frac{(|H'|)_i}{(N)_i}\right\|_{2,P}
                       \le n^{-.18d}.                             \tag{23}
\]
Take an independent copy $u'$ and let
$Y=|u^{-1}H'\cap(u')^{-1}H'|/N$, $\mu=(|H'|/N)^2$.
The square of the left side is the expectation of
$P_i(Y)=(NY)_i/(N)_i$ minus its expectation for independent uniform
bijections. This follows by expanding the square, since the average
over $P$ for a single bijection is exactly the stated density.

Set $k=2\lfloor.39d\rfloor$. Expanding each monomial moment through
order $k$ requires at most $k$ input labels, so the discrepancy of
each such moment is $O(n^{-2d})$. In the uniform model the intersection
size is hypergeometric. Expose the second set successively. Coupling
two choices by a transposition shows that the conditional expectations
at each step have range at most one. Bounded differences and integration
of the tail give
$\mathbb E_*|Y-\mu|^k\le(Ck/N)^{k/2}$.
Since $k$ is even, transfer costs at most $O(2^k n^{-2d})$.

Expand $P_i$ around $\mu$. Its coefficients have absolute sum at most
$2\cdot 2^i$, since $N^i/(N)_i=1+o(1)$ and
$|\mu-j/N|\le 1$ for $0\le j<i$. Expand the lower degrees back into
monomials. Since $|Y-\mu|\le1$, the absolute $k$th moment controls all
higher degrees. The two expectations differ by at most
\[
       O(4^i)\left((Ck/N)^{k/2}+n^{-2d}\right).
\]
Here $i\le rd=O(L^{1/5}d)$ and $d\le n^{.0135}$, so $4^i=n^{o(d)}$.
Taking the square root gives (23).

\panel[light]{The moment order satisfies $k\le d-2s$, with
$.78(1-.0135)/4=.1923675>.18$. Only the low moments are transferred.
The prefix itself may be longer than $d$.}

\pg{M11a}{Inserting the weight before conditioning}
Fix $P$ and a harmonic unit vector $\varphi$ as in M2. Set
\[
 f(Y)=\mathbb E[U_{Au}\varphi\mid AuP=Y],\qquad
 L_v=\frac{\mathbf1_{uP\subset wE_v}}{\rho_{E_v}} .
\]
Set $f=0$ on null outputs. We have $\|f(Y)\|\le1$ and
\[
 M_P(\varphi)=\mathbb E\langle f(AuP),U_{Au}\varphi\rangle .
\]
Inserting $L_v$ on the right costs at most
$e_P=\mathbb E_u|1-\mathbb E_{w,v}L_v|$ since the inner average fixes
$u,P$ and the original integrand is independent of $w,v$.
For uniform $P$, the tuple $uP$ is uniform for each fixed $u$.
Apply (23) to $w^{-1}$ to obtain
\[
 \begin{aligned}
 \mathbb E_P e_P&\le n^{-.17d},\\
 \mathbb E_P\left|1-\mathbb E_{u,w}
       \frac{\mathbf1_{uP\subset wE}}{\rho_E}\right|&\le n^{-.17d}.
 \end{aligned}
\]
Indeed $\rho_H^{-1}\le2n^{(125r+1)ai}$ for $H=E,E_v$, since
$i^2/|H|=o(1)$ and $(125r+1)ar<.0024$.

When $L_v>0$, we have $AuP=zw^{-1}uP$. We can therefore take the first
vector in the inner product outside the conditional mean and apply
Cauchy--Schwarz in $u,w,z$. The inner vector vanishes unless
$uP\subset wE$. Thus
\[
 M_P(\varphi)\le e_P+
 \left(\mathbb E_{u,w}\frac{\mathbf1_{uP\subset wE}}{\rho_E}\right)^{1/2}
 \left(\mathbb E_{u,w,z}\rho_E
 \|\mathbb E_{A,v\mid w,z} L_v U_{Au}\varphi\|^2\right)^{1/2}.       \tag{24}
\]
Expand the second square using independent resampling conditional on $w,z$.
Set
\[
 \begin{aligned}
 H&=w(E_v\cap E_{v'}),&
 \pi&=(A')^{-1}A=w(v')^{-1}v w^{-1},&
 B&=\frac{\rho_E}{\rho_{E_v}\rho_{E_{v'}}}.
 \end{aligned}
\]
The operator from each pair, compressed to the prefix complement, is
\[
             B\,\mathbb E_u[\mathbf1_{uP\subset H}U_{u^{-1}\pi u}]. \tag{25}
\]
The resampling is independent of $u$, as required for (23).

\pg{M11b}{Transfer of the entire matrix for good pairs}
For any pair $B\rho_H\le2n^{ai}$, since $|H|$ is at most the smaller
of the two sizes $|E_v|,|E_{v'}|$ and $|E_v|\ge n^{-a}|E|$.
For bad pairs average directly over $P$, using
$\Pr_P(uP\subset H)=\rho_H$ for each $u$. By (22) the average norm of
the bad-pair contribution is at most
\[
        24 n^{ai-1.9arT}\le n^{-.8ard},
\]
where $T\ge(1-o(1))d$. For good pairs, failure of (21) and the falling
factorial estimates imply
\[
           B\rho_H\le2n^{\epsilon i},\qquad
           |\fix(\pi)|\le n^{1-a/2}.
\]
The bound $(|H|)_i\le |H|^i$ suffices even for small $H$. Under uniform
$u$, conditional on $uP\subset H$, the quotient $\pi$ fixes $uP$ and
its action on the complement is conjugated by a uniform bijection.
The contribution is zero if the event is impossible. Otherwise, by H1,
the unweighted conditional norm on harmonic vectors is at most
\[
       \left(\frac{n^{1-a/2}}{n-i}+
        \frac{s}{n-i-s}+2\left(\frac{s}{n-i-s}\right)^{1/3}\right)^s
               \le 2n^{-as/2}.
\]
This holds even when $aL$ stays bounded, since $s$ times the relative
error of the parenthesis compared with $n^{-a/2}$ tends to zero.
Including the weight gives a total good-pair norm in the uniform model
of at most $4n^{\epsilon i-as/2}\le n^{-.04ad}$, by
$\epsilon i\le.008ad$ and $ad\to\infty$.

\lead{Transfer on suffixes}
Fix $w,z,A,v,A',v'$. Given suffixes $X,Y$, prescribe the images of
their union under $u$, using at most $2s$ labels. Retain assignments
with $\pi uX=uY$, and denote their total probability under uniform
relabelling by $p_{XY}$. Apply (23) to $P$, deleting the used images
from $H$. By the triangle inequality and the relative error for the
specified images, the root-mean-square error over $P$ of the unweighted
matrix entry is at most
\[
                      (n^{-.18d}+O(n^{-2d}))p_{XY}.
\]
Extend both matrices by zero when $P$ meets $X$ or $Y$. The unconditional
root-mean-square bound can only decrease. As $\sum_Yp_{XY}\le1$, taking
the square root of the sum of squares over the suffix pairs costs at most
$n^{s/2}$. Also $B\le4n^{2(125r+1)ai}\le n^{.0049d}$.
After averaging over good pairs, the root-mean-square Frobenius norm
over $P$ of the transfer error is at most $n^{-.12d}$. This controls
the operator error without assuming pointwise accuracy for long prefixes.

\pg{M11c}{An exceptional set uniform in the vector}
By Markov's inequality, outside a fraction at most $n^{-.03ad}$ of
prefixes, the error $e_P$ in (24) is at most $n^{-.05d}$, its first
square root at most $2$, the bad-pair norm at most $n^{-.1ad}$, and the
good-pair transfer error at most $n^{-.05d}$. For every remaining $P$ and
every harmonic unit vector,
\[
                 M_P(\varphi)\le n^{-.015ad}.                     \tag{26}
\]

For clarity, $\sum_Yp_{XY}^2\le\sum_Yp_{XY}\le1$, explaining the
$n^{s/2}$ factor above. Even as $a\to0$,
\[
        -.18+.0049+.05=-.1251<-.12 .
\]
The mean insertion error and the mean absolute deviation from one of
the quantity under the first square root are each at most $n^{-.17d}$.
The mean bad-pair norm is at most $n^{-.8ard}$ and the root-mean-square
transfer error at most $n^{-.12d}$. Applying Markov's inequality to these
scalar quantities or norms bounds the sum of the exceptional fractions by
\[
 n^{-.12d}+n^{-.17d}/3+n^{-(.8r-.1)ad}+n^{-.14d}
                        \le n^{-.03ad}.
\]
On the remaining prefixes, (24) gives
\[
 M_P(\varphi)\le n^{-.05d}+
      2\big(n^{-.1ad}+n^{-.04ad}+n^{-.05d}\big)^{1/2}
                  \le n^{-.015ad}.
\]
Here $ad\ge .38d_0/L\to\infty$. For each level the exceptional prefixes
are chosen before the vector, so the estimate is simultaneous in all
harmonic directions.

\pg{M12}{From one row to the whole operator}
Recall $U_a v(y)=v(a^{-1}y)$. A vector is harmonic when its sum over
each coordinate, with all others fixed and only legal labels admitted,
is zero. Use real vectors and counting norm. For a permutation law $\nu$
let $X_j$ denote the norm of its average operator on the mean-zero
space of $\Omega_j$, and set $X_0=0$.

Take $j=i+s$. For an ordered $i$-tuple $P$ let $\varphi$ be a harmonic
unit vector on the $s$-tuples in its complement, extended by zero elsewhere.
For $y\sim\nu$ set
\[
 M_P(\varphi)=\mathbb E\|\mathbb E[U_y\varphi\mid yP]\|^2.
\]
Suppose that apart from a fraction at most $\zeta$ of the prefixes,
every $P$ satisfies $M_P(\varphi)\le\theta$ for all such $\varphi$. Then
\[
             X_j^2\le\max\{X_{j-1}^2,\ X_i^2+\theta+\zeta\}.       \tag{3}
\]
Indeed the subspace ignoring any one coordinate is invariant under the
average operator and its adjoint. The norm on its mean-zero part is at most
$X_{j-1}$ by identification with the corresponding $(j-1)$-tuple space
up to a constant normalization. The same bound holds on the sum of these
subspaces. To see this, the spectral projection of the adjoint times the
operator above $X_{j-1}^2$ annihilates each such subspace in the mean-zero
space and hence annihilates their sum. The orthogonal complement there is
precisely the harmonic space.

Split a harmonic vector into its good and bad input rows $v_G,v_B$.
Every retained row is harmonic in its suffix. Write
$p_{PQ}=\Pr(yP=Q)$ and $C_{PQ}=\mathbb E[U_y\mid yP=Q]$ on suffixes,
using zero for null events. Applying Jensen to each output row and
using double stochasticity gives
\[
 \sum_Q\|\sum_Pp_{PQ}C_{PQ}v_G(P)\|^2
   \le\sum_{P,Q}p_{PQ}\|C_{PQ}v_G(P)\|^2\le\theta\|v_G\|^2 .
\]
The row-norm vector $b(P)=\|v_B(P)\|$ has squared projection on constants
at most $\zeta\|v_B\|^2$ by its support. The triangle inequality row by
row bounds the squared output norm by
$\|p^*b\|^2\le (X_i^2+\zeta)\|v_B\|^2$.
Finally apply Cauchy--Schwarz to
$\sqrt\theta\|v_G\|+\sqrt{X_i^2+\zeta}\|v_B\|$ to obtain (3).

\pg{M12a}{Amplification using a single distribution}
The record may differ with the level $d<j\le d'$, but $A$ is uniform
on the same $\mathcal B_V$ throughout and $u$ always has law $\sigma$,
independently of $A$. Thus we apply (3) to the same law of $Au$ at
every level. For $i\le d$, $X_i\le n^{-\chi d}$ by the row and column
sums of the entrywise errors and contraction under multiplication by $A$.
Iterating (3), the strict margins in the low and middle ranges yield
$X_{d'}^2\le n^{-\eta d}$, since $d'=n^{o(d)}$. In the high range, (26)
gives
\[
 X_{d'}^2\le n^{-4d}+2d'n^{-.015ad}\le n^{-.01ad}.
\]
Indeed $\log_n d'=o(ad)$ uniformly, by $a\ge.38/L$, $d\ge d_0$ and
$d'\le O(L^{1/5})d$.

\lead{Low range}
Let $M$ be the average matrix of $Au$ on $d'$-tuples, and let $\Pi$ be
the uniform matrix. Each prescribed image has probability at most
$2/(n)_d$, by imposing only the first $d$ images. Each column has sum
of squares at most this value. Factoring off the endpoints gives
\[
 \begin{aligned}
 (M^*M)^p-\Pi&=(M-\Pi)^*(MM^*-\Pi)^{p-1}(M-\Pi),\\
 (n)_{d'}\max_{x,y}|((M^*M)^p-\Pi)_{xy}|
              &\le2n^{d'-d-\eta d(p-1)} .
 \end{aligned}
\]
Taking the convolution count $p_*$ of T2a gives relative error
$n^{-.145d'}$ or less. For either $p=\lfloor p_*/2\rfloor$ or
$p=\lceil p_*/2\rceil$ the last bound is at most $2n^{-.0001d}=o(1)$
uniformly over all pairs of $d'$-tuples.

\lead{Middle and high ranges}
If $X_{d'}^2\le n^{-\eta d}$, take $p=\lceil3d'/(\eta d)\rceil$.
The absolute error is then at most $n^{-3d'}$, which suffices for the
stronger relative precision. Take $\eta$ from M10 in the middle ranges
and $\eta=.01a$ in the high range. The product $M^*M$ corresponds to
an inversion-invariant law.

\pg{M12b}{The second moment from the preceding round}
Write $Y=Au$ and let $Q$ be the law of $Y_1^{-1}Y_2$ for two independent
copies. Return to the representation $\pi$ defining displacement. Put
$e=\mathbf v/(c_0W)$, $P=\EE\pi(A)$, $K=\EE\pi(u)$, $H=PK$, $D=H^*H$.
Here $P,K$ are self-adjoint and $0\preceq D\preceq I$. We claim
\[
 \langle(I-D)e,e\rangle\le C^2,\qquad
 C=\begin{cases}
 \sqrt{.703^2+2.02v_*^2} &\text{in T2a},\\
 V/W+.703 &\text{in T3 or a middle range}.
 \end{cases}
\]
The expression on the left is the variance of $\pi(Y)e$. It is bounded
by the mean squared distance from $e$. Subadditivity and (M) give the
second case by the triangle inequality in $L^2$. We now consider only
T2a. Before the first low-range increase in $d$, $\ell(u)/W\le10^{-9}$,
so the same argument gives the first bound as well.

\lead{Retained quantity}
After a low-range increase of the tuple length, $K=D_0^{p_0}$, where $D_0$ is
the matrix from the last such increase and $p_0\ge100$.
Section M12b$'$ maintains the invariant
\[
               2p_0\langle (I-D_0)e,e\rangle\le .703^2 .
\]
Increasing $W$ alone preserves it. For $0\le s\le1,\ p\ge100$, set
$t=s^p$. Expand $t^{1/p}$ at one to second order. Its positive third
derivative gives a nonpositive remainder to the left of one, so
\[
 \begin{aligned}
 1-t^2+(2-1/p)(1-t)^2
 &=2(1-t)+(1-1/p)(1-t)^2\\
 &\le 2p(1-s).
 \end{aligned}
\]
Continuity handles zero. With $z=\|(I-K)e\|$, spectral decomposition
gives $\langle(I-K^2)e,e\rangle\le.703^2-1.99z^2$.

For $B=I-P^2$ we have $0\preceq B\preceq I$. The variance bound with
$V=v_*W$ gives $\|B^{1/2}e\|\le v_*$. Using
$I-D=I-K^2+KBK$ and $\|B^{1/2}Ke\|\le v_*+z$, we obtain
\[
 \langle(I-D)e,e\rangle\le.703^2-1.99z^2+(v_*+z)^2
 \le.703^2+2.02v_*^2 ,
\]
where the last coefficient can be taken to be $1+1/.99<2.02$.

\pg{M12b'}{Mass conditional on the final tuple image}
The matrix of $Q$ in the chosen representation is $D$. In the low
range take $p=p_*$ as in T2a, using the primed parameters in T3.
In a middle range take $p=\lceil3d'/(\eta d)\rceil$ as in M12a.
There too $(\lfloor p/2\rfloor-1)\eta>\delta+.0001$, so the
entrywise relative errors of both halves are $o(1)$ by the endpoint
estimate of M12a. In either range retain the full convolution law
$Q^{*p}$. Its tuple matrix is $(M^*M)^p$. Take
\[
                W'\ge1.424\sqrt{2p}\,CW .
\]
For $e'=\mathbf v/(c_0W')$ this gives
$2p\langle(I-D)e',e'\rangle\le 1/1.424^2<.703^2$,
the invariant needed for the next round. With $q_j\sim Q^{*j}$,
\[
 \EE\ell(q_j)^2=2W^2\langle (I-D^j)e,e\rangle\le2jC^2W^2 ,
\]
since $I-D^j\preceq j(I-D)$. Taking $j=p$ proves the first part of (M).

\lead{Conditioning on the endpoint}
Draw independently $q_1',q_2'$ from the powers of $Q$ with exponents
$j_1=\lfloor p/2\rfloor$ and $j_2=p-j_1$, respectively.
Given $q_2'q_1'X=Z$, each half has marginal density $1+o(1)$ with
respect to its original law. Indeed, for fixed first half the second
must send $q_1'X$ to $Z$. By M12a both this probability and the
unconditional endpoint probability are $(1+o(1))/(n)_{d'}$.
Fixing the second half instead uses target $(q_2')^{-1}Z$. These errors
are uniform, even though the conditional halves can be dependent.

By $\ell(q_2'q_1')^2\le2\sum_{i=1}^2\ell(q_i')^2$ the conditional mean
squared displacement is at most
\[
                   (1+o(1))\,4pC^2W^2 .
\]
Dividing by $(W')^2$ gives $(1+o(1))\,2/1.424^2<.99$.
Markov's inequality now gives the second part of (M) for every pair
of $d'$-tuples.

\panel[light]{The entrywise bounds for each half allow us to use its
unconditional second moment. The resulting conditional probability is at
least $.01$. Retain the full law in both the low and middle ranges,
using M1b to increase precision on entry into a middle range. M1a
requires at most one truncation, on first entering the high range.}

\pg{M12c}{Multiplying volume and tuple increments}
Let $T=T(v_*W),T'=T(v_*W')$. Except for transitions between ranges,
each update satisfies
\[
       W'/W\le (T'/T)^{40}(d'/d)^{80}.                \tag{27}
\]
For low-range updates increasing volume alone see T2 and T3.
On increasing the tuple length in T2a take
\[
 W'/W=\max\{1.424\sqrt{2p}\,C,R_K/v_*,1.52/v_*\}.
\]
Thus $T'/T\ge1+l$. In T3 take $W'/W=1.424\sqrt{2p}\,C$.
Then $v_*W'\ge V_h$ and $T'/T\ge b_0+h\theta$. The row comparisons
in T2a and T3, with $d'/d\ge1+\delta-10^{-5}$, give (27).

In the middle ranges a volume increase satisfies (27) since
$7<1.05^{40}$. To increase the tuple length take
$W'=1.424\sqrt{2p}\cdot1.703W$. Sections M12a--M12b$'$ give both the
stronger precision and (M). All three rows of M10 satisfy
\[
 1.424\sqrt{2\lceil3(1+\delta)/\eta\rceil}\cdot1.703
              <(1+\delta-.00001)^{80}.
\]

For a high-range volume increase use $130/a^{1.06}<(a^{-.06})^{40}$.
For an increase in tuple length take $W'=2p(V+W)$, so the entire law
is supported on $\mathcal B_{W'}$. Since $p\le\lceil300r/a\rceil$,
\[
 W'/W\le 2(130/a^{1.06}+1)\lceil300r/a\rceil
 \le 80000\,r/a^{2.06}<(.999r)^{80}.
\]
The last inequality holds at $a=.000005$. As functions of
$\log(.000005/a)$ the logarithms of its two sides have slopes $2.26$
and $16$, respectively. Also $d'/d\ge.999r$ for large $n$.

Each update increases at least one of $T,d$ by a fixed factor and
does not decrease the other. During transitions $v_*$ is nondecreasing
as well. Initially $T\ge1$ by the $n$ distinct powers in
$\mathcal B_{.26W}$, or by tuple coverage if the preparation is omitted.
Since $T,d$ are nondecreasing across transitions, multiplying (27) over
all updates strictly before the final one costs at most $n^{40x}n^{80x}$.
The last update costs at most $L^{O(1)}$, since the low-range tables
are finite and $1/a\le L/.38$ in the high range. If the tuple target
is reached first, coverage gives
$T(W)\ge\log_n(n)_{\lfloor n^x\rfloor}\ge(1-o(1))n^x$.
If the small-support test succeeds, its additional factor $10^{12}$
in radius is constant.

The preparation of powers costs $10^9n$ when needed. The single
truncation on entry into the high range costs at most $n^{x+o(1)}$.
The other transitions and tests cost only constant factors. The two
radii in M1 are therefore $U n^{1+121x+o(1)}$ and $U n^{121x+o(1)}$,
respectively.
\hfill$\square$

\clearpage
\section{From displacement volume to a trace estimate}
\pg{R1}{Average contraction from a law supported in a displacement ball}
Return to $x=.0083$. Suppose that $T(W)\ge(1-o(1))n^x$ and that
$\mathcal B_W$ supports the $d_0$-point law retained in A1. If
$\mathcal B_{2W}$ contains a nonidentity element moving at most $.48n$
points, apply B2 with the four-point marginal of this law. Otherwise
any two distinct elements of $\mathcal B_W$ agree on fewer than $.52n$
points, since their quotient lies in $\mathcal B_{2W}$. Put
\[
 k=\lceil500L\rceil,\qquad m=\lfloor n^x/2\rfloor,\qquad
 d=\lfloor n^x/4\rfloor .
\]
For all sufficiently large $n$ we have $k\le d_0$ and $k<d<m\le n/2$.
Write $\sigma$ for the retained symmetric law on the group. Complete any
input $k$-tuple to a $d_0$-tuple and sum over the completions of a given
output $k$-tuple. This gives relative error at most $n^{-2d_0}\le n^{-2k}$
on $k$ points. Let $\mu$ be uniform on $\mathcal B_W$ and put
$\nu=\mu*\sigma$.

\lead{Averaging over larger prefixes}
Here $m$ exceeds the range of powers of $L$ used in B4. We apply
Lemma~3, equation~(15), of \cite{BHK} directly, with $s=1$ and $D=k$
in the notation of that lemma. The required inequalities are
$i\le m\le n/2$ and $1\le s\le D/2$. The operator error of $\sigma$
on $k$ points is at most $n^{-2k}$, since after subtracting the
uniform projection the absolute row sums and column sums are at most
$n^{-2k}$.

Use $U_g e_z=e_{gz}$ and the matrices $M_{\mu,m}$ of B4. For a fixed
$m$-tuple $Q$, draw its image under $\mu$ and then draw two independent
samples of $\mu$ conditional on this same image. If $N_Q$ is the
number of nonempty image fibres, the probability that the two samples
coincide, averaged over the image, is
\[
 \sum_{\substack{F\text{ a nonempty}\\\text{image fibre}}}
       \frac{|F|}{|\mathcal B_W|}\frac1{|F|}
 =\frac{N_Q}{|\mathcal B_W|}
 \le\frac{(n)_m}{|\mathcal B_W|}\le \frac1n .
\]
The last inequality follows from $T(W)\ge m+1$. The trace of
$M_{\mu,m}(Q)$ counts agreements in expectation, so it is at most
$.52n+1$. Since $0\preceq M_{\mu,m}(Q)\preceq I$, the root mean square
of its Hilbert--Schmidt norm is at most $\sqrt n$.

For $k\le i<d$ and $P\in\Omega_i$ write $M_{\nu,i}(P)\preceq
Z_i(P)+E_i(P)$ as in B4. The uniform relabelling term $Z_i(P)$ acts
on the mean-zero space of the complement of $P$ by a scalar at most
$(.52n+1)/(n-i-1)$. The matrix fields depend only on the underlying
prefix set, so we may average over uniform ordered prefixes. The error
bound in the cited lemma gives
\[
 \left(\EE_P\norm{E_i(P)}_{\rm HS}^2\right)^{1/2}
 \le\sqrt n\left(n^{-2k}+
       (1-(k-1)/m)^{(m-i)/2}\right)\le n^{-100}.
\]
Indeed, $m-i\ge m/2$, so the second term in parentheses is at most
$\exp(-(k-1)/4)$. Call a prefix good if $\norm{E_i(P)}_{\rm HS}\le .05$.
By Markov's inequality all but an $O(n^{-100})$ fraction are good. At
each good prefix, simultaneously for every mean-zero unit vector $u$
supported on its complement,
\[
       \EE_{g\sim\nu}\norm{\EE[U_gu\mid gP]}^2\le .6 .
\]

\pg{R2}{From average contraction to a collision bound}
Put $r=\lceil100L\rceil$ and $\rho=\nu^{*r}$. For a fixed starting
prefix $P_0=P$ follow $P_j=g_jP_{j-1}$ for independent $g_j\sim\nu$.
Conditional on this trajectory, the increments remain independent,
since the constraints specify one event for each increment separately.
The conditional mean matrix for step $j$ maps the mean-zero space
of the complement of $P_{j-1}$ to that of the complement of $P_j$,
with norm at most one.

For a unit vector as in R1, apply these conditional mean matrices in
order. At each step multiply by the indicator that its input prefix is
good, then average the squared norm over the next image. By R1 the
contribution of trajectories with good inputs at every step is at most
$.6^r$. All other trajectories contribute at most their probability,
say $p(P)$. Conditioning only on the final image can only decrease the
expected squared norm, by Jensen's inequality. We have proved
\[
 \EE_{g\sim\rho}\norm{\EE[U_gu\mid gP]}^2\le .6^r+p(P),
 \qquad \EE_P p(P)=O(rn^{-100}).
\]
The second estimate follows by a union bound, since a uniform initial
prefix stays uniform at every step. As $.6^r\le n^{-50}$, at each
level the right side of the first inequality is at most $n^{-10}$
except on a fraction at most $n^{-10}$ of the starting prefixes.
The exceptional set is independent of $u$.

\lead{One law for all levels}
For a law $\lambda$ write
\[
 P_i(\lambda)_{Y,X}=\Pr_{g\sim\lambda}(gX=Y),\qquad
 C_i(\lambda)=\sum_{X,Y\in\Omega_i}P_i(\lambda)_{Y,X}^2 .
\]
Let $X_i$ denote the norm of $P_i(\rho)$ on the mean-zero space.
On $\Omega_{i+1}$, the functions ignoring the last coordinate and
their orthogonal complement are both invariant under every permutation.
The former space gives the action on $\Omega_i$. In the latter, regard
each input row $f(P)$ as a mean-zero vector on the complement of $P$.
Split $f=f_G+f_B$ according to the nonexceptional and exceptional
starting prefixes for $\rho$.

Set $p_{YP}=P_i(\rho)_{Y,P}$ and
$D_{YP}=\EE_{g\sim\rho}[U_g\mid gP=Y]$ when $p_{YP}>0$, taking
$D_{YP}=0$ otherwise. Since $\sum_Pp_{YP}=1$, Jensen's inequality gives
\[
 \sum_Y\Big\|\sum_P p_{YP}D_{YP}f_G(P)\Big\|^2
 \le\sum_{P,Y}p_{YP}\norm{D_{YP}f_G(P)}^2\le n^{-10}\norm{f_G}^2 .
\]
For $b(P)=\norm{f_B(P)}$ the output row norms are bounded pointwise
by $P_i(\rho)b$. The constant projection of $b$ has squared norm at
most $n^{-10}\norm{b}^2$ by the size of its support. Hence the squared
norm of the output from $f_B$ is at most $(X_i^2+n^{-10})\norm{f_B}^2$.
Apply Cauchy--Schwarz to the sum of the two output norms. Since
$P_k(\sigma)$ has norm at most $n^{-2k}$ off the constants, we get
\[
 X_{i+1}^2\le X_i^2+2n^{-10},\qquad X_k\le n^{-2k},\qquad
 X_d^2\le n^{-4k}+2(d-k)n^{-10}\le n^{-9}.
\]

Let $\check\rho$ denote the inverse law and put
$\tau=(\check\rho*\rho)^{*d}$. In every unitary representation its
average is positive semidefinite, being the $d$th power of a matrix
of the form $A^*A$. In particular, $P_d(\tau)$ has norm at most
$(X_d^2)^d$ off the constants. Its squared Hilbert--Schmidt norm is
\[
 C_d(\tau)=\sum_{X,Y\in\Omega_d}P_d(\tau)_{Y,X}^2
       \le 1+(n)_d n^{-18d}\le 2 ,
\]
where the constant direction contributes one. The law
$\check\rho*\rho$ is supported in $\mathcal B_{4rW}$. Applying the
second moment inequality proved in E1 to its $d$th convolution power
gives
\[
       \EE_{g\sim\tau}\ell(g)^2\le R^2,\qquad
       R=4rW\sqrt d=W n^{x/2+o(1)} .
\]

\pg{I1}{Comparing consecutive powers by coordinate blocks}
In I1--I4 we adapt Eberhard's trace argument to the collision bound
of R2. We follow the proofs in \file{WideTrace.lean},
\file{FastTrace.lean} and \file{Factor.lean} of \cite{Ed}.

View laws on $A_n$ as laws on $S_n$ by giving odd permutations mass
zero. In I1--I4 the laws have positive semidefinite averages in all
unitary representations. This property carries over to $S_n$ by
restriction of representations. Thus
\[
    T_u(\nu)=\tr P_u(\nu),\qquad
    C_u(\nu)=\tr\big(P_u(\nu)^*P_u(\nu)\big)=T_u(\nu^{*2}).
\]
The traces $T_u$ are nondecreasing in $u$, since the functions
ignoring the last coordinate give the preceding level and the
orthogonal complement has nonnegative trace.

Fix $d\le t<n/3$ and put $y=(\log t)/L$, so $.008\le y\le1$ for all
sufficiently large $n$. Suppose $T_t(\nu^{*255})\le2$. Set
\[
 j=\lfloor .0019529\,yt\rfloor,\qquad l=t+j,\qquad
 h=\lfloor l/256\rfloor,\qquad v=t+\lfloor .001952\,yt\rfloor .
\]
Our aim is $T_v(\nu^{*256})\le2$. We first prove the weaker estimate
$T_l(\nu^{*256})\le\exp(o(t))$ at the slightly larger level $l$.

\lead{Decomposing the eigenspaces}
Let $A=P_l(\nu)$. Divide $256h$ of the $l$ coordinates into $256$
blocks of size $h$. Permuting the coordinates within blocks commutes
with relabelling the points by any group element. Each eigenspace of
$A$ therefore decomposes over $\mathbb C$ into irreducible tensor
products for $S_h^{256}$. Count each copy separately. For one such
copy write $\lambda\ge0$ for its eigenvalue, $d_i$ for the factor
dimensions and $D=\prod_i d_i$ for its dimension.

For the coordinate action $R_\pi$ of $\pi\in S_h$ in one block, write
\[
 \tr(A^{255}R_\pi)=\sum_{\alpha\vdash h}M_\alpha\chi_\alpha(\pi).
\]
The coefficients are the same in every block, since the block actions
are conjugate by coordinate permutations commuting with $A$. Each
coefficient is nonnegative, being a sum of powers of nonnegative
eigenvalues with multiplicities. Assign each tensor product copy to a
block $i$ of smallest factor dimension, breaking ties by the block
index. If its type in that block is $\alpha$, its contribution to
$M_\alpha$ is
\[
 w=\lambda^{255}D/d_i\ge(\lambda d_i)^{255},
\]
since the other $255$ factors all have dimension at least $d_i$.
Its contribution to the new trace is therefore
$\lambda^{256}D=w\lambda d_i\le wM_\alpha^{1/255}$.

\pg{I2}{Bounding the trace by counting cycles}
For a fixed block and type, the sum of $w$ over the copies assigned
to that block and type is at most $M_\alpha$. Summing and using
character orthogonality together with $a^{256/255}\le1+a^2$ for
$a\ge0$ gives
\[
 \begin{aligned}
 T_l(\nu^{*256})
   &\le256\sum_{\alpha\vdash h}M_\alpha^{256/255}\\
   &\le256\left(p(h)+\EE_{\pi\in S_h}|\tr(A^{255}R_\pi)|^2\right).
 \end{aligned}
\]
Here $\pi$ is uniform and $p(h)$ counts partitions of $h$. Recording
the multiplicities of the parts of size at most $\sqrt h$ and listing
the larger parts gives $p(h)\le\exp(O(\sqrt h\log h))$.

\lead{Deleting whole cycles}
Suppose $\pi$ has $c$ cycles, including singletons. We have $j\le h$
for large $n$. The longest $\lceil cj/h\rceil$ cycles cover at least
$j$ coordinates, since their average length is at least $h/c$.
Delete them, leaving $u\le t$ coordinates with induced permutation
$\pi'$. For a fixed $g$ the trace of the joint action of $g$ and
$R_\pi$ counts the tuples fixed by that action. On a deleted cycle
one entry determines all the others. Thus each fixed tuple on the
remaining coordinates has at most $n^{\lceil cj/h\rceil}$ extensions,
even if we ignore collisions involving the deleted coordinates.
Averaging over $g\sim\nu^{*255}$ gives
\[
 0\le\tr(A^{255}R_\pi)
 \le n^{\lceil cj/h\rceil}
       \big|\tr(P_u(\nu^{*255})R_{\pi'})\big|
 \le 2n^{1+cj/h}.
\]
For the last inequality use $|\tr(BU)|\le\tr B$ for positive
semidefinite $B$ and unitary $U$, and $T_u(\nu^{*255})\le T_t(\nu^{*255})$.

Put $z=n^{2j/h}$. Since $h\ge t/256-1$ and
$512\cdot .0019529=.9998848$, for all sufficiently large $n$ we have
\[
 \frac{2jL}{h}\le\frac{.9998848}{1-256/t}\log t
 \le .99995\log t,\qquad z\le t^{.99995}.
\]
In the successive insertion construction of a uniform permutation,
the $i$th point starts a new cycle with probability $1/i$, independently
of the preceding choices. Hence
\[
 \EE_\pi z^c=\prod_{i=1}^h\big(1+(z-1)/i\big)
 \le\exp\big(z(1+\log h)\big).
\]
The second moment of the twisted trace is at most
$4n^2\exp(t^{.99995}(1+\log h))=\exp(o(t))$. Together with the bound
on $p(h)$ this proves $T_l(\nu^{*256})\le\exp(o(t))$. All errors are
uniform in the indicated range, since $t\ge n^{.008}$.

\pg{I3}{Returning to a trace bound of two by Young's branching rule}
For $u\le n/2$ we have
$\mathbb C[\Omega_u]\simeq\operatorname{Ind}_{S_{n-u}}^{S_n}\mathbf1$.
By Young's branching rule \cite{Sagan}, the irreducibles that occur
have shapes $(n-s,\lambda)$ with $\lambda\vdash s$, $0\le s\le u$,
and their multiplicities are
\[
                \binom us f^\lambda ,
\]
where $f^\lambda$ counts standard Young tableaux of shape $\lambda$.
Indeed, a shape must contain a first row of length at least $n-u$.
After removing the initial $n-u$ boxes of this row, the $u-s$ boxes
at its end share no columns with $\lambda$, since $\lambda_1\le s\le n-u$
when $s>0$. Choose the $s$ entries for $\lambda$ and fill its tableau.
The order of the other entries in the top row is forced.

All levels needed here are at most $n/2$. Let
$\pi_{n-s,\lambda}(\nu)$ denote the average in the corresponding
irreducible representation. For a positive integer $p$ write
\[
 \begin{aligned}
 b_s(p)&=\sum_{\lambda\vdash s}f^\lambda
                  \tr\big(\pi_{n-s,\lambda}(\nu)^p\big),\\
 T_u(\nu^{*p})&=1+\sum_{s=1}^u\binom us b_s(p).
 \end{aligned}
\]
Put $a=256/255$. Listing the nonnegative eigenvalues with the
indicated integer multiplicities and using
$\sum_i z_i^a\le(\sum_i z_i)^a$ for $z_i\ge0$, we obtain
$b_s(256)\le b_s(255)^a$.

\lead{Low degrees}
For $1\le s\le t/4$, compare the factors in $\binom vs/\binom ts$
and use $\binom ts\ge(t/s)^s$ to get
\[
 \frac{\binom vs}{{\binom ts}^a}
 \le\left[\left(1+.001952\cdot4/3\right)4^{-1/255}\right]^s<.998 .
\]
Since $\sum_{s=1}^t\binom ts b_s(255)\le1$, the low degrees contribute
at most $.998\sum_{s\le t/4,\,s\ge1}(\binom ts b_s(255))^a\le .998$
to the new trace.

\lead{High degrees}
The two floors give $l-v\ge9\cdot10^{-7}yt-1\ge7\cdot10^{-9}t$
for sufficiently large $n$. For $t/4<s\le v$ we therefore have
\[
 \binom vs\Big/\binom ls\le(v/l)^s
 \le \exp\big(-s(l-v)/l\big)\le\exp(-10^{-9}t),
\]
using $l\le1.002t$. The total contribution of these degrees is at most
$\exp(-10^{-9}t)T_l(\nu^{*256})=o(1)$ by I2. Including the constant
direction gives $T_v(\nu^{*256})\le1+.998+o(1)\le2$.

\pg{I4}{Extending the collision bound to linearly many points}
\panel{Let $x=.0083$ and $d=\lfloor n^x/4\rfloor$. If $\tau$ has
positive semidefinite averages in all unitary representations and
$C_d(\tau)\le2$, there is a positive integer $q$ such that
\[
       C_{\lfloor n/3\rfloor}(\tau^{*q})\le2,\qquad
       q\le n^{2.012\log(1/x)+o(1)} .
\]}

Start at $t=d$, $m=1$, maintaining $C_t(\tau^{*m})\le2$. While
$t<\lfloor n/3\rfloor$ take $k=\lceil m/255\rceil$ and
$\nu=\tau^{*2k}$. Since the eigenvalues of $P_t(\tau)$ lie in $[0,1]$,
\[
 T_t(\nu^{*255})\le T_t(\tau^{*2m})=C_t(\tau^{*m})\le2 .
\]
By I1--I3 we have $C_v(\tau^{*m'})=T_v(\nu^{*256})\le2$ for
$m'=256k$. The rounding cost satisfies
\[
              m'+65536\le (256/255)(m+65536).
\]
Replace $(t,m)$ by $(v,m')$. At the last step we still have $l<n/2$,
even if $v$ exceeds the target. Let $q$ be the final value of $m$.
Monotonicity of the trace in the tuple length yields the desired
collision bound at $\lfloor n/3\rfloor$.

\lead{Number of steps}
For $.008\le y\le1$, applying $\log(1+z)\ge z-z^2/2$ for $z\ge0$
and allowing for the floor in $v$ gives
\[
 \log(v/t)\ge(.001952-.001952^2/2-o(1))y>.00195005\,y .
\]
Since $\log t=yL$, it follows that
$\log\log v-\log\log t\ge\log(1+.00195005/L)\ge .00195/L$ for
sufficiently large $n$. If there are $N$ steps, the final tuple
length is at most $n$, so
\[
 \begin{aligned}
 N&\le L(\log\log n-\log\log d)/.00195,\\
 \log(q+65536)&\le\log65537+N\log(256/255)\\
 &\le\log65537+\frac{L}{255\cdot .00195}(\log(1/x)+o(1)).
 \end{aligned}
\]
Here $\log d=xL+O(1)$. The asserted bound on $q$ follows from
$1/(255\cdot .00195)<2.012$.\hfill$\square$

\pg{E1}{A large displacement ball from the collision bound}
\lead{Mean squared displacement}
Let $\lambda$ be a law whose averages in all unitary representations
are positive semidefinite. By complexifying the real orthogonal
representation of A1 we have $0\preceq P=\EE_{g\sim\lambda}\pi(g)
\preceq I$. For any positive integer $q$,
\[
  \EE_{g\sim\lambda^{*q}}\ell(g)^2
    =\frac{2}{c_0^2}\langle\mathbf v,(I-P^q)\mathbf v\rangle
    \le q\EE_{g\sim\lambda}\ell(g)^2 .
\]
This follows from $1-t^q\le q(1-t)$ for $0\le t\le1$. The first
application, at the end of R2, uses $\lambda=\check\rho*\rho$ and
power $d$. We now apply the same inequality to $\tau$ and the power
$q$ from I4.

\lead{Counting outputs}
Let $h=\lfloor n/3\rfloor$ and set
\[
                 A=\mathcal B_{2\sqrt q R},\qquad \omega=\tau^{*q}.
\]
We have $\EE_{g\sim\omega}\ell(g)^2\le qR^2$, so Markov's inequality
gives $\omega(A)\ge3/4$. For each $X\in\Omega_h$ the set of outputs
$AX$ has size at most $|A|$ and receives mass at least $\omega(A)$.
By Cauchy--Schwarz,
\[
  \sum_{Y\in\Omega_h}\Pr_{g\sim\omega}(gX=Y)^2
  \ge \frac{\Pr_{g\sim\omega}(g\in A)^2}{|A|}
  \ge \frac9{16|A|}.
\]
Summing over inputs and applying I4 gives
\[
       2\ge C_h(\omega)\ge\frac{9(n)_h}{16|A|},\qquad
       |A|\ge \frac9{32}(n)_h\ge n^{.32n}
\]
for all sufficiently large $n$, since $(n)_h\ge(2n/3)^h$. The trace
argument only used the actions on tuples. We now use the size of $A$
and the subadditivity and inverse symmetry of displacement.

\pg{E2}{An element of small support from sixteen factors}
\panel{If $A\subseteq S_n$ and $|A|\ge n^{.32n}$, then for all
sufficiently large $n$ a product of at most sixteen elements of
$A\cup A^{-1}$ is nonidentity and moves at most $.48n$ points.}

Partition the points into $P,Q,F$ with $|P|=|Q|=\lceil.26n\rceil$,
so $|F|\le.48n$. There are at most $3^n$ images of this ordered
partition. Take a largest class of elements of $A$ giving the same
image, and left multiply it by the inverse of one of its members.
The resulting set $H\subseteq A^{-1}A$ preserves each of the three
blocks setwise and satisfies $|H|\ge|A|/3^n$.

Take a largest class in $H$ having the same restriction to $P$ and
left multiply it by the inverse of one of its members, obtaining $B$.
Repeat with $Q$ in place of $P$ to obtain $C$. Thus
$B,C\subseteq H^{-1}H$ fix $P,Q$ pointwise, respectively, and
\[
           \min(|B|,|C|)\ge |H|/\lceil.26n\rceil!
                      \ge n^{(.06-o(1))n}.
\]
If some $b\in B$ and $c\in C$ fail to commute, their commutator is
nonidentity and fixes $P$ and $Q$ pointwise, since both elements
preserve both blocks. Its support is contained in $F$, and it uses
at most sixteen factors from $A\cup A^{-1}$.

\lead{The commuting case}
Suppose every $c\in C$ commutes with $\langle B\rangle$. Let $U$ be
the union of the $\langle B\rangle$-orbits in $F$ of size greater
than $\log n$. On $F\setminus U$ the elements of $B$ have at most
$(\log n)^n=n^{o(n)}$ possible restrictions. For $c\in C$, its image
of one representative of each large orbit determines its restriction
to $U$, since $c(gx)=g(cx)$ for $g\in\langle B\rangle$. Thus on $U$
the elements of $C$ have at most $n^{n/\log n}=n^{o(n)}$ possible
restrictions.

Take the smaller of $D_B=Q\cup U$ and $D_C=P\cup(F\setminus U)$,
and denote it by $D$. These sets partition the points, so $|D|\le n/2$.
The corresponding family has at most $n^{o(n)}$ restrictions outside
$D$. Record this restriction and the images of
$\min(|D|,\lceil.02n\rceil)$ preselected points of $D$. There are
at most $n^{(.02+o(1))n}$ records. Two distinct members $a_1,a_2$ of
the family have the same record. Their quotient $a_1^{-1}a_2$ moves
at most $\max(0,|D|-\lceil.02n\rceil)\le.48n$ points and uses at most
eight factors.\hfill$\square$

\lead{Application to displacement}
Apply this result to the set in E1. By subadditivity we obtain the
required nonidentity element in $\mathcal B_{32\sqrt q R}$. The
four-point marginal retained in A1 is supported in $\mathcal B_W$,
with $W\le R$. By B2 every three-cycle has displacement at most
$\sqrt q R\,n^{o(1)}$.

\Needspace{12\baselineskip}
\section{Spectral comparison and the final exponent}
\pg{S1}{Decomposition by the transposition spectrum}
Suppose $V_*\ge1$ is independent of the representation and vector, and every finite-dimensional real orthogonal representation $\pi$ of $A_n$ satisfies
\[
 \max_{c\text{ a three-cycle}}\norm{\pi(c)v-v}
         \le V_*\max_{s\in S}\norm{\pi(s)v-v}\qquad\text{for all }v. \tag{S}
\]
We show that $D(A_n,S)=O(nV_*L)$. The argument will use (S) on arbitrary finite direct sums of subrepresentations of the regular representation.

On $S_n$ let $T$ be the average of left translations by the transpositions. The operator $K=T^2$ preserves the subspace of functions supported on even permutations. Its restriction to $A_n$ commutes with both left and right translations. Its support generates $A_n$, so the $1$-eigenspace consists of constants.
The transposition character formula \cite[Section~2, Lemma~7]{DS} gives the scalar of $T$ in shape $\lambda\vdash n$ as
\[
 r_\lambda=\frac{\sum_i\binom{\lambda_i}{2}-\sum_i\binom{\lambda'_i}{2}}{\binom n2}.
\]
Put $h=n-\max(\lambda_1,\lambda'_1)$. Each of the two nonnegative sums in the numerator is at most $n(n-h-1)/2$, so $|r_\lambda|\le1-h/(n-1)$. Transpose the partition if necessary so the longest row has length $n-h$. A standard tableau is determined by the entries in the $h$ cells off that row, giving dimension at most $n^h$. For fixed $h\ge1$ there are at most $2^{h+1}$ such shapes, counting both orientations.

Let $E_j$ be the sum of eigenspaces of $I-K$ in $[j/n,2j/n)$, where $j=1,2,4,\ldots\le n$. Since $1-r_\lambda^2\ge h/(n-1)$ these cover the nonconstant subspace. The two shapes with $h=0$ give only the constants upon restriction. Bounding multiplicities by those on the full regular representation gives
\[
                     \dim E_j\le\sum_{1\le h<2j}2^{h+1}n^{2h}\le n^{8j}.
\]

\pg{S2}{A separate walk for each spectral interval}
On any finite direct sum of copies of a nonzero $E_j$, a unit vector $v$ satisfies
\[
 2j/n\le\EE_{\tau,\tau'}\norm{\pi(\tau\tau')v-v}^2
              \le 4V_*^2\max_{s\in S}\norm{\pi(s)v-v}^2 .
\]
Here $\tau,\tau'$ are independent uniform transpositions. Their product is a product of at most two three-cycles. To see why a single probability law on $S$ works for the entire interval, write a positive semidefinite trace-one matrix on $E_j$ as $H=\sum_i v_iv_i^*$. The vector $(v_i)_i$ has unit length in a direct sum. The last display gives
\[
 \max_{s\in S}\operatorname{tr}\!\big(H(\pi(s)-I)^*(\pi(s)-I)\big)\ge j/(2nV_*^2).
\]
Finite-dimensional minimax for the bilinear payoff in $H$ and the law on $S$ now gives one law achieving this bound for all $H$. Symmetrize and give the identity mass one half. The resulting lazy operator $Q_j$ is positive semidefinite with norm at most $1-\Delta_j$ on $E_j$, where $\Delta_j=j/(8nV_*^2)$.

Set $m_j=\lceil 8jL/\sqrt{\Delta_j}\rceil$ and use the Chebyshev polynomial
\[
 q_j(t)=\frac{\mathcal T_{m_j}(2t/(1-\Delta_j)-1)}
                  {\mathcal T_{m_j}((1+\Delta_j)/(1-\Delta_j))}.
\]
It equals one at $1$ and has modulus at most one on $[0,1]$. Since
$\operatorname{arcosh}((1+x)/(1-x))\ge2\sqrt x$, its modulus on $[0,1-\Delta_j]$ is at most $2e^{-2m_j\sqrt{\Delta_j}}\le n^{-12j}$. Each $Q_j$ preserves all the intervals. In any fixed order form $C=\prod_j q_j(Q_j)$, omitting empty intervals. We have $\norm{C|_{E_j}}\le n^{-12j}$ without requiring the factors to commute. The orthogonal projection onto $E_j$ commutes with right translations. Its diagonal entries all equal $\dim E_j/|A_n|$. Projecting both coordinate vectors and applying Cauchy--Schwarz yields
\[
              \left|C_{xy}-\frac1{|A_n|}\right|
                   \le |A_n|^{-1}\sum_j n^{-4j}<1/|A_n|.
\]
Each entry is nonzero. Since $C$ is a linear combination of translations of word length at most $\sum_jm_j=O(nV_*L)$ by the geometric sum over dyadic $j$, this radius covers the group.

\pg{Z1}{All cases and passage to the symmetric group}
Take $x=.0083$ and $b=2+x+.016+1+121x=4.0286$. If B2 applies during the word-ball construction through G4, the diameter is at most $n^{6+o(1)}$. Otherwise apply A1 to each representation and unit vector separately. The following bounds on the exponent of the displacement of every three-cycle omit $o(1)$ terms.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Case & Upper bound for $\log_n V_*$\\\midrule
Small support in M1--M12c or R1 & $b$\\
Sufficient initial volume, then R1--E2 & $3+x/2+1.006\log(1/x)$\\
Volume increase in M1--M12c, then R1--E2 & $b+x/2+1.006\log(1/x)$\\\bottomrule
\end{tabular}
\end{center}
In the last two rows the term $x/2$ comes from $R$ in R2, and $1.006\log(1/x)$ from $\sqrt q$ in I4 and E2. Different representations may follow different cases. The largest bound gives a uniform choice of $V_*$, so S1--S2 apply also to direct sums. The factor $O(nL)$ in returning to word length gives
\[
 \begin{aligned}
 \log_n D&\le\max\{6,\,b+x/2+1.006\log(1/x)+1\}+o(1)\\
         &\le 9.852999+o(1).
 \end{aligned}
\]
All implied constants depend only on fixed numerical parameters and the absolute constants in the results invoked. The estimates for the iterations include rounding, the final amplification and the bounded number of changes of range.

\lead{The symmetric group}Let an inverse-closed set $S$ generate $S_n$, choose an odd generator $s$ and put $S'=B_3(S_n,S)\cap A_n$. Given an even product $a_1\cdots a_m$ of letters from $S$, let $t_i$ be $s$ or $1$ according as the product of the first $i$ letters is odd or even. Then $t_0=t_m=1$ and
\[
 a_1\cdots a_m=\prod_{i=1}^m t_{i-1}a_i t_i^{-1}.
\]
Every factor belongs to $S'$, so $S'$ generates $A_n$. One more letter handles odd permutations, giving
\[
 D(S_n,S)\le3D(A_n,S')+1.
\]
The strict margin below ten yields the claimed integer exponent for both families for all sufficiently large $n$.\hfill$\square$

\pg{Z2}{Sources and reproducibility}
\lead{Inputs}Step 02 uses the absolute growth estimate from
\href{https://github.com/seaneberhard/finitary-gromov-lean/blob/main/powergap/PowerGap/Main.lean}{\file{PowerGap/Main.lean}} in \cite{Eg}.
The B and R steps use Lemmas~1--3 and the proof of Proposition~2 of \cite{BHK}. G4 uses Lemma~12 and Proposition~8. The K and J steps treat the smaller tuple sizes separately, before the range beginning at six in that paper.

\lead{Trace comparison}Eberhard \cite{Ed} credits
\href{https://github.com/anthropics/crypto-notes/tree/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000196-symmetric-group-diameter}{Anthropic's note 000196} for the trace method. The argument in I1--I4 adapts the approach in
\href{https://github.com/seaneberhard/alternating-diameter-lean/blob/main/diameter/Improved/WideTrace.lean}{\file{WideTrace.lean}},
\href{https://github.com/seaneberhard/alternating-diameter-lean/blob/main/diameter/Improved/FastTrace.lean}{\file{FastTrace.lean}} and
\href{https://github.com/seaneberhard/alternating-diameter-lean/blob/main/diameter/Improved/Factor.lean}{\file{Factor.lean}} of \cite{Ed}. We give the estimates for our law using finite-group character orthogonality and Young's branching rule. R1--R2 supply the input in the displacement setting. We did not rerun the external Lean projects.

\lead{Changes from version 1}F1 separates two initial volume ranges. B2 uses a four-point law and support threshold $.48n$. The displacement volume argument uses revised amplification and radius estimates. R1--E2 replace the later growth stages of \cite{Ao1}. The independent lower bound and the spectral comparison are retained.

\lead{Finite checks}Run \file{python3 anc/verify_all.py} from the source directory, with Python 3.11 or later and assertions enabled. The scripts use only the standard library.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Scripts & Scope\\\midrule
\file{check_start18.py}, \file{check_growth.py} & Constants and examples for K, J, G\\
\file{check14.py}, \file{auditM_check.py} & 42 main rows, 230 subrows and printed values\\
\file{Mverify.py} & Middle and high ranges, second moments\\
\file{check10.py} & Support, trace constants and exponent enclosure\\\bottomrule
\end{tabular}
\end{center}

\panel[light]{The computations cover finite inequalities and examples. Independent scrutiny is particularly useful for the conditional resampling in M2--M8c, the uniform bounds in M10--M12c and the passage from R2 to I4. The upper bound is proposed for review.}

\appendix
\Needspace{12\baselineskip}
\section{Harmonic estimates on ordered tuples}
\pg{H1}{The first moment of a uniform conjugate}
Here are the two harmonic estimates used in M8, M10 and M11. Use the counting inner product on injective ordered $s$-tuples from a set of size $N=n-o(n)$, with $s\le n^{.0135}$. A harmonic function sums to zero in each coordinate when all the others are fixed. Extend it by zero on tuples with repetitions.
For a permutation $\pi$ put $f=|\fix\pi|$ and $\tau=s/(N-s)$. With $p$ a uniform relabelling, the following operator norm is taken on the harmonic space. We claim that
\[
                \norm{\EE_p U_{p^{-1}\pi p}}
                  \le (f/N+\tau+2\tau^{1/3})^s .
\]

\lead{Fix the internal arrows}
For a fixed input tuple specify the coordinates whose outputs belong to the input set and identify those outputs. Let $b$ coordinates remain. By symmetry, their outputs are a uniform injective tuple outside the input. To sum the harmonic function over these outputs, use inclusion--exclusion to exclude the $b$ input labels not yet used as outputs. A term leaving any coordinate free vanishes by harmonicity. The at most $b!$ remaining terms permute coordinates. Each internal pattern has the same probability for every input. Its conditional operator has norm at most
\[
              b!/(N-s)_b=\binom{N-s}b^{-1}\le\tau^b .
\]
One can equivalently work with inverse arrows, since $\pi^{-1}$ has the same number of fixed points.

\lead{Average over the patterns}
For each of $s$ uniformly sampled distinct labels form $\tau$ plus the loop indicator plus the indicator of a non-loop arrow to another sampled label. The product dominates $\tau^b$. The probability of a prescribed set of $h$ loops and $q$ non-loop internal sources is at most
\[
                         (f/N)^h\,2^q\tau^{\lceil q/3\rceil}.
\]
Expose the loops first. From the $q$ arrows one can greedily select $\lceil q/3\rceil$ with disjoint endpoints, as each choice removes at most three arrows. There are at most $2^q$ choices of the selected sources. Expose their labels. On the event in question their targets are distinct and still unexposed, and must occur in the remaining sample. Sampling without replacement gives the stated factor. Expanding the product proves the norm bound.

For $f\le n^{.871}$ this is $n^{-.129s+o(s)}$. For $f\le n^{1-a/2}$, $0<a\le.000005$ and $i=n-N=O(L^{1/5}d)$ as in M11, it is at most $(1+o(1))n^{-as/2}$, since $s(i/n+\tau^{1/3}n^{a/2})=o(1)$ uniformly.

\pg{H2}{A second moment allowing intersections between tuples}
Let $\pi$ be a partial injection, with undefined images contributing zero. For a real harmonic unit vector $\varphi$ and $0<\zeta<1$,
\[
 \EE_p\left(\sum_{X,Y}\varphi(X)\varphi(Y)
       \ind_{\{p^{-1}\pi p X=Y,\ |X\cap Y|<\zeta s\}}\right)^2
                   \le n^{-(1-\zeta-.054)s+o(s)} .
\]
The exponent $.054$ is $4(.0135)$.

\lead{Probability of an equality pattern}
In the square classify the $4s$ positions of $X_1,Y_1,X_2,Y_2$ by equality of labels. For a compatible pattern merge duplicate arrows. There are $D\ge s$ distinct arrows forming $b$ paths and $c$ cycles. One image per component determines all other images, so the probability is the same for each assignment of distinct labels to the pattern and at most
\[
                      N^{b+c}/(N)_{D+b}\le 2N^{-D+c}.
\]
There are at most $|X_1\cap Y_1|$ cycles internal to $X_1$. Each other cycle uses a distinct source outside $X_1$. Thus $D-c\ge(1-\zeta)s$.

\lead{Sum the signs before taking magnitudes}
Suppose $u$ variables occur once. Sum one such variable with all others fixed. Harmonicity replaces its sum over unused labels by the negative sum over used labels, with at most $4s$ choices. Repetitions within a tuple give zero. After at most $u$ eliminations each surviving variable occurs at least twice. Now take magnitudes and drop distinctness constraints. Sum one variable at a time by H\"older's inequality. If its multiplicity is $m$, each $\ell^m$ norm is at most the corresponding $\ell^2$ norm, leaving the other variables to be summed in the same way. Each of the four factors finally contributes its unit norm. Thus the absolute coefficient sum after cancellation for a fixed pattern is at most $(4s)^u$.

Choose singleton positions and partition the rest. At most $2^{4s}(4s)^{4s-u}$ patterns arise for each $u$. The total factor is at most $(4s+1)2^{4s}(4s)^{4s}\le n^{.054s+o(s)}$. This proves the estimate with arbitrary intersections between the two copies of the suffix. M8 uses $\zeta=u_0+v_0$, and M10 uses $.01,.08,.118$ in turn.

\Needspace{12\baselineskip}
\section{Choice of cycle lengths and parameters}
\pg{T1}{Six choices of cycle parameters}
In the low range, let $f_q$ be the number of points in all $q$-cycles of $g$. Choose a length $\ell$, put $h=g^\ell$, and let $F$ be the union of the $\ell$-cycles, of size $f=f_\ell$. We require $h$ to have at least $d$ cycles of length at least $n^z$ and
\[
 \sum_q f_q\left(\frac{\gcd(q,\ell)}{\ell}+\frac{2q}{n}\right)
       \le f n^{o(1)},\qquad \log_n(f)_d\ge (a+.00002)d .
\]
The first two parameters below set the cycle requirements. The remaining columns summarize the rows of T4--T15. Each main row prescribes one set of parameters for a small centralizer and a list of alternatives for a large one.

\begin{center}\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Class & $a$ & $z$ & Rows & Indices & Final $R_N$ & $\sum r_j$\\\midrule
I & .4999 & .4900 & 12 & 1--12 & 17.258 & 0.110588\\
II & .5099 & .4500 & 11 & 13--23 & 5.563 & 0.081819\\
III & .5499 & .3600 & 6 & 24--29 & 3.089 & 0.064816\\
IV & .6399 & .2400 & 4 & 30--33 & 1.652 & 0.050246\\
V & .7599 & .1500 & 6 & 34--39 & 0.803 & 0.033008\\
VI & .8499 & .1289 & 3 & 40--42 & 0.803 & 0.035642\\
\bottomrule
\end{tabular}
\end{center}

\lead{Choosing a class}
Choose $\ell_0$ maximizing $qf_q$ and set $f_0=f_{\ell_0}$. T1a shows $f_0\ge n^{.5-o(1)}$, that each occurring $q$ is at most $f_0$, and that the weighted sum is admissible for $\ell_0$. Begin with $\ell_0$ in class I.

If the long-cycle test fails for the current $\ell$, discard the fewer than $d$ long cycles of $g^\ell$ for this count only. They account for at most $dn^{.871}=o(n)$ points. There are at most $n^{z+o(1)}$ original lengths contributing to the remaining points. If $f_0\ge n^{a_{\rm next}+.00005}$, use $\ell_0$ in the next class. Otherwise group the remaining original lengths in dyadic intervals of both $q$ and $f_q$. One group has total mass $n^{1-o(1)}$. Within it $f_q\ge n^{1-z-o(1)}>f_0$. Apply the averaging argument of T1a to choose $\ell$ in this group and advance to the next class. For each change $1-z>a_{\rm next}+.00005$. Since $d^2=o(f)$, the falling factorial satisfies the stated strict margin. At most five changes are needed.

\pg{T1a}{The weighted sum and the number of long cycles}
Since $\sum_q f_q=n$, we have $\ell_0 f_0\ge n/\sum_{q\le n}(1/q)$. Each occurring length satisfies $q^2\le qf_q\le\ell_0 f_0\le f_0^2$. This proves the size estimates and gives
\[
 \begin{aligned}
 \sum_q f_q\frac{\gcd(q,\ell_0)}{\ell_0}
 &\le f_0\sum_{q\le n}\frac{\gcd(q,\ell_0)}q
 \le f_0\sum_{u\mid\ell_0}\sum_{j\le n/u}\frac1j
     = f_0n^{o(1)},\\
 \sum_q f_q\frac{2q}n&\le2f_0 .
 \end{aligned}
\]
For the divisor bound, fix $\theta>0$. For all sufficiently large primes, $e+1\le p^{\theta e}$ for every $e\ge1$. Each of the finitely many smaller primes costs at most $O(L)$, which proves the required $n^{o(1)}$ bound.

\lead{Changing the length}
In a group $\mathcal I$ as in T1, the lengths $\ell$ lie in $[Q,2Q)$ with $f_\ell\in[M,2M)$, where $M>f_0$ eventually. For each fixed $q$,
\[
 \sum_{\ell\in\mathcal I}\frac{\gcd(q,\ell)}{\ell}
   \le Q^{-1}\sum_{u\mid q}u\lfloor 2Q/u\rfloor\le n^{o(1)} .
\]
Multiply by $f_q$, sum and divide by $|\mathcal I|\ge n^{1-o(1)}/(2M)$. Some $\ell$ then satisfies the bound for the first term. The second term is independent of $\ell$ and is still at most $2f_0$.

\lead{Number of long cycles}
An original $q$-cycle splits under powering into cycles of length $q/\gcd(q,\ell)$. Hence for each new length the possible original lengths are that length times divisors of $\ell$, giving at most $n^{o(1)}$ possibilities. This proves the assertion used when a test fails in T1.
Since $\ord(g)>n$, each $g^q$ is nontrivial for $q\le n$. For every occurring $q$ its displacement is small enough for the low-range test, so $f_q<n^{.871}$. Each new length covers at most $n^{.871+o(1)}$ points. There are at least $n^{.129-o(1)}$ distinct new lengths, and all but at most $n^{.1289}$ are at least $n^{.1289}$. This suffices for class VI.

\pg{T2}{Tests at several radii}
Set $v=.26$, $T=T(vW)$, $\beta=.129$, $\chi=.145$ and $\varepsilon=10^{-5}$. First check
\[
       T(.521W)\le1.0176T,\qquad T(1.52W)\le1.0452T.
\]
If either fails, update $W$ to the offending radius divided by $v$. Indeed $.521/v<1.0176^{40}$ and $1.52/v<1.0452^{40}$.

\lead{Common sequence of radii}
Let $R_0=v$. Round $1.001\sqrt{3R_{j-1}^2+.64R_{j-1}+8(.32)^2/3}$ up to the next multiple of $.001$ to obtain $R_j$. Each consecutive pair $R,R'$ satisfies
\[
       \frac{10000}{9999}(3R^2+.64R+8(.32)^2/3)<.999(R'-.00001)^2 ,
\]
as required in M4b. A main row in T4 gives
\[
 (\text{class},K,l,N,\omega,\kappa,\lambda,t,\delta,q_*,\rho_*,\eta).
\]
Row $n_*$ has $N$ subsidiary rows in T5--T15, with columns
\[
          (n_*,j,r_j,\theta,t',\delta',\mu',\eta').
\]
Divide $l,r_j$ by $10^6$, the columns from $\omega$ onwards and from $\theta$ onwards by $10^9$, leaving the other entries integral or categorical.

\lead{Passing to the next row}
In each class start at $K=l=0$. At the start of a row we know $T(R_KW)\ge(1+l)T$. If all $N$ tests exceed their thresholds, M4 establishes this assertion for the next row with $K=N$ and $l=\sum_{j=1}^N r_j$. In the last row $(1+\sum_j r_j)^{40}>R_N/v$, giving a volume update at $W'=R_NW/v$. Each row uses only its own increment bounds. The next row inherits the total volume already proved. All rows use the same initial $T$.

\pg{T2a}{Small centralizers}
Take $s=\lfloor td\rfloor$, $d'=d+\lfloor\delta d\rfloor$, $m=\lfloor d/2\rfloor$ and $\epsilon=\varepsilon$ in M5. The sum of the two initial relative volume increments is at most $.0628$. Write $g=a-.0136$, $U=q_*/\beta$ and $Y=q_*/.986$ locally. In each row $2\omega<\kappa\lambda$, $3t+\delta<.5$, and
\[
 1-2(1-a)\kappa-2\omega-.0628-3\varepsilon
 >\left((1+\lambda)/2-t+\delta+\eta\right)\omega/a .
\]
These inequalities control the history and diagonal estimates. For the near term use $u_0=U/t$ and $v_0=3Y/t$. We have $0<q_*<\chi$, $2Y<U$ and $U+3Y<t$. If $\rho_*=0$, use $t-\delta>U$ and $q_*>\eta$. If $0<\rho_*<.5$, use
\[
     g\rho_*>\delta-t+U+q_*,\qquad q_*>\lambda\rho_*+2\eta.
\]
The two inequalities for the far term are
\[
 \begin{aligned}
  .946t-U-3Y&>\lambda/2+2\eta,\\
   \tfrac12\big(\min\{\chi,g/2-3t-\delta\}-2t\big)&>\lambda/2+2\eta.
 \end{aligned}
\]

\lead{Convolution count for either case}
Define
\[
 p(\delta,\eta)=\max\left\{100,\ 2+
       \left\lceil\frac{\chi(1+\delta)+\delta+.001}{\eta}\right\rceil\right\}.
\]
For $p=p(\delta,\eta)$, $(p-1)\eta>\chi(1+\delta)+\delta$ and $(\lfloor p/2\rfloor-1)\eta>\delta+.0001$. We also check $(2\lfloor p/5\rfloor-1)\eta>\delta+.0001$, as required in M1b. The same conditions hold with primed parameters. For the small-centralizer case, set $W'/W$ equal to the left side below. The row-wise comparison is
\[
 \max\{1.424\sqrt{2p(.703^2+2.02v^2)},\,R_K/v,\,1.52/v\}
         <(1+l)^{40}(1+\delta-\varepsilon)^{80}.
\]

\pg{T3}{Large centralizers}
Put $s=\lfloor t'd\rfloor$, $d'=d+\lfloor\delta'd\rfloor$, $m=\lfloor\mu'd\rfloor$. For each subsidiary row $j$, $t'+\delta'<\mu'\le .5$, $r_j+\theta<\omega$ and
\[
 \begin{aligned}
  a\big(1-(r_j+\theta)/\omega\big)&>\mu'-t'+\delta'+\eta'+10^{-6},\\
  \beta t'&>\eta',\\
  \min\{\chi,(z-.0001)\mu'-t'-\delta'\}&> t'+2\eta'.
 \end{aligned}
\]
These control the diagonal in M4c, the harmonic estimate H1 and the transfer in M8.
Write $L_{j-1}=\sum_{i<j}r_i$, $b_0=1+\max(l,L_{j-1})$, $D=2R_{j-1}+1.64$ and $H=10^5$.
Use $F_*=R_K$ if $l\ge L_{j-1}$ and $F_*=R_{j-1}$ otherwise. Look for the first slow interval starting at $V_h=(F_*+hD)W$. Since
\[
       (b_0+H\theta)^{40}>(F_*+HD)/v,\qquad 2V_H<10^{12}W ,
\]
failure of all tests gives an update at $W'=V_H/v$.

\lead{An interval with slow growth}
For the first successful $h$, $T(V_h)\ge(b_0+h\theta)T$. Put $p'=p(\delta',\eta')$. Then $vW'\ge V_h$ since $1.424v\sqrt{2p'}>1$. The comparison needed is
\[
 W'/W=1.424\sqrt{2p'}(F_*+hD+.703)
       <(b_0+h\theta)^{40}(1+\delta'-\varepsilon)^{80}.
\]
For real $y\ge0$ the derivative of $(F_*+yD+.703)/(b_0+y\theta)^{40}$ has the sign of $Db_0-40\theta(F_*+.703)-39D\theta y$. Thus it suffices to test
\[
  y_*=\max\left\{0,\frac{b_0-40\theta(F_*+.703)/D}{39\theta}\right\}.
\]
Squaring the two positive sides reduces each check to rational arithmetic. Across the subsidiary rows the squared right-to-left ratio exceeds $1.0057$. Across T2a it exceeds $1.0043$. The data in Appendix C suffice to repeat all these tests.

\clearpage
\section{Finite parameter tables}
\pg{T4}{Main rows for the six cycle classes}
{\small Divide $l$ by $10^6$ and the entries from $\omega$ onwards by $10^9$. See T1--T2a for the parameters.}\par

{\setlength{\tabcolsep}{3.1pt}\renewcommand{\arraystretch}{1.025}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrrrrrrr@{}}\toprule
$n_*$ & Class & $K$ & $l$ & $N$ & $\omega$ & $\kappa$ & $\lambda$ & $t$ & $\delta$ & $q_*$ & $\rho_*$ & $\eta$\\\midrule
1 & I & 0 & 0 & 4 & 10011292 & 905681391 & 22127756 & 33978911 & 50300000 & 1914521 & 68037964 & 204422\\
2 & I & 4 & 11795 & 5 & 11856995 & 899923536 & 26371116 & 34549040 & 43100000 & 1762916 & 49331458 & 230920\\
3 & I & 5 & 18511 & 5 & 13236637 & 895619603 & 29578614 & 34729835 & 38900000 & 1626149 & 37861654 & 253052\\
4 & I & 5 & 22321 & 5 & 14186783 & 892655528 & 31805571 & 34752563 & 36500000 & 1522229 & 31009438 & 267903\\
5 & I & 5 & 25161 & 5 & 15004578 & 890104335 & 33734200 & 34716702 & 34700000 & 1427461 & 25676220 & 280572\\
6 & I & 5 & 27625 & 5 & 15822372 & 887553142 & 35673916 & 34621744 & 33200000 & 1327655 & 20990761 & 289341\\
7 & I & 5 & 30084 & 5 & 18188725 & 880171070 & 41349976 & 33827888 & 31400000 & 312795 & 0 & 312645\\
8 & I & 5 & 36301 & 7 & 23184586 & 864585981 & 53651648 & 31775819 & 29600000 & 252463 & 0 & 252313\\
9 & I & 7 & 67962 & 7 & 25158520 & 858428096 & 58635322 & 31435057 & 27200000 & 32498 & 0 & 32348\\
10 & I & 7 & 86536 & 8 & 26134415 & 855383694 & 61125712 & 32737779 & 18200000 & 31498 & 0 & 31348\\
11 & I & 8 & 111770 & 8 & 26780205 & 853369087 & 62783475 & 33323435 & 13700000 & 9987 & 0 & 9837\\
12 & I & 8 & 127163 & 6 & 27518692 & 851065302 & 64688814 & 34322805 & 6800000 & 9439 & 0 & 9289\\
\addlinespace[2pt]
13 & II & 0 & 0 & 4 & 10716305 & 922156866 & 23261826 & 34752097 & 50300000 & 1929833 & 65379165 & 204422\\
14 & II & 4 & 11765 & 5 & 12692814 & 915909438 & 27736308 & 35275564 & 43100000 & 1763442 & 46882870 & 231467\\
15 & II & 5 & 18569 & 5 & 14205837 & 911127015 & 31203001 & 35456647 & 38600000 & 1612628 & 34791410 & 263441\\
16 & II & 5 & 22633 & 5 & 15324383 & 907591472 & 33789341 & 35411523 & 36200000 & 1487165 & 27834084 & 273260\\
17 & II & 5 & 25881 & 5 & 16381130 & 904251264 & 36251368 & 35325687 & 34100000 & 1362377 & 21575164 & 290049\\
18 & II & 5 & 28994 & 5 & 19656429 & 893898570 & 43999104 & 34227747 & 31700000 & 325690 & 0 & 325540\\
19 & II & 5 & 37389 & 7 & 24484921 & 878636486 & 55753903 & 32215130 & 30500000 & 202761 & 0 & 202611\\
20 & II & 7 & 69437 & 7 & 26284275 & 872949015 & 60239496 & 32293594 & 26300000 & 33283 & 0 & 33133\\
21 & II & 7 & 88257 & 8 & 27277164 & 869810652 & 62739776 & 33594746 & 17300000 & 31773 & 0 & 31623\\
22 & II & 8 & 114767 & 9 & 27998142 & 867531757 & 64566668 & 34266710 & 12200000 & 10095 & 0 & 9945\\
23 & II & 9 & 145625 & 4 & 28762379 & 865116128 & 66513683 & 35202828 & 5600000 & 3194 & 0 & 3044\\
\addlinespace[2pt]
24 & III & 0 & 0 & 4 & 13979759 & 994116815 & 28144983 & 37880419 & 49700000 & 1974159 & 54274277 & 223230\\
25 & III & 4 & 13549 & 4 & 17119102 & 983590609 & 34829406 & 38192299 & 41300000 & 1684773 & 33307350 & 262274\\
26 & III & 4 & 19605 & 6 & 23907108 & 960830453 & 49783428 & 36886251 & 30800000 & 781479 & 0 & 781329\\
27 & III & 6 & 45447 & 7 & 29697075 & 941416718 & 63110180 & 34649824 & 31400000 & 95324 & 0 & 95174\\
28 & III & 7 & 81666 & 10 & 31482010 & 935431839 & 67330110 & 36016924 & 20600000 & 31467 & 0 & 31317\\
29 & III & 10 & 147242 & 3 & 32757111 & 931156431 & 70377911 & 37230817 & 11600000 & 2150 & 0 & 2000\\
\addlinespace[2pt]
30 & IV & 0 & 0 & 4 & 24937592 & 1201612072 & 41526893 & 44459688 & 48200000 & 1920761 & 32828828 & 278666\\
31 & IV & 4 & 19241 & 7 & 37585087 & 1151121544 & 65321683 & 39151256 & 36500000 & 341601 & 0 & 341451\\
32 & IV & 7 & 70611 & 10 & 40140438 & 1140920233 & 70385021 & 37290311 & 37100000 & 6239 & 0 & 6089\\
33 & IV & 10 & 153802 & 2 & 40171337 & 1140796880 & 70446801 & 37267599 & 8900000 & 2150 & 0 & 2000\\
\addlinespace[2pt]
34 & V & 0 & 0 & 3 & 43531609 & 1703366597 & 51132437 & 46519937 & 50300000 & 1670149 & 24664486 & 204422\\
35 & V & 3 & 11894 & 4 & 50054913 & 1666186493 & 60103205 & 41163861 & 36200000 & 639918 & 0 & 639768\\
36 & V & 4 & 23858 & 6 & 54844780 & 1638886253 & 66949331 & 38565878 & 36800000 & 227378 & 0 & 227228\\
37 & V & 6 & 46213 & 8 & 56858883 & 1627406709 & 69896673 & 37469727 & 37100000 & 38618 & 0 & 38468\\
38 & V & 8 & 81127 & 11 & 57223492 & 1625328592 & 70434674 & 37272080 & 37100000 & 2941 & 0 & 2791\\
39 & V & 11 & 178790 & 1 & 57231731 & 1625281629 & 70446848 & 37267575 & 5000000 & 2150 & 0 & 2000\\
\addlinespace[2pt]
40 & VI & 0 & 0 & 1 & 66563244 & 2532028385 & 52597012 & 45822331 & 50900000 & 1544343 & 22245208 & 187081\\
41 & VI & 1 & 9392 & 4 & 71473618 & 2488536720 & 57462285 & 42398043 & 37100000 & 683057 & 0 & 682907\\
42 & VI & 4 & 60435 & 1 & 83637543 & 2380799634 & 70280043 & 37328854 & 37100000 & 13212 & 0 & 13062\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T5}{Subsidiary rows for main rows 1--4}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
1 & 1 & 3332 & 840000 & 5404814 & 89200000 & 207008920 & 697021\\
1 & 2 & 3094 & 840000 & 5653326 & 92800000 & 215502774 & 729079\\
1 & 3 & 2835 & 840000 & 5857488 & 96800000 & 224608714 & 755416\\
1 & 4 & 2534 & 840000 & 5644698 & 102000000 & 234242350 & 727966\\
\addlinespace[2pt]
2 & 1 & 4485 & 960000 & 5586093 & 82000000 & 193147577 & 720406\\
2 & 2 & 4110 & 960000 & 5909178 & 86800000 & 204434629 & 762084\\
2 & 3 & 3708 & 960000 & 5880953 & 92400000 & 215735442 & 758443\\
2 & 4 & 3290 & 960000 & 5387000 & 98800000 & 226522650 & 694723\\
2 & 5 & 2918 & 960000 & 6006899 & 103200000 & 238361254 & 774690\\
\addlinespace[2pt]
3 & 1 & 5327 & 960000 & 5424411 & 79600000 & 187503408 & 699549\\
3 & 2 & 4936 & 960000 & 5469450 & 84400000 & 197508915 & 705359\\
3 & 3 & 4509 & 1080000 & 5968287 & 87600000 & 206340052 & 769709\\
3 & 4 & 4027 & 1080000 & 5635264 & 94000000 & 217869004 & 726749\\
3 & 5 & 3522 & 1080000 & 5528806 & 100400000 & 230442222 & 713016\\
\addlinespace[2pt]
4 & 1 & 5955 & 960000 & 5715535 & 77200000 & 183946270 & 737104\\
4 & 2 & 5540 & 1080000 & 5570829 & 80800000 & 190627746 & 718437\\
4 & 3 & 5089 & 1080000 & 5591984 & 86000000 & 201339663 & 721166\\
4 & 4 & 4572 & 1200000 & 5429457 & 90800000 & 210388477 & 700200\\
4 & 5 & 4005 & 1200000 & 5892132 & 96800000 & 224768389 & 759885\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T6}{Subsidiary rows for main rows 5--8}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
5 & 1 & 6492 & 1080000 & 5691054 & 74400000 & 178117984 & 733946\\
5 & 2 & 6061 & 1080000 & 5629767 & 79200000 & 187633425 & 726040\\
5 & 3 & 5585 & 1200000 & 5551411 & 83200000 & 195437203 & 715932\\
5 & 4 & 5043 & 1200000 & 5819760 & 88800000 & 208104955 & 750549\\
5 & 5 & 4444 & 1200000 & 5627597 & 95600000 & 221099640 & 725760\\
\addlinespace[2pt]
6 & 1 & 7031 & 1080000 & 5603884 & 73200000 & 175266727 & 722701\\
6 & 2 & 6577 & 1200000 & 5821310 & 76400000 & 182800813 & 750749\\
6 & 3 & 6081 & 1200000 & 5783798 & 81600000 & 193242329 & 745910\\
6 & 4 & 5512 & 1320000 & 5669333 & 86400000 & 202512665 & 731144\\
6 & 5 & 4883 & 1320000 & 5458558 & 93200000 & 215421564 & 703954\\
\addlinespace[2pt]
7 & 1 & 8394 & 1200000 & 5896473 & 70400000 & 170899848 & 760445\\
7 & 2 & 7888 & 1320000 & 5482264 & 74400000 & 177155646 & 707012\\
7 & 3 & 7327 & 1320000 & 5699682 & 79200000 & 187955669 & 735059\\
7 & 4 & 6684 & 1440000 & 5639403 & 84000000 & 197475755 & 727283\\
7 & 5 & 6008 & 1560000 & 5819760 & 88800000 & 208104955 & 750549\\
\addlinespace[2pt]
8 & 1 & 11521 & 1440000 & 5584884 & 65600000 & 159665784 & 720250\\
8 & 2 & 10907 & 1560000 & 5829264 & 68800000 & 167324101 & 751775\\
8 & 3 & 10221 & 1680000 & 5517163 & 73200000 & 174867021 & 711514\\
8 & 4 & 9421 & 1800000 & 5529271 & 78000000 & 184720748 & 713076\\
8 & 5 & 9001 & 1920000 & 5634271 & 80000000 & 189287170 & 726621\\
8 & 6 & 8651 & 1920000 & 5699419 & 82400000 & 194486400 & 735025\\
8 & 7 & 8240 & 1920000 & 5793132 & 85200000 & 200633786 & 747114\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T7}{Subsidiary rows for main rows 9--11}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
9 & 1 & 14218 & 960000 & 5520535 & 58400000 & 144672316 & 711949\\
9 & 2 & 13771 & 1200000 & 5319054 & 60000000 & 147009644 & 685958\\
9 & 3 & 13218 & 1440000 & 5358651 & 62000000 & 151274616 & 691066\\
9 & 4 & 12518 & 1680000 & 5525767 & 64800000 & 157760324 & 712624\\
9 & 5 & 11683 & 1800000 & 5418233 & 69600000 & 167062603 & 698752\\
9 & 6 & 10735 & 1920000 & 5916372 & 74400000 & 179156498 & 763012\\
9 & 7 & 10393 & 2040000 & 5469667 & 76400000 & 181180052 & 705387\\
\addlinespace[2pt]
10 & 1 & 16289 & 1080000 & 5461039 & 48400000 & 123985763 & 704274\\
10 & 2 & 15831 & 1200000 & 5561992 & 50400000 & 128533534 & 717297\\
10 & 3 & 15261 & 1440000 & 5624504 & 52400000 & 132904123 & 725361\\
10 & 4 & 14549 & 1680000 & 5437411 & 55600000 & 138573737 & 701226\\
10 & 5 & 13689 & 1800000 & 5643504 & 60000000 & 148505066 & 727812\\
10 & 6 & 12711 & 1920000 & 5477860 & 65600000 & 159172502 & 706444\\
10 & 7 & 11846 & 2160000 & 5745093 & 69200000 & 167752643 & 740917\\
10 & 8 & 11594 & 2160000 & 5735225 & 70800000 & 170973133 & 739644\\
\addlinespace[2pt]
11 & 1 & 18006 & 720000 & 5381295 & 42800000 & 112187310 & 693987\\
11 & 2 & 17661 & 960000 & 5256946 & 43600000 & 113247160 & 677946\\
11 & 3 & 17207 & 1200000 & 5349318 & 44800000 & 116122392 & 689862\\
11 & 4 & 16598 & 1440000 & 5240620 & 47200000 & 120520352 & 675840\\
11 & 5 & 15832 & 1680000 & 5588837 & 50000000 & 127840772 & 720760\\
11 & 6 & 14920 & 1920000 & 5365907 & 54400000 & 135794689 & 692002\\
11 & 7 & 13899 & 2040000 & 5631473 & 59600000 & 147633121 & 726260\\
11 & 8 & 13040 & 2160000 & 5744388 & 64000000 & 157134981 & 740826\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T8}{Subsidiary rows for main rows 12--15}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
12 & 1 & 19756 & 720000 & 5247202 & 35600000 & 96872384 & 676689\\
12 & 2 & 19406 & 960000 & 5457752 & 36000000 & 98659326 & 703850\\
12 & 3 & 18944 & 1200000 & 5560488 & 37200000 & 101582329 & 717103\\
12 & 4 & 18324 & 1440000 & 5128643 & 40000000 & 105307362 & 661395\\
12 & 5 & 17543 & 1680000 & 5478752 & 42800000 & 112636501 & 706559\\
12 & 6 & 16615 & 1920000 & 5240620 & 47200000 & 120520352 & 675840\\
\addlinespace[2pt]
13 & 1 & 3366 & 960000 & 5525636 & 87200000 & 221574762 & 712607\\
13 & 2 & 3103 & 960000 & 5439403 & 91200000 & 230032834 & 701483\\
13 & 3 & 2815 & 960000 & 5633512 & 95200000 & 239897909 & 726523\\
13 & 4 & 2481 & 960000 & 5425078 & 100400000 & 250409925 & 699635\\
\addlinespace[2pt]
14 & 1 & 4575 & 960000 & 5279752 & 82400000 & 209671660 & 680888\\
14 & 2 & 4160 & 1080000 & 5648140 & 85600000 & 218633250 & 728410\\
14 & 3 & 3718 & 1080000 & 5272194 & 91600000 & 230082715 & 679913\\
14 & 4 & 3266 & 1080000 & 5610054 & 96800000 & 243336525 & 723497\\
14 & 5 & 2850 & 1080000 & 5598186 & 102000000 & 254835084 & 721966\\
\addlinespace[2pt]
15 & 1 & 5472 & 960000 & 5408465 & 79600000 & 204094053 & 697492\\
15 & 2 & 5046 & 1080000 & 5255217 & 83200000 & 211326695 & 677723\\
15 & 3 & 4575 & 1200000 & 5499411 & 86800000 & 220554056 & 709224\\
15 & 4 & 4042 & 1200000 & 5448667 & 92800000 & 233635673 & 702678\\
15 & 5 & 3498 & 1200000 & 5490000 & 98800000 & 247179418 & 708010\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T9}{Subsidiary rows for main rows 16--19}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
16 & 1 & 6197 & 1080000 & 5172837 & 76400000 & 195798770 & 667096\\
16 & 2 & 5741 & 1200000 & 5075667 & 80000000 & 203312859 & 654561\\
16 & 3 & 5241 & 1200000 & 5355264 & 84800000 & 215385164 & 690629\\
16 & 4 & 4667 & 1200000 & 5295992 & 90800000 & 228423984 & 682983\\
16 & 5 & 4035 & 1320000 & 5363496 & 96000000 & 240320903 & 691691\\
\addlinespace[2pt]
17 & 1 & 6878 & 1080000 & 5383519 & 74400000 & 192410729 & 694274\\
17 & 2 & 6398 & 1200000 & 5288938 & 78000000 & 199937813 & 682073\\
17 & 3 & 5869 & 1320000 & 5254814 & 82000000 & 208657413 & 677671\\
17 & 4 & 5262 & 1320000 & 5456868 & 87600000 & 222118712 & 703736\\
17 & 5 & 4587 & 1440000 & 5267860 & 93200000 & 233617313 & 679354\\
\addlinespace[2pt]
18 & 1 & 8702 & 1320000 & 5224822 & 70800000 & 183612464 & 673802\\
18 & 2 & 8148 & 1440000 & 5454736 & 74000000 & 191879073 & 703461\\
18 & 3 & 7528 & 1560000 & 5164550 & 78400000 & 200202611 & 666027\\
18 & 4 & 6813 & 1560000 & 5595147 & 83600000 & 213921855 & 721574\\
18 & 5 & 6198 & 1680000 & 5271279 & 88000000 & 222076346 & 679795\\
\addlinespace[2pt]
19 & 1 & 11870 & 1560000 & 5143070 & 64800000 & 169865862 & 663256\\
19 & 2 & 11212 & 1680000 & 5357682 & 68000000 & 178055671 & 690941\\
19 & 3 & 10471 & 1800000 & 5367891 & 72000000 & 186997775 & 692258\\
19 & 4 & 9605 & 1920000 & 5382853 & 76800000 & 197741901 & 694188\\
19 & 5 & 9155 & 2040000 & 5484333 & 78800000 & 202696654 & 707279\\
19 & 6 & 8781 & 2040000 & 5186202 & 81600000 & 207423968 & 668820\\
19 & 7 & 8343 & 2040000 & 5523333 & 84000000 & 214450515 & 712310\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T10}{Subsidiary rows for main rows 20--22}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
20 & 1 & 14571 & 1080000 & 5273341 & 57200000 & 153627037 & 680061\\
20 & 2 & 14102 & 1320000 & 5411961 & 58400000 & 156990017 & 697943\\
20 & 3 & 13519 & 1440000 & 5404868 & 61200000 & 163178023 & 697028\\
20 & 4 & 12782 & 1680000 & 5242884 & 64400000 & 169477732 & 676132\\
20 & 5 & 11891 & 1920000 & 5176969 & 68400000 & 178037777 & 667629\\
20 & 6 & 10871 & 2040000 & 5346147 & 73600000 & 190444989 & 689453\\
20 & 7 & 10521 & 2160000 & 5493124 & 74800000 & 193849909 & 708413\\
\addlinespace[2pt]
21 & 1 & 16786 & 1080000 & 5417279 & 47600000 & 133011372 & 698629\\
21 & 2 & 16305 & 1320000 & 5570814 & 48800000 & 136449206 & 718435\\
21 & 3 & 15710 & 1560000 & 5306798 & 51200000 & 140458659 & 684377\\
21 & 4 & 14950 & 1800000 & 5160248 & 54400000 & 146835830 & 665472\\
21 & 5 & 14033 & 1920000 & 5023612 & 59200000 & 156819108 & 647846\\
21 & 6 & 12987 & 2160000 & 5237147 & 63600000 & 167670768 & 675392\\
21 & 7 & 12124 & 2280000 & 5166403 & 68000000 & 177095662 & 666266\\
21 & 8 & 11872 & 2280000 & 5373977 & 69200000 & 180804711 & 693043\\
\addlinespace[2pt]
22 & 1 & 18734 & 720000 & 5177612 & 41600000 & 118472213 & 667712\\
22 & 2 & 18375 & 960000 & 5079527 & 42400000 & 119758107 & 655059\\
22 & 3 & 17903 & 1200000 & 5167574 & 43600000 & 122867262 & 666417\\
22 & 4 & 17268 & 1560000 & 5128682 & 45200000 & 126228416 & 661400\\
22 & 5 & 16456 & 1800000 & 5154736 & 48400000 & 133471871 & 664761\\
22 & 6 & 15486 & 2040000 & 5254574 & 52400000 & 142863808 & 677640\\
22 & 7 & 14388 & 2160000 & 5195961 & 58000000 & 155016849 & 670079\\
22 & 8 & 13593 & 2280000 & 5053000 & 62000000 & 163190207 & 651637\\
22 & 9 & 13422 & 2280000 & 5183248 & 62800000 & 165622081 & 668439\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T11}{Subsidiary rows for main rows 23--26}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
23 & 1 & 20936 & 480000 & 5278481 & 33600000 & 101196731 & 680724\\
23 & 2 & 20696 & 720000 & 5278481 & 33600000 & 101196731 & 680724\\
23 & 3 & 20344 & 960000 & 5134225 & 34400000 & 102250899 & 662115\\
23 & 4 & 19843 & 1200000 & 5006217 & 36000000 & 105164788 & 645602\\
\addlinespace[2pt]
24 & 1 & 3947 & 1320000 & 4945767 & 83600000 & 263342992 & 637804\\
24 & 2 & 3604 & 1320000 & 4926132 & 87200000 & 273222577 & 635271\\
24 & 3 & 3225 & 1320000 & 4891519 & 91200000 & 284119619 & 630806\\
24 & 4 & 2773 & 1320000 & 5105605 & 95600000 & 297688400 & 658423\\
\addlinespace[2pt]
25 & 1 & 5789 & 1440000 & 4795884 & 77200000 & 244619910 & 618469\\
25 & 2 & 5209 & 1440000 & 4882543 & 82000000 & 258500643 & 629648\\
25 & 3 & 4578 & 1560000 & 5123605 & 86000000 & 271127256 & 660745\\
25 & 4 & 4029 & 1560000 & 5034713 & 90800000 & 283906592 & 649278\\
\addlinespace[2pt]
26 & 1 & 9244 & 1800000 & 4956031 & 71200000 & 228953370 & 639128\\
26 & 2 & 8476 & 1920000 & 4636132 & 75600000 & 239171952 & 597861\\
26 & 3 & 7630 & 2040000 & 4930116 & 79600000 & 252130599 & 635785\\
26 & 4 & 7230 & 2160000 & 4724473 & 81600000 & 256397499 & 609257\\
26 & 5 & 6732 & 2280000 & 4932760 & 83600000 & 263261382 & 636126\\
26 & 6 & 6135 & 2160000 & 4906457 & 88000000 & 275321980 & 632733\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T12}{Subsidiary rows for main rows 27--29}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
27 & 1 & 13700 & 1440000 & 4840860 & 64400000 & 209336657 & 624271\\
27 & 2 & 13037 & 1800000 & 4759558 & 66000000 & 213272249 & 613783\\
27 & 3 & 12233 & 2040000 & 5012907 & 68400000 & 221530269 & 646465\\
27 & 4 & 11244 & 2280000 & 4784426 & 72400000 & 231210988 & 616991\\
27 & 5 & 10832 & 2640000 & 4680496 & 72800000 & 231670354 & 603584\\
27 & 6 & 10513 & 2640000 & 4656620 & 74400000 & 235966236 & 600504\\
27 & 7 & 10107 & 2760000 & 4796364 & 75600000 & 240177246 & 618531\\
\addlinespace[2pt]
28 & 1 & 17737 & 1200000 & 4736690 & 51200000 & 172006240 & 610833\\
28 & 2 & 17206 & 1440000 & 4840713 & 52400000 & 175993138 & 624252\\
28 & 3 & 16526 & 1800000 & 4754132 & 54000000 & 179895609 & 613083\\
28 & 4 & 15641 & 2160000 & 4774736 & 56400000 & 186693401 & 615741\\
28 & 5 & 14551 & 2280000 & 4832426 & 60800000 & 199280963 & 623183\\
28 & 6 & 13282 & 2520000 & 4802922 & 65600000 & 212432895 & 619377\\
28 & 7 & 13404 & 2760000 & 4749837 & 64000000 & 207654161 & 612529\\
28 & 8 & 13219 & 2880000 & 4681326 & 64400000 & 208335741 & 603691\\
28 & 9 & 12982 & 2880000 & 4888806 & 65200000 & 211860307 & 630456\\
28 & 10 & 12694 & 2880000 & 4701116 & 66800000 & 215128426 & 606244\\
\addlinespace[2pt]
29 & 1 & 21800 & 360000 & 4659085 & 40400000 & 141511016 & 600822\\
29 & 2 & 21632 & 480000 & 4528705 & 40800000 & 141804437 & 584003\\
29 & 3 & 21384 & 720000 & 4556310 & 40800000 & 141977628 & 587564\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T13}{Subsidiary rows for main rows 30--32}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
30 & 1 & 5712 & 2640000 & 4071209 & 75600000 & 353490582 & 524986\\
30 & 2 & 5190 & 2640000 & 4185403 & 78000000 & 364569571 & 539717\\
30 & 3 & 4568 & 2640000 & 4118364 & 81200000 & 377277477 & 531069\\
30 & 4 & 3771 & 2640000 & 4333775 & 84800000 & 394311231 & 558857\\
\addlinespace[2pt]
31 & 1 & 12044 & 2880000 & 4256705 & 67600000 & 321889291 & 548915\\
31 & 2 & 10808 & 3240000 & 4307186 & 70400000 & 334035957 & 555427\\
31 & 3 & 10450 & 3960000 & 4070395 & 69600000 & 328472500 & 524881\\
31 & 4 & 10189 & 3960000 & 4105992 & 70400000 & 332142270 & 529473\\
31 & 5 & 9734 & 3960000 & 4044713 & 72000000 & 338234941 & 521568\\
31 & 6 & 9098 & 3960000 & 4344868 & 73600000 & 347729522 & 560288\\
31 & 7 & 8288 & 3960000 & 4022643 & 76800000 & 358035552 & 518721\\
\addlinespace[2pt]
32 & 1 & 18041 & 1320000 & 4162806 & 57200000 & 277654091 & 536802\\
32 & 2 & 17415 & 1800000 & 4193093 & 57600000 & 279606520 & 540709\\
32 & 3 & 16589 & 2160000 & 4093620 & 59200000 & 285339701 & 527877\\
32 & 4 & 15464 & 2640000 & 4087016 & 61200000 & 293614344 & 527025\\
32 & 5 & 14014 & 3240000 & 4221310 & 63600000 & 304882527 & 544349\\
32 & 6 & 14628 & 4200000 & 4188225 & 58800000 & 284562783 & 540081\\
32 & 7 & 14614 & 4080000 & 4197217 & 59200000 & 286314782 & 541241\\
32 & 8 & 14524 & 4080000 & 4122736 & 59600000 & 287281112 & 531633\\
32 & 9 & 14367 & 4080000 & 4172953 & 60000000 & 289421130 & 538111\\
32 & 10 & 14146 & 4200000 & 4119922 & 60400000 & 290589350 & 531270\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T14}{Subsidiary rows for main rows 33--37}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
33 & 1 & 25219 & 360000 & 4211039 & 38000000 & 198074721 & 543024\\
33 & 2 & 25027 & 480000 & 4103674 & 38400000 & 198731542 & 529174\\
\addlinespace[2pt]
34 & 1 & 5670 & 5640000 & 3735178 & 66400000 & 499290411 & 481638\\
34 & 2 & 4324 & 6960000 & 3550434 & 66800000 & 499175985 & 457806\\
34 & 3 & 1900 & 9360000 & 3579884 & 66800000 & 499619596 & 461605\\
\addlinespace[2pt]
35 & 1 & 8706 & 4680000 & 3543109 & 66000000 & 493728746 & 456861\\
35 & 2 & 6510 & 6480000 & 3751450 & 66400000 & 499535512 & 483737\\
35 & 3 & 5572 & 7320000 & 3423946 & 67200000 & 499939089 & 441489\\
35 & 4 & 3070 & 9840000 & 3403736 & 67200000 & 499634669 & 438882\\
\addlinespace[2pt]
36 & 1 & 12005 & 4200000 & 3772194 & 62800000 & 475831979 & 486413\\
36 & 2 & 10171 & 4920000 & 3778101 & 64800000 & 489263186 & 487175\\
36 & 3 & 7906 & 6240000 & 3403736 & 67200000 & 499634669 & 438882\\
36 & 4 & 7674 & 6600000 & 3711039 & 66400000 & 498926788 & 478524\\
36 & 5 & 5965 & 8160000 & 3423946 & 67200000 & 499939089 & 441489\\
36 & 6 & 2492 & 11640000 & 3417178 & 67200000 & 499837149 & 440616\\
\addlinespace[2pt]
37 & 1 & 14403 & 2280000 & 3665620 & 63200000 & 476895065 & 472665\\
37 & 2 & 13336 & 2880000 & 3673039 & 64000000 & 482343706 & 473622\\
37 & 3 & 11918 & 3840000 & 3672519 & 64800000 & 487672774 & 473555\\
37 & 4 & 9964 & 4800000 & 3743295 & 66400000 & 499412669 & 482685\\
37 & 5 & 10134 & 6840000 & 3823992 & 62400000 & 473943793 & 493095\\
37 & 6 & 9044 & 6960000 & 3657023 & 64400000 & 484770904 & 471556\\
37 & 7 & 7484 & 7200000 & 3602295 & 66800000 & 499957179 & 464496\\
37 & 8 & 4844 & 9840000 & 3602295 & 66800000 & 499957179 & 464496\\
\bottomrule\end{tabular}}\par}
\clearpage
\pg{T15}{Subsidiary rows for main rows 38--42}
{\small Divide $r_j$ by $10^6$ and the entries from $\theta$ onwards by $10^9$. Row $j$ compares $R_{j-1}$ with $R_j$.}\par
{\setlength{\tabcolsep}{5.8pt}\renewcommand{\arraystretch}{1.06}\linespread{1.12}\selectfont
\noindent\resizebox{\linewidth}{!}{\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n_*$ & $j$ & $r_j$ & $\theta$ & $t^\prime$ & $\delta^\prime$ & $\mu^\prime$ & $\eta^\prime$\\\midrule
38 & 1 & 17950 & 960000 & 3627853 & 59600000 & 452310150 & 467793\\
38 & 2 & 17477 & 1320000 & 3733783 & 59600000 & 453905816 & 481458\\
38 & 3 & 16795 & 1920000 & 3810822 & 59600000 & 455066280 & 491396\\
38 & 4 & 15749 & 2640000 & 3683550 & 60400000 & 458486036 & 474978\\
38 & 5 & 14216 & 3480000 & 3682682 & 61600000 & 466478294 & 474866\\
38 & 6 & 15638 & 6840000 & 3749295 & 53200000 & 411444344 & 483459\\
38 & 7 & 15896 & 6840000 & 3723612 & 52800000 & 408389038 & 480146\\
38 & 8 & 16097 & 6960000 & 3639217 & 52400000 & 404449314 & 469259\\
38 & 9 & 16244 & 6840000 & 3614527 & 52400000 & 404077400 & 466074\\
38 & 10 & 16339 & 6840000 & 3741891 & 52000000 & 403327491 & 482504\\
38 & 11 & 16389 & 6960000 & 3582194 & 52000000 & 400921905 & 461903\\
\addlinespace[2pt]
39 & 1 & 33008 & 240000 & 3621434 & 34800000 & 286769835 & 466965\\
\addlinespace[2pt]
40 & 1 & 9392 & 13800000 & 3354000 & 56800000 & 499867484 & 432466\\
\addlinespace[2pt]
41 & 1 & 15082 & 9840000 & 3340318 & 56800000 & 499627622 & 430701\\
41 & 2 & 13816 & 11160000 & 3512178 & 56400000 & 499534927 & 452871\\
41 & 3 & 15151 & 9840000 & 3712008 & 56000000 & 499932558 & 478649\\
41 & 4 & 16386 & 8640000 & 3686822 & 56000000 & 499491020 & 475400\\
\addlinespace[2pt]
42 & 1 & 35642 & 5040000 & 3469008 & 43200000 & 396293630 & 447302\\
\bottomrule\end{tabular}}\par}

\clearpage
\phantomsection

\medskip
\noindent\small Part II refers to the sources consulted on 27 December 2026. Part I uses the absolute growth statement of \cite{Eg} at exponent three. The growth and diameter repositories are distinct. Only the growth result of \cite{Eg} is used as a numerical input from those repositories.

\end{document}